\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{a70378c4f0f506bb0066e552c873b5fed3812aca95581756554884645d5b76c8}
\newcommand{\revB}{ef7e649d4e9f09163e7adfef1fc422137b171234d1f0dcfb23862730886a8947}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Zm}[1]{\mathbb Z/#1\mathbb Z}
\newcommand{\F}[1]{\mathbb F_{#1}}
\newcommand{\nset}[1]{[#1]}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\Univ}[1]{\mathcal U_{#1}}

\newcommand{\comm}[2]{[#1,#2]}
\newcommand{\cj}[2]{#1#2#1^{-1}}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\EL}{EL}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\Cen}{Z}

\newcommand{\Dy}{\Z[\tfrac12]}
\newcommand{\Zq}{Z}
\newcommand{\cls}[1]{\overline{#1}}
\newcommand{\zA}[1]{\overline{A}_{#1}}
\newcommand{\Heis}{H}
\newcommand{\Xv}[1]{X(#1)}
\newcommand{\Yt}[1]{Y(#1)}
\newcommand{\zc}[1]{\zeta(#1)}
\newcommand{\dil}{\lambda}
\newcommand{\Fr}[1]{F_{#1}}
\newcommand{\sdp}[3]{#1\rtimes_{#2}#3}
\newcommand{\gr}[2]{#1[#2]}
\newcommand{\bu}[1]{\mathbf u_{#1}}
\newcommand{\PK}[1]{P_{#1}}
\newcommand{\Eij}[3]{E_{#1#2}(#3)}
\newcommand{\eij}[3]{e_{#1#2}(#3)}
\newcommand{\FG}[1]{\mathrm{FG}(#1)}
\newcommand{\Sof}[1]{\mathrm{Sof}(#1)}
\newcommand{\LSof}[2]{\mathrm{LSof}_{#1}(#2)}
\newcommand{\PT}[1]{\mathrm T(#1)}
\newcommand{\LinIsom}[1]{\operatorname{Isom}^{\mathrm{lin}}_{\C}(#1)}
\newcommand{\hd}[2]{\mathrm d(#1,#2)}
\newcommand{\fix}[1]{\mathrm f(#1)}
\newcommand{\minor}[3]{\Delta_{#1,#2}(#3)}
\newcommand{\mc}[1]{\mathrm m(#1)}
\newcommand{\Nob}[3]{\mathcal N_{#1}(#2,#3)}
\newcommand{\SR}[1]{S_{#1}}
\newcommand{\bsub}[3]{B_{#1,#2}(#3)}

\newcommand{\bdry}[2]{\partial_{#1}#2}
\newcommand{\tp}[1]{p_{#1}}
\newcommand{\pmat}[1]{P(#1)}
\newcommand{\pmodel}[1]{A(#1)}
\newcommand{\dfc}[2]{D_\sigma(#1,#2)}
\newcommand{\bad}[1]{B(#1)}
\newcommand{\blk}[3]{[#1]_{#2#3}}
\newcommand{\asm}[1]{\mathcal B(#1)}
\newcommand{\bmodel}[1]{M(#1)}
\newcommand{\ent}[1]{t_{#1}}
\newcommand{\mulc}[2]{b(#1,#2)}
\newcommand{\wmat}[1]{X_{#1}}
\newcommand{\wmodel}[1]{W_{#1}}
\newcommand{\negw}[1]{#1^{\ast}}
\DeclareMathOperator{\cost}{C}
\newcommand{\wsupp}[1]{A^{\ast}_{#1}}
\newcommand{\Gam}{\Gamma}
\newcommand{\jm}{\jmath}
\newcommand{\cz}{c_{\Zq}}
\newcommand{\ahat}[1]{\widehat\alpha_{#1}}
\newcommand{\mon}[1]{D(#1)}
\newcommand{\nchg}[2]{b_{\mathrm{col}}(#1,#2)}
\newcommand{\rd}[2]{\rho(#1,#2)}

\title{Dyadic examples of nonsofic linear sofic Kazhdan groups and a minor-count obstruction at generators}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Nonsofic linear sofic Kazhdan groups}

\hypersetup{
  pdftitle={Dyadic examples of nonsofic linear sofic Kazhdan groups and a minor-count obstruction at generators},
  pdfauthor={Yifeng Li},
  pdfsubject={SauersML states that there is an infinite finitely generated perfect sofic group N such that for every m >= 3 and every k\_0 equal to Z or to a finite field the elementary group EL\_m(k\_0[N]) over the group ring is finitely generated, has property (T), is linear sofic over every field of the characteristic of k\_0 and, by Theorem B of Kun and Thom, is not sofic. We give a dyadic construction that uses Burton's eight-normalizer criterion instead. We construct a finitely generated sofic group V such that EL\_4(Z[V]) is finitely generated, has property (T), is not sofic and is linear sofic over every field of characteristic zero, and such that for every prime l the group EL\_4(F\_l[V]) is finitely generated, has property (T), is not sofic and is linear sofic over every field of characteristic l. We show that for every group G that is not sofic, every finite generating set S of G and every function c on G positive off the identity there are a finite test and eta > 0, with the test and eta independent of the field, such that every rank model of dimension n that passes the test with tolerance eta and separation c assigns to some element of S a matrix with at least 2\textasciicircum((1+eta)n) nonzero minors. For our examples we construct models of dimension 4m in which every member of an explicit elementary generating set has exactly 20\textasciicircum m nonzero minors, all equal to 1 or -1. The results are formalised in Lean 4.},
  pdfkeywords={sofic groups, linear sofic groups, rank metric, property (T), elementary groups, group rings, minors, formal verification}
}

\appto\biburlsetup{}
\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
SauersML states that there is an infinite finitely generated perfect sofic group $N$ such that for every $m\ge3$ and every $k_0$ equal to $\Z$ or to a finite field the elementary group $\EL_m(k_0[N])$ over the group ring is finitely generated, has property (T), is linear sofic over every field of the characteristic of $k_0$ and, by Theorem~B of Kun and Thom, is not sofic. We give a dyadic construction that uses Burton's eight-normalizer criterion instead. We construct a finitely generated sofic group $V$ such that $\EL_4(\Z[V])$ is finitely generated, has property (T), is not sofic and is linear sofic over every field of characteristic zero, and such that for every prime $\ell$ the group $\EL_4(\F\ell[V])$ is finitely generated, has property (T), is not sofic and is linear sofic over every field of characteristic $\ell$. We show that for every group $G$ that is not sofic, every finite generating set $S$ of $G$ and every function $c$ on $G$ positive off the identity there are a finite test and $\eta>0$, with the test and $\eta$ independent of the field, such that every rank model of dimension $n$ that passes the test with tolerance $\eta$ and separation $c$ assigns to some element of $S$ a matrix with at least $2^{(1+\eta)n}$ nonzero minors. For our examples we construct models of dimension $4m$ in which every member of an explicit elementary generating set has exactly $20^m$ nonzero minors, all equal to $1$ or $-1$. The results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

% Introduction: context and earlier work, main theorems, outline, formal verification
\subsection{Approximation by permutations and in the normalised rank metric}\label{sec:intro-context}

A group is sofic if its finite subsets can be modelled by permutations of finite sets that are
almost multiplicative and almost free in the normalised Hamming distance; in \cref{def:sofic} the
errors are counted in points and compared with $\varepsilon m$. Arzhantseva and P\u{a}unescu
replace permutations by invertible complex matrices and the Hamming distance by the normalised rank
distance. They define a countable group to be linear sofic if it embeds into a metric
ultraproduct of the groups $\GL_{n}(\C)$ for the normalised rank distance
\cite[Definition~4.1, p.~7]{AP}, and they characterise this property by a function
$\delta\colon G\to[0,1]$ with zero set $\{1\}$ and, for every finite $E\subseteq G$ and every
$\varepsilon>0$, a map $\phi\colon E\to\GL_n(\C)$ whose normalised rank defect
$\rk(\phi(g)\phi(h)-\phi(gh))/n$ is smaller than $\varepsilon$ whenever $g,h,gh\in E$ and for which
$\rk(1-\phi(g))/n>\delta(g)-\varepsilon$ for every $g\in E$ \cite[Proposition~4.4, p.~7]{AP}. They
prove that sofic groups are linear sofic \cite[Proposition~4.5, p.~8]{AP} and ask whether all linear
sofic groups are sofic \cite[Question~8.5, p.~20]{AP}, and whether a linear sofic group admits, for
a given finite field $F$, an injective homomorphism into the corresponding ultraproduct of the
groups $\GL_n(F)$ \cite[Question~8.6, p.~20]{AP}. Stolz names the first of these questions as the
most important open question on linearly sofic groups and also asks whether approximation in one
prime characteristic implies approximation in another \cite[p.~15]{Stolz}.

In this paper a group is linear sofic over a field $k$ if it has finite models in $\GL_n(k)$ of
this kind, with a separation function $c$ fixed before the finite test, with errors measured by
unnormalised ranks and with the exact normalisations $n>0$ and $\theta(1)=1$
(\cref{def:linsofic}). The models of group rings of sofic groups used below go back to Elek and
Szab\'o, who prove that for a sofic group $G$ and a division ring $D$ the group ring $D(G)$ embeds
into an indecomposable continuous von Neumann regular ring \cite[Theorem~1, p.~2]{ESRank}; in the
proof, for a nonzero element with support $S$, a maximal set $X$ of points is chosen such that the
images of distinct pairs $(p,s)\in X\times S$ under the approximating maps are distinct, and this
gives the lower bound $1/\card S^2$ for the pseudo-rank of that element
\cite[proof of Theorem~1, pp.~7--8]{ESRank}. Ershov and Jaikin-Zapirain prove that $\EL_n(R)$ has
property (T) for every finitely generated associative ring $R$ with $1$ and every $n\ge3$
\cite[Theorem~1.1, p.~1]{EJ}.

Nonsoficity of groups with property (T) has been obtained from Kazhdan subgroups and their
normalizers. Burton proves that there is a countable group that is hyperlinear and not sofic
\cite[Theorem~1, p.~1]{Burton}. His criterion \cite[Theorem~3, p.~4]{Burton} shows that a countable
group is not sofic when eight of its elements normalise an infinite finitely generated subgroup
$\Gam$ with property (T) and act on central elements $a,b,j$ of $\Gam$ with $j^2=1\ne j$ by
$(a,b)\mapsto(ab^{-m},b)$ and $(a,b)\mapsto(a,ba^{-m})$ for $m=1,2,3$, by $a^2\mapsto a$,
$b\mapsto b^2$, and by $a\mapsto ja$; the ambient group need not have property (T). Burton and
Juschenko prove that the dyadic de~Cornulier--Thom group is nonsofic, its hyperlinearity being due
to Thom \cite[Theorem~A, p.~2]{BJ}, from a criterion for a countable group $P$ with an infinite
finitely generated subgroup $\Gam$ with property (T) that is normalised by two elements of $P$, one
of which cycles three central elements $a,b,c$ of $\Gam$ with $abc=j$ of order two while the other
takes $a^2$ to $a$ and fixes $b$ \cite[Theorem~B, p.~2]{BJ}, and they show that the quotients
$J_n/z_n(\Z)$ of the rational Jacobi groups $J_n=\mathrm{Sp}(\Q^{2n})\ltimes H(\Q^{2n})$ by the
integer central translations are hyperlinear and nonsofic for every $n\ge5$
\cite[Theorem~C, p.~7]{BJ}. Kun and Thom, for countable discrete groups \cite[Section~2]{KT}, call a
subgroup $\Gam$ of $G$ infranormal if the elements $g$ with $g\Gam g^{-1}\le\Gam$ generate $G$, and
prove that in a sofic group $G$ with property (T) the centralizer of an infranormal subgroup with
property (T) is normal \cite[Theorem~B, p.~2, with proof on p.~15]{KT}.

The question of Arzhantseva and P\u{a}unescu has been approached through elementary groups over
group rings in the research notes of SauersML. The note \cite[Statement]{SauersFields} states that
there are an infinite finitely generated perfect sofic group $N$ and a pair $(N,C)$, called there a
perfect compression pair, such that for every $m\ge3$ and every $k_0$ equal to $\Z$ or to a finite
field the group $\EL_m(k_0[N])$ is finitely generated, has property (T), is linear sofic over every
field of the characteristic of $k_0$ and is not sofic; it derives the last property from Theorem~B
of Kun and Thom, and it states that its case $k_0=\Z$ answers Question~8.5 of \cite{AP}. The note
\cite{SauersFP} states that for every finite field $F$ of characteristic $p$ there is a finitely
presented group that is not sofic and is linear sofic over $F$ and over every field of
characteristic $p$, and it lists Theorem~B of Kun and Thom among the inputs of its nonsoficity.

\Cref{thm:linsofic-char0} answers Question~8.5 of \cite{AP} in the negative in the local
formulation of Proposition~4.4 of \cite{AP}: the countable group $\PK\Z$ is finitely generated, has
property (T) and is not sofic, and it carries the data of that proposition over $\C$, with a
function $\delta$ with values in $[0,1]$ and zero set $\{1\}$ and with the strict inequalities on
finite sets $E$ (\cref{sec:nonsofic-corollaries}). \Cref{thm:linsofic-prime} gives examples in each
prime characteristic, the group depending on the prime. Neither part concerns the approximation of
a fixed linear sofic group over a prescribed finite field, which is Question~8.6 of \cite{AP};
whether approximation transfers between characteristics for these fixed groups is the second
question of \cref{sec:open}.

The construction uses the dyadic central quotient and the four actions of
\cite[Section~2]{Burton}, realised in elementary groups over the group ring of a finitely generated
sofic group: a dilation makes $V$ finitely generated (\cref{prop:gen-V}), and a fourth
coordinate of the elementary group carries the eight normalizers (\cref{prop:eight}); this takes the
place of a perfect compression pair and of the infranormal criterion. The obstruction at a fixed
generating set in \cref{thm:minors}(a) is proved in three steps
(\cref{sec:monomial,sec:generators}): the models of the generators are replaced by nearby monomial
matrices, the monomial matrices are propagated along words of a finite test, and they are turned
into permutations through a finite abelian quotient of the weights. The first step is result
\texttt{R0077} of batch \texttt{B0034} of \cite{clarelab2026math}, which gives a monomial matrix
within rank distance $1560(\log_2\mc X-\rk X)+2(n-\rk X)$ of every $n\times n$ matrix $X$ over a
field. Result
\texttt{R0213} of batch \texttt{B0092} of \cite{clarelab2026math} (commit
\texttt{\StrLeft{\revB}{8}}, \path{batches/B0092/B0092/Statements/Main.lean}, lines 77--88)
characterises soficity by models of the whole group by square matrices, not assumed invertible,
with $\log_2\mc{A_g}\le(1+\varepsilon)n$ for every element $g$ of the finite test; in
\cref{thm:minors}(a) the models are invertible and the minors are tested only on a fixed finite
generating set.

The Lean proofs use the libraries of other authors that batch \texttt{B0062} ships with its
credits: Burton's library HNS at commit \texttt{5aab825} \cite{HNS} for the criterion of
\cref{prop:not-sofic} and, in adapted form, for finite generation of $\EL_n(R)$ and for Kazhdan pairs
in \cref{lem:EL-fg,thm:ejz}; Burton's slice of OpenAI's \texttt{NonSoficGroup.lean} at commit
\texttt{94bc0fe} \cite{Slice} for the sofic and Kazhdan interfaces of that criterion; the library
group-approximation at commit \texttt{b4cbab6} \cite{GA} for property (T) of surjective images of
elementary groups in \cref{thm:ejz}; and, adapted in the proof of \cref{prop:sofic-V}, its
permutation representations of free groups at commit \texttt{3f71a3a} \cite{GAFree}.

\subsection{Main results}\label{sec:intro-results}

Let $\Dy$ be the ring of dyadic rationals and $\Zq=\Dy^3/\Z e_0$. The group $\Heis$ of
\cref{def:heis} consists of the triples $(v,t,z)$ with $v\in\Dy^3$, $t\in\Dy$ and $z\in\Zq$, with
the product $(v,t,z)(w,r,z')=(v+w,t+r,z+z'+\cls{rv})$; the group $U=\sdp\Heis{}{\gen s}$ is its
extension by the dilation $(v,t,z)\mapsto(2v,\tfrac12t,z)$ (\cref{def:U}), and
$V=\sdp U\alpha{\Fr4}$, where the free generator $y_i$ acts by $(v,t,z)\mapsto(A_iv,t,\zA iz)$ for
the four matrices $A_i$ of \cref{def:actions} (\cref{def:V}). For a ring $K$ let
$\PK K=\EL_4(\gr KV)$ (\cref{def:EL}). The predicates $\FG\cdot$, $\Sof\cdot$, $\LSof k\cdot$ and
$\PT\cdot$ are finite generation, soficity, linear soficity over $k$ and property (T) as defined in
\cref{sec:defs-predicates}; the conventions of the formal statements are in the preamble of
\cref{app:lean}.

\begin{theorem}% leanmap row: \label{thm:linsofic-char0,thm:linsofic-prime}
Let $\Univ u$ be a universe.
\begin{enumerate}[label=(\alph*),ref=\thetheorem(\alph*)]
\item\label[theorem]{thm:linsofic-char0} $\FG V$, $\Sof V$, $\FG{\PK\Z}$ and $\PT{\PK\Z}$; for
every field $k\in\Univ u$ of characteristic zero, $\LSof k{\PK\Z}$; and $\neg\Sof{\PK\Z}$.
\item\label[theorem]{thm:linsofic-prime} For every prime $\ell$, $\FG{\PK{\F\ell}}$ and
$\PT{\PK{\F\ell}}$; for every field $k\in\Univ u$ of characteristic $\ell$, $\LSof k{\PK{\F\ell}}$;
and $\neg\Sof{\PK{\F\ell}}$.
\end{enumerate}
\end{theorem}
% Lean: LinearSoficNotSofic, LinearSoficNotSoficFiniteField (B0062/Statements/Main.lean), linearSoficNotSofic, linearSoficNotSoficFiniteField (B0062/Main.lean), R0131, R0132 (B0062/Verify.lean), thm_linearSoficNotSofic, thm_finiteField (P0027/Theorems.lean)

In particular $\PK\Z$ is linear sofic over $\C$ and over $\Q$, and $\PK{\F\ell}$ is linear sofic
over $\F\ell$ itself; the prime $\ell=2$ is included. \Cref{sec:nonsofic-corollaries} derives the
finite data of Proposition~4.4 of \cite{AP} over $\C$ for $\PK\Z$ and, for every field, a countably
infinite finitely generated group with property (T) that is linear sofic over that field and not
sofic, and \cref{cor:coefficients} gives the corresponding properties of $\EL_n(\gr KV)$ for other
coefficient rings $K$ and sizes $n$.

The second theorem concerns the complexity of the matrices that a rank model assigns to a finite
generating set. For a matrix $A$ over a field, $\mc A$ is the number of pairs $(I,J)$ of a row set
and a column set with nonzero minor $\minor IJA$, the empty pair included (\cref{def:minor}); a
permutation matrix of size $n$ has exactly $2^n$ such pairs (\cref{cor:generator-criterion}(a)). The
statement $\Nob vGS$ of \cref{def:obstruction} says that for every function $c$ on $G$ positive off
the identity there are a finite test $F$ and a tolerance $\eta>0$ such that every model over a
field of $\Univ v$ that passes the test with tolerance $\eta$ and separation $c$ has a generator
$s\in S$ whose matrix has at least $2^{(1+\eta)n}$ nonzero minors. The sets $\Sigma\subseteq V$ and
$\SR R\subseteq\PK R$ and the substitution $\bsub k\sigma X$ of permutation matrices into a matrix
over $\gr\Z V$ are those of \cref{def:generators,def:substitution}. For a group $G$ and a
commutative ring $K$, and for $g\in\EL_4(\gr KG)$ with underlying matrix $X_g$, let
\[
c_\star(g)=\frac1{8\,\ent{X_g-1}^2}\quad\text{if }\ent{X_g-1}\ne0,\qquad c_\star(g)=0\quad\text{otherwise},
\]
where $\ent X$ is the entry count of \cref{def:block-model}, the sum over the sixteen entries of $X$
of the sizes of their supports; this is the separation function of \cref{prop:linsofic-EL}.

\begin{theorem}\label{thm:minors}
Let $\Univ u$ and $\Univ v$ be universes.
\begin{enumerate}[label=(\alph*)]
\item Let $G\in\Univ u$ be a group and $S\subseteq G$ a finite set with $\gen S=G$. If
$\neg\Sof G$, then $\Nob vGS$.
\item The set $\SR\Z$ is finite, $\gen{\SR\Z}=\PK\Z$ and $\Nob v{\PK\Z}{\SR\Z}$. For every prime
$\ell$, the set $\SR{\F\ell}$ is finite, $\gen{\SR{\F\ell}}=\PK{\F\ell}$ and
$\Nob v{\PK{\F\ell}}{\SR{\F\ell}}$.
\item Let $k\in\Univ v$ be a field, $m\in\N$ and $\sigma\colon V\to\Sym(m)$ a map with
$\sigma(1)=1$. For every $g\in\SR\Z$, $\mc{\bsub k\sigma g}=20^m$, and every nonzero minor of
$\bsub k\sigma g$ equals $1$ or $-1$.
\item Let $R$ be a nontrivial commutative ring, $k$ a field, taken from arbitrary universes, and
$f\colon R\to k$ an injective ring homomorphism, and let $c_\star$ be the function above for $G=V$
and $K=R$. For every finite set $F\subseteq\PK R$ and every real number $\varepsilon>0$ there are
$m\in\N$ with $m>0$ and a map $\theta\colon\PK R\to\GL_{4m}(k)$ with $\theta(1)=1$,
\[
\rk\bigl(\theta(gh)-\theta(g)\theta(h)\bigr)\le\varepsilon\cdot4m\quad\text{for all }g,h\in F,
\qquad
c_\star(g)\cdot4m\le\rk\bigl(\theta(g)-1\bigr)\quad\text{for all }g\in F\setminus\{1\},
\]
and such that for every $g\in\SR R$, $\mc{\theta(g)}=20^m$ and every nonzero minor of $\theta(g)$
equals $1$ or $-1$. In particular this holds for $R=\Z$ and every field $k$ of characteristic zero,
and for $R=\F\ell$, $\ell$ a prime, and every field $k$ of characteristic $\ell$. Moreover, for
every field $k$, every $m\in\N$ with $m>0$, every map $\sigma\colon V\to\Sym(m)$ with
$\sigma(1)=1$ and every $g\in\SR\Z$,
\[
\frac{\log_2\mc{\bsub k\sigma g}}{4m}=\frac{\log_220}4\qquad\text{and}\qquad\frac{\log_220}4>1.
\]
\end{enumerate}
\end{theorem}
% Lean: RankModelsManyMinorsAtGenerators, RankModelsNeedManyMinors, generatorsV, elementaryGenerators, blockSubstitution (B0139/Statements/Main.lean), NonSoficRankModelsManyMinors, nonSoficRankModelsManyMinors (B0139/Minors/RankModel.lean), ElementaryGeneratorsManyMinors, elementaryGeneratorsManyMinors (B0139/Minors/Main.lean), R0340 (B0139/Verify.lean), thm_main, thm_obstruction, thm_generators (P0027Minors/Theorems.lean), minor, minorCount (batches/B0139/B0034/Statements/Main.lean), elMat, sepWeight, sepWeight_pos, sepWeight_one, exists_word_EL, exists_wordModel, blk_apply, reindex_wordModel_single, exists_generatorWord, rankModels_generatorMinors (P0027Minors/Models.lean), cor_rankModels_int, cor_rankModels_zmod, logb_two_twenty_div_four_gt_one, cor_exponent (P0027Minors/Generators.lean), minorCount_blockSubstitution_single, elementaryGenerators_minors (B0139/Minors/Count.lean), wordModel_singleton (B0062/Linear/Words.lean), blockModel_elementary (B0062/Linear/Blocks.lean), permModel_single (B0062/Linear/Perm.lean)

For $m=0$ the matrix in (c) is the empty matrix, whose only minor is the empty one, equal to $1$,
so that (c) reduces to $20^0=1$.
% Lean: minorCount_blockDiagonal (B0139/Minors/Count.lean), minor_empty (batches/B0139/B0034/Basic/Minor.lean)

The model need not be a homomorphism on the generators, $S$ need not be symmetric, and the
generator $s$ may depend on the model. The hypotheses of $\Nob vGS$ do not require $S\subseteq F$,
although the proof of (a) takes $F$ containing $S$ and $S^{-1}$. Part~(a) uses neither property (T)
nor linear soficity. In (d) the words $\omega_g$ of \cref{prop:linsofic-EL} are prescribed on
the elements of $\SR R$; for every nontrivial commutative ring $R$ with an injective homomorphism
into $k$ the models of these elements are substitutions, and for $R=\Z$ and $R=\F\ell$ these elements
generate $\PK R$ by (b). For these two rings, (d) shows that the hypotheses of the implication in
$\Nob v{\PK R}{\SR R}$ are met for the function $c_\star$ over the fields of the matching
characteristic, and that the exponent $(\log_220)/4$ of the substitutions is attained at every
element of $\SR R$ by models that pass every test.

\begin{corollary}\label{cor:exponent-models}
Let $R$ be a commutative ring and $k$ a field, taken from arbitrary universes. For a real number
$\alpha$ let $E(\alpha)$ be the statement that there is a function $c\colon\PK R\to\R$ with $c(g)>0$ for every $g\ne1$ such that
for every finite set $F\subseteq\PK R$ and every real number $\eta>0$ there are $n\in\N$ with
$n>0$ and a map $\theta\colon\PK R\to\GL_n(k)$ with $\theta(1)=1$,
$\rk(\theta(gh)-\theta(g)\theta(h))\le\eta n$ for $g,h\in F$, $c(g)\,n\le\rk(\theta(g)-1)$ for
$g\in F\setminus\{1\}$, and $\log_2\mc{\theta(s)}\le\alpha n$ for every $s\in\SR R$.
\begin{enumerate}[label=(\alph*)]
\item If $R$ is nontrivial and $f\colon R\to k$ is an injective ring homomorphism, then $E(\alpha)$
holds for every $\alpha>1$.
\item If $R=\Z$ and $k$ has characteristic zero, or $R=\F\ell$ for a prime $\ell$ and $k$ has
characteristic $\ell$, then $E(\alpha)$ holds for every $\alpha>1$, and $E(1)$ does not hold.
\end{enumerate}
\end{corollary}
% Lean: HasExponentModels, exponentModels, not_exponentModels_one, cor_exponentModels_int, cor_exponentModels_zmod, padId, padId_eq, padId_mul, padId_one, padId_sub, rank_fromBlocks_zero, rank_padId_sub, rank_padId_sub_one, minorCount_padId, padGL, padGL_val (P0027Minors/Exponent.lean), minorCount_matrixDirectSum (B0139/Minors/DirectSum.lean)

\begin{proof}
(a) Let $\alpha>1$, choose $q\in\N$ with $(\log_220)/4-1\le q(\alpha-1)$ and put $c=c_\star/(q+1)$.
Given $F$ and $\eta$, take $m$ and $\theta$ from \cref{thm:minors}(d) for $F$ and $\eta$, put
$n=4m(q+1)$ and let $\theta'(g)=\theta(g)\oplus1$ with an identity block of size $4mq$. The
differences $\theta'(gh)-\theta'(g)\theta'(h)$ and $\theta'(g)-1$ are those of $\theta$ bordered by
zeros, so they have the same ranks, at most $\eta\cdot4m\le\eta n$ and at least
$c_\star(g)\cdot4m=c(g)n$. By \cref{lem:block-diagonal-minors}(b) and
\cref{cor:generator-criterion}(a), $\log_2\mc{\theta'(s)}=m\log_220+4mq\le\alpha n$ for
$s\in\SR R$.

(b) If $E(1)$ held with a function $c$, \cref{thm:minors}(b) would give $F$ and $\eta>0$
for $c$, and a map $\theta$ for $F$ and $\eta$ would have
$(1+\eta)n\le\log_2\mc{\theta(s)}\le n$ for some $s\in\SR R$. With (a), applied to the
injective homomorphism $R\to k$ that the characteristic of $k$ provides, this proves (b).
\end{proof}

For a group generated by a finite set, \cref{thm:minors}(a) gives a characterisation of soficity
by rank models in which only the generators are tested for minors.

\begin{corollary}\label{cor:generator-criterion}
Let $\Univ u$ and $\Univ v$ be universes and $G\in\Univ u$ a group.
\begin{enumerate}[label=(\alph*)]
\item For every field $k$, every $N\in\N$ and every $p\in\Sym(N)$, $\mc{\pmat p}=2^N$, and
$\rk(\pmat p-1)\le N/2$ if $p^2=1$.
\item Let $S\subseteq G$ be a finite set with $\gen S=G$ and $k\in\Univ v$ a field. Then $\Sof G$
if and only if there is a function $c\colon G\to\R$
with $c(g)>0$ for every $g\ne1$ such that for every finite set $F\subseteq G$ and every real number
$\varepsilon>0$ there are $n\in\N$ with $n>0$ and a map $\theta\colon G\to\GL_n(k)$ with
$\theta(1)=1$,
\begin{gather*}
\rk\bigl(\theta(gh)-\theta(g)\theta(h)\bigr)\le\varepsilon n\quad(g,h\in F),\qquad
c(g)\,n\le\rk\bigl(\theta(g)-1\bigr)\quad(g\in F\setminus\{1\}),\\
\log_2\mc{\theta(s)}\le(1+\varepsilon)\,n\quad(s\in S).
\end{gather*}
\item The equivalence of (b) also holds when, in its right-hand side, the field $k\in\Univ v$ is
chosen together with $n$ and $\theta$ for each $F$ and $\varepsilon$.
\item If $\Sof G$, then for every field $k$, every finite set $F\subseteq G$ and every real number
$\varepsilon>0$ there are $n\in\N$ with $n>0$ and a map $\theta\colon G\to\GL_n(k)$ with
$\theta(1)=1$, $\rk(\theta(gh)-\theta(g)\theta(h))\le\varepsilon n$ for $g,h\in F$,
$\tfrac12n\le\rk(\theta(g)-1)$ for $g\in F\setminus\{1\}$, and $\log_2\mc{\theta(g)}=n$ for
every $g\in G$.
\end{enumerate}
\end{corollary}
% Lean: minorCount_pmat, rank_pmat_sub_one_le_half, colFold, mul_colFold, permModels, sofic_of_rankModels, cor_criterion_field, cor_criterion, permModels_half, dblPerm, dblPerm_apply, dblPerm_false_one, dblPerm_true_ne, dblPerm_mul_apply_eq, card_filter_and_le (P0027Minors/Criterion.lean), minor_ne_zero_iff_of_perm (batches/B0139/B0061/MinorCount.lean), pmat, pmat_mul, pmat_one, rank_pmat_sub_le (B0062/Linear/Perm.lean), MonomialMatrix.card_moved_le (B0139/Minors/Monomial.lean)

\begin{proof}
(a) Row $x$ of $\pmat p$ has the single nonzero entry $1$, in column $\tau(x)=p^{-1}(x)$. Minors
on pairs of unequal cardinality vanish (\cref{def:minor}); let $I,J\subseteq\nset N$ with
$\card I=\card J$. If $J=\tau(I)$, the submatrix on $(I,J)$ has exactly
one nonzero entry in each row and in each column, so its determinant is $\pm1$; otherwise some
$x\in I$ has $\tau(x)\notin J$, the row of $x$ in the submatrix is zero and the minor vanishes.
Hence the pairs with nonzero minor are the pairs $(I,\tau(I))$, $I\subseteq\nset N$, and there are
$2^N$ of them. If $p^2=1$, let $T$ be the set of $y$ with $y<p(y)$. The column of
$\pmat p-1$ at $y$ is the coordinate vector at $p(y)$ minus that at $y$; it is $0$ if $p(y)=y$, and
it is minus the column at $p(y)\in T$ if $p(y)<y$. So the columns at the points of $T$ span the
column space, and $2\card T\le N$ since $T$ and $p(T)$ are disjoint.

(b) If $\Sof G$, then (d) gives the right-hand side with $c=\tfrac12$, since
$n\le(1+\varepsilon)n$.

Conversely suppose that the right-hand side holds with a function $c$ and that $G$ is not sofic.
By \cref{thm:minors}(a) there are $F$ and $\eta>0$ as in \cref{def:obstruction} for $c$. Take $n$
and $\theta$ for $F$ and $\eta/2$. They satisfy the hypotheses of \cref{def:obstruction} with
$\eta/2\cdot n\le\eta n$, so some $s\in S$ has $(1+\eta)n\le\log_2\mc{\theta(s)}\le(1+\eta/2)n$,
which is impossible for $n>0$ and $\eta>0$.

(c) The converse direction of (b) applies verbatim, since $\Nob vGS$ concerns all fields of
$\Univ v$. The direct implication follows from (b) for a field in $\Univ v$ isomorphic to $\Q$.

(d) Let $F'=F\cup\{gh:g,h\in F\}$ and take $m>0$ and $\sigma$ as in \cref{def:sofic} for $F'$ and
$\varepsilon/4$. On $X=\nset m\times\{0,1\}$ let $\tau(g)(x,i)=(\sigma(g)x,i')$, where $i'=1-i$ if
$g\ne1$ and $\sigma(g)x=x$, and $i'=i$ otherwise. Then $\tau(1)=1$, and for $g\ne1$ the
permutation $\tau(g)$ has no fixed point. For $g,h\in F$, $\tau(gh)$ and $\tau(g)\tau(h)$ agree
at $(x,i)$ unless $x$ lies in one of the four sets where $\sigma(gh)x\ne\sigma(g)\sigma(h)x$, where
$h\ne1$ and $\sigma(h)x=x$, where $g\ne1$ and $\sigma(g)\sigma(h)x=\sigma(h)x$, or where $gh\ne1$
and $\sigma(gh)x=x$; each has at most $\varepsilon m/4$ elements. Put $n=2m$ and
$\theta(g)=\pmat{\tau(g)}$ after a bijection $X\to\nset n$. By \cref{lem:perm-model}(a) the
defect on $F$ is at most $2\cdot4\cdot\varepsilon m/4=\varepsilon n$; for $g\in F\setminus\{1\}$,
\cref{lem:monomial-rank}(b) for $d=(\tau(g),1)$ gives $n\le2\rk(\theta(g)-1)$; and (a) gives
$\log_2\mc{\theta(g)}=n$.
\end{proof}

\subsection{Outline of the proofs}\label{sec:intro-outline}

The proof of \cref{thm:linsofic-char0,thm:linsofic-prime} combines Burton's criterion with rank
models of elementary words over sofic approximations of $V$. The dilation $s$ multiplies the
coordinates $v$ of $\Heis$ by $2$ and $t$ by $\tfrac12$, so conjugation by powers of $s$ produces
every dyadic denominator from finitely many elements, and $V$ is finitely generated although
$\Dy$ is not (\cref{prop:gen-V}). The central subgroup $\zc\Zq$ of $\Heis$ consists of commutators,
$\comm{\Xv v}{\Yt t}=\zc{\cls{tv}}$ (\cref{prop:gen-V}(f)); hence the basis element of a central
element is a commutator of units of $\gr KU$, the corresponding scalar matrix lies in the elementary
group (\cref{lem:EL-fg}(9)), and the classes $a_0,b_0,j_0\in\Zq$ give central elements of the image
$\Gam$ of $\EL_3(\gr KU)$ in $\PK K$ (\cref{prop:center}). The fourth coordinate admits the diagonal
matrices $N_i=\diag(Y_i,Y_i,Y_i,Y_i^{-3})$ for the units $Y_i=\bu{y_i}$: they are the products of
the three elements $\diag_{a3}(Y_i)$, $a\in\nset3$ (\cref{lem:normalizers}(1)), which lie in the
elementary group (\cref{lem:EL-fg}(7)),
so they lie in $\PK K$ with no condition on the unit $Y_i$. Their powers are the eight normalizers
of Burton's relations (\cref{prop:eight}), and the criterion gives $\neg\Sof{\PK K}$
(\cref{prop:not-sofic}). For linear soficity, a sofic approximation of $V$ gives permutation models
of $\gr KV$, block models of $4\times4$ matrices and invertible models of elementary words, with a
lower bound for the rank of the model of a nonzero element (\cref{sec:rank}); since every element of
$\EL_4$ is assigned a word in advance, and the elements of $\SR R$ one-letter words, the models of all
generators are prescribed at once, which gives \cref{thm:minors}(d)
(\cref{def:words,prop:linsofic-EL}). Soficity of $V$ (\cref{sec:sofic}) intertwines partial left
translations of an almost invariant finite subset of $U$ with their images under each automorphism
$\alpha_i$ by a permutation constructed separately for each $\alpha_i$ from a common tiling. The
proof of \cref{thm:minors}(a) replaces the models of the generators by nearby monomial matrices
(\texttt{R0077}), propagates them along words of a finite test, controls the number of columns in
which two monomial matrices differ by rank (\cref{lem:monomial-rank}), and turns the monomial
matrices into permutations of a finite set through a finite abelian quotient of the weights
(\cref{sec:monomial-weights}), which contradicts $\neg\Sof G$ (\cref{thm:generator-obstruction}).
The counts of \cref{thm:minors}(c) come from a factorisation of the minors of block-diagonal
matrices up to relabelling (\cref{lem:block-diagonal-minors,prop:substitution-minors}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batches \href{https://github.com/clareLab/math/tree/\rev/batches/B0062}{\texttt{B0062}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) and
\href{https://github.com/clareLab/math/tree/\revB/batches/B0139}{\texttt{B0139}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where
\cref{thm:linsofic-char0,thm:linsofic-prime} and \cref{thm:minors}(a)--(c) are the results
\texttt{R0131}, \texttt{R0132} and \texttt{R0340}, and in the Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0027/lean}{\texttt{papers/P0027/lean}} and
\href{https://github.com/yifen9/math/tree/main/papers/P0027/lean-minors}{\texttt{papers/P0027/lean-minors}}
of \cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Notation and the objects of the main statements}\label{sec:defs}

This section fixes the notation and defines the objects in the statements of
\cref{thm:linsofic-char0,thm:linsofic-prime,thm:minors}: the dyadic groups $\Heis$, $U$ and $V$,
the elementary groups, soficity, linear soficity and property (T), minors of matrices and the
finite obstruction at a generating set. All further definitions are made where they are used.

The natural numbers $\N$ contain $0$, and $\nset n=\{0,1,\dots,n-1\}$ for $n\in\N$. Coordinates of
vectors, rows and columns of matrices and positions in lists are numbered from $0$; only the free
generators $y_1,\dots,y_4$ of \cref{def:V} and the objects indexed by them carry the indices
$1,\dots,4$. Groups are written multiplicatively unless additive notation is indicated. The
commutator of $x$ and $y$ is $\comm xy=xyx^{-1}y^{-1}$, the conjugate of $g$ by $t$ is $\cj tg$,
$\gen S$ is the subgroup generated by a subset $S$, and a group $G$ is \emph{finitely generated},
written $\FG G$, if $G=\gen S$ for a finite set $S$. For a set $X$, $\Sym(X)$ is the group of
bijections $X\to X$ with the product $(pq)(x)=p(q(x))$, so that the rightmost factor acts first,
and $\Sym(m)=\Sym(\nset m)$. Rings are associative with identity. For a ring $R$, $M_n(R)$ is the
ring of matrices with rows and columns indexed by $\nset n$, with identity $I$ or $1$, $\GL_n(R)$ is its group of units, an
element of $\GL_n(R)$ is denoted by the letter of its matrix, and $\eij ijr\in M_n(R)$ is the
matrix with entry $r$ at $(i,j)$ and $0$ elsewhere. For a ring $K$ and a group $G$, $\gr KG$ is the
group ring, the finitely supported functions $r\colon G\to K$, $g\mapsto r_g$, with the
convolution product, $\supp r=\{g:r_g\ne0\}$, and $\bu g$ is the basis element of $g$, so that
$\bu g\bu h=\bu{gh}$; a ring homomorphism $K\to K'$ is applied to coefficients and to matrix
entries. The rank $\rk A$ of a matrix over a field is not normalised. For a prime $\ell$ we write
$\F\ell=\Zm\ell$. Sets are taken from a cumulative hierarchy of universes
$\Univ0\in\Univ1\in\cdots$; which universes the statements fix is recorded in the preamble of
\cref{app:lean}.

\subsection{The dyadic groups}\label{sec:defs-group}

\begin{definition}\label{def:dyadic}
Let $\Dy$ be the subring of $\Q$ generated by $\tfrac12$; it contains $\tfrac12$ and $2$, and
$\tfrac12\cdot2=1$. Let $e_0,e_1,e_2$ be the coordinate vectors of $\Dy^3$, so that $e_i$ has
coordinate $1$ at $i$ and $0$ elsewhere. Let
\[
\Zq=\Dy^3/\Z e_0
\]
be the quotient of the additive group $\Dy^3$ by the subgroup $\Z e_0=\{ne_0:n\in\Z\}$, and for
$w\in\Dy^3$ let $\cls w\in\Zq$ be its class.
\end{definition}
% Lean: dyadic, D, half, half_mul_two, two_mul_half, e₀, Z (B0062/Statements/Main.lean)

\begin{definition}\label{def:heis}
Let $\Heis$ be the set of triples $(v,t,z)$ with $v\in\Dy^3$, $t\in\Dy$ and $z\in\Zq$, with the
product, identity and inverse
\[
(v,t,z)(w,r,z')=(v+w,\,t+r,\,z+z'+\cls{rv}),\qquad 1=(0,0,0),\qquad
(v,t,z)^{-1}=(-v,\,-t,\,-z+\cls{tv}).
\]
With these operations $\Heis$ is a group.
\end{definition}
% Lean: Heis, instMulHeis, instOneHeis, instInvHeis, instGroupHeis (B0062/Statements/Main.lean)

\begin{definition}\label{def:U}
The \emph{dilation} $\dil$ is the automorphism of $\Heis$ given by
\[
\dil(v,t,z)=(2v,\,\tfrac12t,\,z),\qquad \dil^{-1}(v,t,z)=(\tfrac12v,\,2t,\,z).
\]
Let $U=\sdp\Heis{}{\gen s}$ be the semidirect product of $\Heis$ by the infinite cyclic group
$\gen s=\{s^n:n\in\Z\}$, in which $s^n$ acts by $\dil^n$: the set $\Heis\times\gen s$ with the
product $(x,s^n)(x',s^{n'})=(x\,\dil^n(x'),\,s^{n+n'})$. We identify $\Heis$ and $\gen s$ with
their images under $x\mapsto(x,1)$ and $s^n\mapsto(1,s^n)$.
\end{definition}
% Lean: dilation, U (B0062/Statements/Main.lean)

\begin{definition}\label{def:actions}
Let $A_1,A_2,A_3,A_4\in M_3(\Dy)$ and $B_1,B_2,B_3,B_4\in M_3(\Dy)$ be the matrices
\[
\begin{gathered}
A_1=\begin{pmatrix}1&0&0\\0&1&0\\0&-1&1\end{pmatrix},\quad
A_2=\begin{pmatrix}1&0&0\\0&1&-1\\0&0&1\end{pmatrix},\quad
A_3=\begin{pmatrix}1&0&0\\0&\frac12&0\\0&0&2\end{pmatrix},\quad
A_4=\begin{pmatrix}1&\frac12&0\\0&1&0\\0&0&1\end{pmatrix},\\
B_1=\begin{pmatrix}1&0&0\\0&1&0\\0&1&1\end{pmatrix},\quad
B_2=\begin{pmatrix}1&0&0\\0&1&1\\0&0&1\end{pmatrix},\quad
B_3=\begin{pmatrix}1&0&0\\0&2&0\\0&0&\frac12\end{pmatrix},\quad
B_4=\begin{pmatrix}1&-\frac12&0\\0&1&0\\0&0&1\end{pmatrix}.
\end{gathered}
\]
Then $B_iA_i=A_iB_i=1$ and $A_ie_0=B_ie_0=e_0$ for $i=1,2,3,4$. For $A\in M_3(\Dy)$ with $Ae_0=e_0$ let $\cls A\colon\Zq\to\Zq$ be the additive map
$\cls A(\cls w)=\cls{Aw}$. For $A,B\in M_3(\Dy)$ with $BA=AB=1$ and $Ae_0=Be_0=e_0$, the map
$(v,t,z)\mapsto(Av,t,\cls Az)$ is an automorphism of $\Heis$ whose inverse is
$(v,t,z)\mapsto(Bv,t,\cls Bz)$. For $i=1,2,3,4$ let $\alpha_i$ be this automorphism for $A=A_i$ and
$B=B_i$, and write $\zA i=\cls{A_i}$. Each $\alpha_i$ commutes with $\dil$, and
$(u,s^n)\mapsto(\alpha_i(u),s^n)$ is an automorphism of $U$, which we also denote by $\alpha_i$.
\end{definition}
% Lean: mA, mB, mB_mul_mA, mA_mul_mB, mA_e₀, mB_e₀, zmap, zmap_mk, heisAut, act, actU (B0062/Statements/Main.lean)

\begin{definition}\label{def:V}
Let $\Fr4$ be the free group on $y_1,y_2,y_3,y_4$, and let $\alpha\colon\Fr4\to\Aut(U)$ be the
homomorphism with $\alpha_{y_i}=\alpha_i$ for $i=1,2,3,4$. Let $V=\sdp U\alpha{\Fr4}$ be the set
$U\times\Fr4$ with the product $(u,w)(u',w')=(u\,\alpha_w(u'),\,ww')$. As in \cref{def:U} we
identify $U$ and $\Fr4$ with their images in $V$, so that $s$, $y_1,\dots,y_4$ and every element
of $\Heis$ are elements of $V$.
\end{definition}
% Lean: V (B0062/Statements/Main.lean)

Burton \cite[Section~2]{Burton} defines over $\Dy$ a ring $A$ of quadruples $(s,u,v,c)$, central
elements of $\GL_3(A)$ attached to the vectors $c\in\Dy^3$, the quotient of the semidirect product
of $\GL_3(A)$ by the stabiliser of $e_0$ in $\GL_3(\Dy)$ by the subgroup generated by the element
attached to $e_0$, the classes $a$, $b$, $j$ of the elements attached to $e_1$, $e_2$,
$\tfrac12e_0$, and four matrices $S_1$, $S_2$, $D$, $X$, and \cite[Lemma~2]{Burton} states that
$a$, $b$, $j$ are central in the image of the elementary group $\EL_3(A)$, that conjugation by the
four matrices preserves this image and acts on $a$, $b$, $j$ by the relations of his criterion, and
that the image is infinite, finitely generated and has property (T).

\subsection{Elementary groups, soficity, linear soficity and property (T)}\label{sec:defs-predicates}

\begin{definition}\label{def:EL}
Let $R$ be a ring and $n\in\N$. For distinct $i,j\in\nset n$ and $r\in R$ let
$\Eij ijr=I+\eij ijr\in M_n(R)$. The \emph{elementary group} $\EL_n(R)$ is the subgroup of
$\GL_n(R)$ generated by the elements whose underlying matrix is $\Eij ijr$ for some distinct
$i,j\in\nset n$ and some $r\in R$. For a ring $K$ we write
\[
\PK K=\EL_4(\gr KV).
\]
\end{definition}
% Lean: EL (B0062/Statements/Main.lean)

\begin{definition}\label{def:sofic}
For permutations $p,q$ of a finite set $X$ let $\hd pq=\card{\{x\in X:p(x)\ne q(x)\}}$ and
$\fix p=\card{\{x\in X:p(x)=x\}}$. A group $G$ is \emph{sofic}, written $\Sof G$, if for every
finite set $F\subseteq G$ and every real number $\varepsilon>0$ there are $m\in\N$ and a map
$\sigma\colon G\to\Sym(m)$ such that $m>0$, $\sigma(1)=1$,
\[
\hd{\sigma(gh)}{\sigma(g)\sigma(h)}\le\varepsilon m\quad\text{for all }g,h\in F,
\qquad
\fix{\sigma(g)}\le\varepsilon m\quad\text{for all }g\in F\setminus\{1\}.
\]
\end{definition}
% Lean: IsSofic (B0062/Statements/Main.lean)

\begin{definition}\label{def:linsofic}
Let $k$ be a field. A group $G$ is \emph{linear sofic over $k$}, written $\LSof kG$, if there is a
function $c\colon G\to\R$ with $c(g)>0$ for every $g\ne1$ such that for every finite set
$F\subseteq G$ and every real number $\varepsilon>0$ there are $n\in\N$ and a map
$\theta\colon G\to\GL_n(k)$ such that $n>0$, $\theta(1)=1$,
\[
\rk\bigl(\theta(gh)-\theta(g)\theta(h)\bigr)\le\varepsilon n\quad\text{for all }g,h\in F,
\qquad
c(g)\,n\le\rk\bigl(\theta(g)-1\bigr)\quad\text{for all }g\in F\setminus\{1\}.
\]
\end{definition}
% Lean: IsLinearSofic (B0062/Statements/Main.lean)

\begin{definition}\label{def:propT}
For a complex Hilbert space $\mathcal H$ let $\LinIsom{\mathcal H}$ be the group of surjective
$\C$-linear isometries of $\mathcal H$ under composition. A group $G$ has \emph{property (T)},
written $\PT G$, if there are a finite set $Q\subseteq G$ and a real number $\kappa>0$ such that
for every complete complex inner product space $\mathcal H\in\Univ0$, every group homomorphism
$\pi\colon G\to\LinIsom{\mathcal H}$ and every $\xi\in\mathcal H$ with $\nrm\xi=1$ and
$\nrm{\pi(q)\xi-\xi}<\kappa$ for all $q\in Q$, there is $\eta\in\mathcal H$ with $\eta\ne0$ and
$\pi(g)\eta=\eta$ for all $g\in G$.
\end{definition}
% Lean: HasPropertyT (B0062/Statements/Main.lean)

\subsection{Minors and the obstruction at a generating set}\label{sec:defs-minors}

\begin{definition}\label{def:minor}
Let $R$ be a commutative ring, $n\in\N$ and $A\in M_n(R)$. For subsets $I,J\subseteq\nset n$ with
$\card I=\card J=t$, enumerate them increasingly as $i_0<\dots<i_{t-1}$ and $j_0<\dots<j_{t-1}$, and
let the \emph{minor} $\minor IJA$ be the determinant of the $t\times t$ matrix
$(A_{i_a,j_b})_{a,b\in\nset t}$; for $\card I\ne\card J$ let $\minor IJA=0$. In particular
$\minor\emptyset\emptyset A=1$. If $R$ is a field, let
\[
\mc A=\card{\{(I,J):I,J\subseteq\nset n,\ \minor IJA\ne0\}}
\]
be the number of ordered pairs of a row set and a column set with nonzero minor. Then
$\mc A\ge1$.
\end{definition}
% Lean: minor, minorCount (batches/B0139/B0034/Statements/Main.lean), minor_empty, one_le_minorCount (batches/B0139/B0034/Basic/Minor.lean)

\begin{definition}\label{def:monomial}
A matrix $P\in M_n(R)$ over a ring $R$ is \emph{monomial} if every row and every column of $P$
contains exactly one nonzero entry.
\end{definition}
% Lean: IsMonomial (batches/B0139/B0034/Statements/Main.lean)

\begin{definition}\label{def:obstruction}
Let $G\in\Univ u$ be a group and $S\subseteq G$. We write $\Nob vGS$ for the following statement:
for every function $c\colon G\to\R$ with $c(g)>0$ for every $g\ne1$ there are a finite set
$F\subseteq G$ and a real number $\eta>0$ such that for every field $k\in\Univ v$, every $n\in\N$
and every map $\theta\colon G\to\GL_n(k)$ with $n>0$ and $\theta(1)=1$, if
\[
\rk\bigl(\theta(gh)-\theta(g)\theta(h)\bigr)\le\eta n\quad\text{for all }g,h\in F
\qquad\text{and}\qquad
c(g)\,n\le\rk\bigl(\theta(g)-1\bigr)\quad\text{for all }g\in F\setminus\{1\},
\]
then there is $s\in S$ with
\[
(1+\eta)\,n\le\log_2\mc{\theta(s)}.
\]
\end{definition}
% Lean: RankModelsNeedManyMinors (B0139/Statements/Main.lean)

\section{The dyadic group and its generators}\label{sec:group}

% The dyadic group and its generators (Parts 1 and 2 of the blueprint)
This section collects in \cref{prop:gen-V} the facts on $\Dy$, $\Zq$, $\Heis$, $U$ and $V$ on which
the later sections rest: the three classes $a_0$, $b_0$, $j_0$ of $\Zq$ and the action of the maps
$\zA i$ on them, which enter the eight relations of \cref{sec:nonsofic}; the central subgroup
$\zeta(\Zq)$ of $\Heis$, which stays central in $U$ and consists of commutators, so that it gives
scalar matrices in the elementary groups of \cref{sec:nonsofic}; the realisation of $\alpha_i$ by
conjugation with $y_i$; and a finite generating set of $V$. The maps $X\colon\Dy^3\to\Heis$,
$Y\colon\Dy\to\Heis$ and $\zeta\colon\Zq\to\Heis$ are the coordinate inclusions $\Xv v=(v,0,0)$,
$\Yt t=(0,t,0)$ and $\zc z=(0,0,z)$, and $a_0=\cls{e_1}$, $b_0=\cls{e_2}$, $j_0=\cls{\tfrac12e_0}$.

\begin{proposition}\label{prop:gen-V}
\begin{enumerate}[label=(\alph*)]
\item For every $x\in\Dy$ there are $k\in\N$ and $m\in\Z$ with $2^kx=m$.
\item For every $x\in\Dy$ there are $k\in\N$ and $m\in\Z$ with $x=m\,(\tfrac12)^k$.
\item For $w\in\Dy^3$ we have $\cls w=0$ if and only if $w_1=0$, $w_2=0$ and $w_0\in\Z$.
\item $j_0\ne0$, $j_0+j_0=0$, and for $n\in\Z$ the equation $na_0=0$ implies $n=0$.
\item The maps $X$, $Y$ and $\zeta$ are group homomorphisms from the additive groups $\Dy^3$,
$\Dy$ and $\Zq$ to $\Heis$. The map $\zeta$ is injective, $\zc z\,x=x\,\zc z$ for all
$z\in\Zq$ and $x\in\Heis$, and $\Cen(\Heis)=\zeta(\Zq)$.
\item For $v\in\Dy^3$, $t\in\Dy$ and $z\in\Zq$,
\[
\comm{\Xv v}{\Yt t}=\zc{\cls{tv}},\qquad (v,t,z)=\Xv v\,\Yt t\,\zc{z-\cls{tv}}.
\]
\item For $v\in\Dy^3$, $t\in\Dy$ and $z\in\Zq$,
\[
\dil(\zc z)=\zc z,\quad \dil(\Yt t)=\Yt{\tfrac12t},\quad \dil(\Xv v)=\Xv{2v},\quad
\dil^{-1}(\Xv v)=\Xv{\tfrac12v};
\]
for every $k\in\N$, $\dil^k(\Yt t)=\Yt{(\tfrac12)^kt}$ and
$\dil^{-k}(\Xv v)=\Xv{(\tfrac12)^kv}$; and for every $k\in\Z$, $\dil^k(\zc z)=\zc z$.
\item The matrices of \cref{def:actions} satisfy
\[
\begin{gathered}
A_1e_1=e_1-e_2,\quad A_1e_2=e_2,\quad A_2e_2=e_2-e_1,\quad A_2e_1=e_1,\\
A_3e_1=\tfrac12e_1,\quad A_3e_2=2e_2,\quad A_4e_1=\tfrac12e_0+e_1.
\end{gathered}
\]
\item The maps $\zA i$ satisfy
\[
\begin{gathered}
\zA1a_0=a_0-b_0,\quad \zA1b_0=b_0,\quad \zA2b_0=b_0-a_0,\quad \zA2a_0=a_0,\\
\zA3(a_0+a_0)=a_0,\quad \zA3b_0=b_0+b_0,\quad \zA4a_0=j_0+a_0.
\end{gathered}
\]
\item For $i=1,2,3,4$ and $z\in\Zq$, $\alpha_i(\zc z)=\zc{\zA iz}$ in $\Heis$.
\item For $x\in\Heis$ and $k\in\N$, in $U$,
\[
s^kxs^{-k}=\dil^k(x),\qquad s^{-k}xs^{k}=\dil^{-k}(x).
\]
\item The map $\Zq\to U$, $z\mapsto\zc z$, is an injective group homomorphism from the additive
group $\Zq$, and $\zc z\,u=u\,\zc z$ for all $z\in\Zq$ and $u\in U$.
\item For $i=1,2,3,4$, $u\in U$ and $z\in\Zq$, in $V$ and in $U$ respectively,
\[
y_iuy_i^{-1}=\alpha_i(u),\qquad \alpha_i(\zc z)=\zc{\zA iz}.
\]
\item The five elements $s$, $\Xv{e_0}$, $\Xv{e_1}$, $\Xv{e_2}$, $\Yt1$ generate $U$, and these
five elements together with $y_1,\dots,y_4$ generate $V$. In particular $\FG U$ and $\FG V$.
\end{enumerate}
\end{proposition}
% Lean: half_add_half, exists_two_pow_mul_eq_int, exists_eq_intCast_mul_half_pow, mk_eq_zero_iff, a₀, b₀, j₀, j₀_ne_zero, j₀_add_j₀, zsmul_a₀_eq_zero, mA_zero_e₁, mA_zero_e₂, mA_one_e₂, mA_one_e₁, mA_two_e₁, mA_two_e₂, mA_three_e₁, zmap_zero_a₀, zmap_zero_b₀, zmap_one_b₀, zmap_one_a₀, zmap_two_a₀, zmap_two_b₀, zmap_three_a₀ (B0062/Group/Dyadic.lean), zeta, vHom, tHom, zeta_injective, zeta_comm, commutator_vHom_tHom, eq_vHom_mul_tHom_mul_zeta, dilation_zeta, dilation_tHom, dilation_vHom, dilation_inv_vHom, dilation_pow_tHom, dilation_inv_pow_vHom, zpow_apply_eq_self, dilation_zpow_zeta, act_zeta (B0062/Group/Heis.lean), center_heis, mk_smul_eq_zero_of_mem_center, t_eq_zero_of_mem_center, v_eq_zero_of_mem_center (P0027/Corollaries.lean), ι₀, sgen, zU, ιV, yhat, conj_pow_eq, sgen_conj, sgen_inv_conj, sgen_pow_conj, sgen_inv_pow_conj, inr_conj_zU, zU_central, zU_add, zU_zero, zU_injective, actU_ι₀, actU_zU, yhat_conj (B0062/Group/Ambient.lean), genU, genV, closure_genU, closure_genV, fg_U, fg_V (B0062/Group/FG.lean)

\begin{proof}
(a)--(d) The set of rational numbers $x$ with $2^kx\in\Z$ for some $k\in\N$ contains $\tfrac12$,
$0$ and $1$, and it is closed under negation, sums and products, since $2^kx=m$ and $2^ly=n$ give
$2^{k+l}(x+y)=2^lm+2^kn$ and $2^{k+l}xy=mn$. It therefore contains $\Dy$, which is (a), and (b)
is (a) read in $\Q$. Since $\Z e_0=\{ne_0:n\in\Z\}$, (c) holds. By (c), $j_0=0$ would give
$\tfrac12\in\Z$; $j_0+j_0=\cls{e_0}=0$; and $na_0=\cls{ne_1}=0$ forces the coordinate $n$ of
$ne_1$ at $1$ to vanish. This is (d).

(e)--(g) In the product of \cref{def:heis} the correction term $\cls{rv}$ of $(v,t,z)(w,r,z')$
vanishes when $r=0$ or $v=0$. Hence $X$, $Y$ and $\zeta$ are additive, $\zeta$ is injective as $z$
is the third coordinate of $\zc z$, and $\zc z$ commutes with every element of $\Heis$.
Conversely let $x=(v,t,z)$ be central. Comparing third coordinates in $x\Yt r=\Yt rx$ gives
$\cls{rv}=0$ for every $r\in\Dy$, and in $x\Xv{e_1}=\Xv{e_1}x$ it gives $\cls{te_1}=0$, so $t=0$
by (c). For $r=1$, (c) gives $v_1=v_2=0$ and $v_0=n\in\Z$; for $r=(\tfrac12)^{\abs n}$ it gives
$n=2^{\abs n}n'$ with $n'\in\Z$, and since $\abs n<2^{\abs n}$ this forces $n=0$. Hence
$x=\zc z$. Further
$\Xv v\Yt t=(v,t,\cls{tv})$; multiplying on the right by $\Xv{-v}$ and then by $\Yt{-t}$ gives
$\comm{\Xv v}{\Yt t}=\zc{\cls{tv}}$, and multiplying $(v,t,\cls{tv})$ by $\zc{z-\cls{tv}}$ gives the
factorisation. The identities for $\dil$ follow from its definition, those for $k\in\N$ by
induction on $k$, and an element fixed by an automorphism $f$ is fixed by $f^{-1}$ and hence by
every $f^k$, $k\in\Z$.

(h)--(j) The vector $A_ie_j$ is the column $j$ of $A_i$, which gives (h). Passing to classes gives
(i), with $\cls{\tfrac12e_0+e_1}=j_0+a_0$, $A_3(e_1+e_1)=e_1$ and $A_3e_2=e_2+e_2$. By
\cref{def:actions}, $\alpha_i(0,0,z)=(0,0,\zA iz)$, which is (j).

(k)--(m) The product of $U$ gives $sxs^{-1}=\dil(x)$ and $s^{-1}xs=\dil^{-1}(x)$, and (k) follows by
induction on $k$. Every $u\in U$ is a product $xs^n$ with $x\in\Heis$; $\zc z$ commutes with $x$
by (e) and with $s^n$, as $s^n\zc zs^{-n}=\dil^n(\zc z)=\zc z$ by the product of $U$ and (g); with
(e) this gives (l). The first identity of (m) is the product of $V$, since $\alpha_{y_i}=\alpha_i$,
and the second is (j), as $\alpha_i$ on $U$ restricts to $\alpha_i$ on $\Heis$.

(n) Let $G'\subseteq U$ be the subgroup generated by the five elements. The dilation supplies the
denominators of $\Dy$: by (k) and (g),
\[
\Xv{(\tfrac12)^ke_i}=s^{-k}\Xv{e_i}s^k\in G',\qquad \Yt{(\tfrac12)^k}=s^k\Yt1s^{-k}\in G'
\]
for $k\in\N$ and $i\in\nset3$, and by (b) and (e) every $\Xv{ce_i}$ and every $\Yt c$, $c\in\Dy$, is
an integer power of one of these elements. Hence $\Xv v=\Xv{v_0e_0}\Xv{v_1e_1}\Xv{v_2e_2}\in G'$
and $\Yt t\in G'$ for all $v$ and $t$.
The central part needs no further generator, since $\zc{\cls w}=\comm{\Xv w}{\Yt1}\in G'$ by (f).
By the factorisation of (f), $\Heis\subseteq G'$, and as $s\in G'$, $G'=U$. In $V$ the subgroup
generated by the nine elements contains $U$ and $\Fr4=\gen{y_1,\dots,y_4}$, and every element of
$V$ is a product $uw$ with $u\in U$ and $w\in\Fr4$.
\end{proof}

The groups $\Zq$, $\Heis$, $U$ and $V$ are countable, $\GL_n(R)$ is countable for every countable
ring $R$ and every $n\in\N$, and $\PK K$ is countable for every countable commutative ring
$K\in\Univ0$, since $\gr KV$ consists of finitely supported functions on the countable group $V$.
% Lean: instCountableZ, instCountableHeis, instCountableMultiplicativeInt, instCountableU, instCountableV, countable_GL (B0062/Group/Countable.lean), countable_EL4 (B0062/Criterion/Main.lean), EL_eq_elementaryGroup (B0062/Elementary/Basic.lean)

\section{Eight normalizers and nonsoficity}\label{sec:nonsofic}

% Elementary groups and property (T) (Part 12 of the blueprint)
\subsection{Elementary groups and property (T)}\label{sec:elementary}

This subsection collects the facts about the elementary groups $\EL_n(R)$ of \cref{def:EL} that the
rest of the section uses: finite generation for finitely generated coefficient rings and $n\ge3$,
identities for diagonal matrices of units inside $\EL_n(R)$, and property (T). A ring $R$ is
\emph{finitely generated} if there is a finite set $R_0\subseteq R$ such that the only subring of $R$
containing $R_0$ is $R$ itself. A \emph{Kazhdan pair} for a group $G$ is a pair $(Q,\kappa)$ of a
finite set $Q\subseteq G$ and a real number $\kappa>0$ with the property required in
\cref{def:propT}; so for a group $G\in\Univ0$, $\PT G$ holds if and only if $G$ has a Kazhdan
pair, with the same finite set and constant.
% Lean: kazhdanPair_of_hasPropertyT (B0062/Elementary/PropT.lean), hasPropertyT_of_kazhdanPair (P0027/Corollaries.lean), SoficGroups.KazhdanPair (batches/B0062/NonSoficSlice/Part1.lean)
For a ring $R$, $n\in\N$ and
$d=(d_0,\dots,d_{n-1})$ with $d_i\in R^\times$, let $\diag(d)\in M_n(R)$ be the diagonal matrix
with entries $d_0,\dots,d_{n-1}$; for distinct $i,j\in\nset n$ and $u\in R^\times$ let
$\diag_{ij}(u)=\diag(d)$ with $d_i=u$, $d_j=u^{-1}$ and $d_k=1$ for $k\ne i,j$.

\begin{lemma}\label{lem:EL-fg}
Let $R$ be a ring and $n\in\N$.
\begin{enumerate}
\item For distinct $i,j\in\nset n$ and $r,r'\in R$ one has $\Eij ijr\Eij ij{r'}=\Eij ij{r+r'}$
and $\Eij ij0=I$. In particular $\Eij ijr\in\GL_n(R)$ with inverse $I-\eij ijr=\Eij ij{-r}$, and
$\EL_n(R)$ is the subgroup of $\GL_n(R)$ generated by the units $\Eij ijr$, $i\ne j$, $r\in R$.
\item For pairwise distinct $i,j,p\in\nset n$ and $r,r'\in R$,
$\comm{\Eij ipr}{\Eij pj{r'}}=\Eij ij{rr'}$.
\item Let $n\ge3$ and let $B$ be a subgroup of $\GL_n(R)$ with $\Eij ij1\in B$ for all distinct
$i,j\in\nset n$. Then the set of $a\in R$ such that $\Eij ija\in B$ for all distinct
$i,j\in\nset n$ is a subring of $R$.
\item If $R$ is finitely generated and $n\ge3$, then $\FG{\EL_n(R)}$.
\item If $G$ is a finitely generated group, then the rings $\gr\Z G$ and $\gr{(\Zm\ell)}G$, for
every $\ell\in\N$, are finitely generated.
\item For $d,d'\in(R^\times)^n$ the matrix $\diag(d)$ lies in $\GL_n(R)$, and
$\diag(d)\diag(d')=\diag(dd')$, $\diag(1,\dots,1)=I$ and $\diag(d)^{-1}=\diag(d^{-1})$, where
products and inverses of tuples are taken coordinatewise.
\item For distinct $i,j\in\nset n$ and $u\in R^\times$,
$\Eij iju\,\Eij ji{-u^{-1}}\,\Eij iju\cdot\Eij ij{-1}\,\Eij ji1\,\Eij ij{-1}=\diag_{ij}(u)$; in
particular $\diag_{ij}(u)\in\EL_n(R)$.
\item For pairwise distinct $p,q,r\in\nset n$ and $u,w\in R^\times$,
$\comm{\diag_{pq}(u)}{\diag_{pr}(w)}=\diag(d)$, where $d_p=\comm uw$ and $d_k=1$ for $k\ne p$; this
element lies in $\EL_n(R)$.
\item For $u,w\in R^\times$ the scalar matrix $\diag(\comm uw,\comm uw,\comm uw)$ lies in $\EL_3(R)$.
\item For $d\in(R^\times)^n$, distinct $i,j\in\nset n$ and $r\in R$,
$\diag(d)\,\Eij ijr\,\diag(d)^{-1}=\Eij ij{d_i\,r\,d_j^{-1}}$.
\end{enumerate}
\end{lemma}
% Lean: EL_eq_elementaryGroup (B0062/Elementary/Basic.lean), GroupApproximation.elementaryUnit, GroupApproximation.elementaryUnit_mul, GroupApproximation.elementaryUnit_zero, GroupApproximation.elementaryUnit_mem, GroupApproximation.elementaryGroup, GroupApproximation.elementaryUnit_commutator (batches/B0062/GroupApproximation/Leavitt/ElementaryGroup.lean), GroupApproximation.IsFinitelyGeneratedRing (batches/B0062/GroupApproximation/PropertyT/FinitelyGeneratedRing.lean), elementaryCoefficients, elementaryGroup_fg, isFinitelyGeneratedRing_int, isFinitelyGeneratedRing_zmod (B0062/Elementary/FG.lean), diagUnit, diagUnit_val, diagUnit_mul, diagUnit_one, diagUnit_inv, whitehead, diagUnit_mem, diagUnit_commutator, diagUnit_commutator_mem, scalar_commutator_mem, diagUnit_conj_elementaryUnit (B0062/Elementary/Basic.lean), single_mul_single_eq (private, B0062/Elementary/Basic.lean), weyl_eq (private, B0062/Elementary/Basic.lean), single_diag_eq (private, B0062/Elementary/Basic.lean)

\begin{proof}
We use the product rule for matrix units: $\eij abc\,\eij{a'}{b'}{c'}$ is $\eij a{b'}{cc'}$ if
$b=a'$ and $0$ otherwise.

(1) Since $\eij ijr\eij ij{r'}=0$ for $i\ne j$, $(I+\eij ijr)(I+\eij ij{r'})=I+\eij ij{r+r'}$. A unit
is determined by its matrix, so the two descriptions of the generators of $\EL_n(R)$ agree.

(2) With $x=\eij ipr$, $y=\eij pj{r'}$ and $z=xy=\eij ij{rr'}$ one has $x^2=y^2=yx=zx=zy=0$, so
$(I+x)(I+y)(I-x)(I-y)=(I+x+y+z)(I-x)(I-y)=(I+y+z)(I-y)=I+z$.

(3) The set contains $1$, and $0$ by (1); it is closed under sums and negatives by (1), and under
products by (2), choosing for $i\ne j$ an index $p\notin\{i,j\}$, which exists since $n\ge3$.

(4) Let $R_0$ generate $R$ and let $B$ be the subgroup generated by the finitely many $\Eij ija$
with $i\ne j$ and $a\in R_0\cup\{1\}$. By (3) the coefficients $a$ with $\Eij ija\in B$ for all
$i\ne j$ form a subring containing $R_0$, hence all of $R$; so $B=\EL_n(R)$.

(5) A finitely generated group is generated as a monoid by a finite set, a generating set together
with the inverses, so $\gr\Lambda G$ is generated as a $\Lambda$-algebra by the finitely many
corresponding basis elements. For $\Lambda=\Z$ and $\Lambda=\Zm\ell$ every subring contains the
image of $\Lambda$, so these elements generate $\gr\Lambda G$ as a ring.

(6) Diagonal matrices multiply coordinatewise.

(7) For $ab=ba=-1$, $x=\eij ija$ and $y=\eij jib$, the product rule gives $x^2=0$, $xy=\eij ii{-1}$,
$yx=\eij jj{-1}$ and $xyx=-x$, so
$(I+x)(I+y)(I+x)=I+\eij ija+\eij jib+\eij ii{-1}+\eij jj{-1}$, the matrix that agrees with $I$
outside the rows and columns $i,j$ and has there the block
$\left(\begin{smallmatrix}0&a\\b&0\end{smallmatrix}\right)$. For $(a,b)=(u,-u^{-1})$ and $(a,b)=(-1,1)$
the product of the two blocks is $\left(\begin{smallmatrix}u&0\\0&u^{-1}\end{smallmatrix}\right)$,
and outside the rows and columns $i,j$ both factors agree with $I$.

(8) By (6) the commutator is $\diag(e)$ with $e_k=c_kc'_kc_k^{-1}c_k'^{-1}$, where $c$ and $c'$ are
the tuples of $\diag_{pq}(u)$ and $\diag_{pr}(w)$. At $k=p$ this is $\comm uw$, at $k=q$ it is
$u^{-1}\cdot1\cdot u\cdot1=1$, at $k=r$ it is $1\cdot w^{-1}\cdot1\cdot w=1$, and it is $1$ at every
other $k$. Membership follows from (7).

(9) By (6) the scalar matrix is the product of the three matrices of (8) with $p=0,1,2$ and
$\{q,r\}=\nset3\setminus\{p\}$.

(10) The entry of $\diag(d)M\diag(d)^{-1}$ at $(a,b)$ is $d_aM_{ab}d_b^{-1}$.
\end{proof}

Part (9) explains the choice of the central elements in \cref{sec:nonsofic}: a scalar matrix of a
unit lies in $\EL_3(R)$ once the unit is a commutator of units, and the central elements
$\zc z$ of $\Heis$ are commutators $\comm{\Xv v}{\Yt1}$ (\cref{prop:gen-V}(f)), so their scalar
matrices lie in $\EL_3(\gr KU)$ (\cref{prop:center}(3)).

Property (T) of elementary groups is the theorem of Ershov and Jaikin-Zapirain
\cite[Theorem~1.1]{EJ}, together with the passage to surjective images, in the form proved in Lean
in GroupApproximation \cite{GA} and batch \texttt{B0062}.

\begin{theorem}\label{thm:ejz}
Let $A\in\Univ0$ be a finitely generated ring, $n\ge3$, $S\in\Univ0$ a group and
$f\colon\EL_n(A)\to S$ a surjective group homomorphism. Then $\PT S$.
\end{theorem}
% Lean: hasPropertyT_elementaryGroup, hasPropertyT_of_real, kazhdanPair_of_hasPropertyT (B0062/Elementary/PropT.lean), GroupApproximation.Pestov91.hasKazhdanPropertyT_of_surjective (batches/B0062/GroupApproximation/Pestov91/Kazhdan.lean), GroupApproximation.HasKazhdanPropertyT, GroupApproximation.IsKazhdanPair (batches/B0062/GroupApproximation/Kazhdan/Kazhdan.lean), SoficGroups.KazhdanPair (batches/B0062/NonSoficSlice/Part1.lean)

\begin{proof}
GroupApproximation proves that $S$ has a finite set $Q$ and $\varepsilon>0$ such that every
orthogonal representation of $S$ on a complete real inner product space in $\Univ0$ with a unit
vector moved by less than $\varepsilon$ by every $q\in Q$ has a nonzero invariant vector; here
$\EL_n(A)$ is the same subgroup of $\GL_n(A)$ by \cref{lem:EL-fg}(1). A complete complex inner
product space $\mathcal H$ with the real inner product $\operatorname{Re}\langle x,y\rangle$ is a
complete real inner product space with the same norm, and every unitary representation of $S$ on
$\mathcal H$ is an orthogonal one. Hence $(Q,\varepsilon)$ satisfies the condition of
\cref{def:propT}.
\end{proof}

% Eight normalizers and nonsoficity (Parts 13 to 15 of the blueprint)
\subsection{The subgroup and its centre}\label{sec:nonsofic-gamma}

This and the following subsections prove that $\PK K$ is not sofic for every nontrivial countable commutative
ring $K$ for which $\gr KU$ is a finitely generated ring. The argument verifies the hypotheses of
Burton's eight-normalizer criterion \cite[Theorem~3]{Burton}, in the form proved in the library
HNS \cite{HNS} shipped with batch \texttt{B0062}, for a subgroup $\Gam$ of $\PK K$: $\Gam$ is the
image of $\EL_3(\gr KU)$ padded by an identity entry. For nontrivial $K$, the centre of $\Gam$
contains the embedded subgroup $\cz(\Zq)$, and the four free generators $y_i$ of $V$ act on $\Gam$
by conjugation through diagonal matrices of $\PK K$.

Throughout this subsection and \cref{sec:nonsofic-eight,sec:nonsofic-criterion}, $K\in\Univ0$ is a
commutative ring; by \cref{lem:EL-fg}(1), $\PK K=\EL_4(\gr KV)$ is the subgroup of $\GL_4(\gr KV)$
generated by the units $\Eij ijr$ with $i\ne j$ and $r\in\gr KV$. We regard $U$ as a subgroup of $V$
(\cref{def:V}) and let $\jm\colon\gr KU\to\gr KV$ be the ring homomorphism
$\jm(r)=\sum_{u\in\supp r}r_u\bu u$ induced by the inclusion. For $i=1,2,3,4$ let
$Y_i=\bu{y_i}\in\gr KV$, and let $\ahat i$ be the ring automorphism of $\gr KU$ induced by the
automorphism $\alpha_i$ of $U$ (\cref{def:actions}), $\ahat i(r)=\sum_{u\in\supp r}r_u\bu{\alpha_i(u)}$,
with inverse $\ahat i^{-1}$ induced by $\alpha_i^{-1}$. A ring homomorphism applied to a matrix acts
on each entry. The map $z_U\colon\Zq\to U$, $z\mapsto\zc z$, and the elements $a_0,b_0,j_0\in\Zq$ are
those of \cref{prop:gen-V}.

We use three elementary facts: for every commutative ring $\Lambda$ and group $G$ the map
$g\mapsto\bu g$ is a homomorphism into the units of $\gr\Lambda G$; for a unit $w$ of a ring $R$ the
map $r\mapsto wrw^{-1}$ is a ring endomorphism of $R$; and a ring homomorphism $f$ applied entrywise
maps $\diag(d)$ to $\diag(f(d_0),\dots,f(d_{n-1}))$. For $M\in\GL_3(\gr KU)$ let
$\gamma(M)\in M_4(\gr KV)$ be the matrix with $\gamma(M)_{ab}=\jm(M_{ab})$ for $a,b\in\nset3$,
$\gamma(M)_{33}=1$ and $\gamma(M)_{a3}=\gamma(M)_{3a}=0$ for $a\in\nset3$; let
$\Gam=\gamma(\EL_3(\gr KU))$, and for $z\in\Zq$ let
\[
C(z)=\diag\bigl(\bu{z_U(z)},\bu{z_U(z)},\bu{z_U(z)}\bigr)\in\GL_3(\gr KU),
\qquad \cz(z)=\gamma(C(z)).
\]

\begin{proposition}\label{prop:center}
Let $z,z'\in\Zq$.
\begin{enumerate}
\item For $u\in U$, $\jm(\bu u)=\bu u$. For $i=1,2,3,4$ and $r\in\gr KU$,
$Y_i\,\jm(r)\,Y_i^{-1}=\jm\bigl(\ahat i(r)\bigr)$.
\item The map $\gamma\colon\GL_3(\gr KU)\to\GL_4(\gr KV)$ is a group homomorphism with
$\gamma(\Eij pqr)=\Eij pq{\jm(r)}$ for distinct $p,q\in\nset3$ and $r\in\gr KU$; consequently
$\Gam$ is a subgroup of $\PK K$.
\item $C(z)\in\EL_3(\gr KU)$; hence $\cz(z)\in\Gam$.
\item $C(z+z')=C(z)C(z')$, $C(0)=I$, and $C(z)_{aa}=\bu{z_U(z)}$ for $a\in\nset3$.
\item $MC(z)=C(z)M$ for every $M\in\GL_3(\gr KU)$.
\item $\cz(z+z')=\cz(z)\cz(z')$, $\cz(0)=1$, $\cz(-z)=\cz(z)^{-1}$ and
$\cz(z-z')=\cz(z)\cz(z')^{-1}$; and $\cz(z)$ lies in the centre $\Cen(\Gam)$ of $\Gam$.
\item The element $j=\cz(j_0)$ satisfies $jj=1$.
\item If $K$ is nontrivial, then $\cz$ is injective, $j\ne1$, and $\Gam$ is infinite.
\item If $\gr KU$ is a finitely generated ring, then $\Gam$ has a Kazhdan pair and $\Gam$ is
generated by a finite set.
\end{enumerate}
\end{proposition}
% Lean: gUnitHom, gUnit, gUnit_val, gUnit_inv_val, innerHom, innerHom_apply, incl, incl_of, incl_conj_yhat (B0062/GroupRing.lean), map_diagUnit, EL4, glPad, glPad_apply_emb, glPad_elementaryUnit, gammaHom, Gam, padHom_apply_emb, czMat, czMat_mem, czMat_add, czMat_zero, czMat_comm, czMat_apply_self, cz, cz_val, cz_add, cz_zero, cz_neg, cz_sub, cz_mem_center, cz_injective, j_sq, j_ne_one, gam_infinite, gam_kazhdanPair, gam_fg (B0062/Criterion/Gamma.lean), kazhdanPair_of_hasPropertyT (B0062/Elementary/PropT.lean), GroupApproximation.ElementaryPadding.padHom_apply, GroupApproximation.ElementaryPadding.padUnitHom_elementaryUnit, GroupApproximation.ElementaryPadding.elementaryPad (batches/B0062/GroupApproximation/Steinberg/ElementaryIndexPadding.lean), GroupApproximation.elementaryMatrixUnitMap_elementaryUnit, GroupApproximation.elementaryGroupMap (batches/B0062/GroupApproximation/Leavitt/ElementaryGroup.lean)

\begin{proof}
(1) Both $r\mapsto Y_i\jm(r)Y_i^{-1}$ and $r\mapsto\jm(\ahat i(r))$ are ring homomorphisms
$\gr KU\to\gr KV$, so it suffices to compare them on the elements $c\bu1$, $c\in K$, and $\bu u$,
$u\in U$, whose products span $\gr KU$. Both fix $c\bu1$, which is central since $K$ is commutative.
On $\bu u$ the first gives $\bu{y_iuy_i^{-1}}$ and the second $\bu{\alpha_i(u)}$, and
$y_iuy_i^{-1}=\alpha_i(u)$ by \cref{prop:gen-V}(m).

(2) The map $\gamma$ is $M\mapsto\jm(M)$, multiplicative and unital since $\jm$ is a ring
homomorphism, followed by $M\mapsto\left(\begin{smallmatrix}M&0\\0&1\end{smallmatrix}\right)$,
multiplicative and unital by block multiplication. It sends the generators $\Eij pqr$ of
$\EL_3(\gr KU)$ to generators of $\PK K$.

(3) Choose $v\in\Dy^3$ with $z=\cls v$. By \cref{prop:gen-V}(f), $\comm{\Xv v}{\Yt1}=\zc z$ in
$\Heis$, and the homomorphism $g\mapsto\bu g$ gives
$\bu{z_U(z)}=\comm{\bu{\Xv v}}{\bu{\Yt1}}$ in the units of $\gr KU$. So $C(z)$ is the scalar matrix
of a commutator of units, and \cref{lem:EL-fg}(9) gives $C(z)\in\EL_3(\gr KU)$.

(4) The maps $z_U$ (\cref{prop:gen-V}(l)) and $g\mapsto\bu g$ are homomorphisms; apply
\cref{lem:EL-fg}(6).

(5) The entries at $(a,b)$ are $M_{ab}\bu{z_U(z)}$ and $\bu{z_U(z)}M_{ab}$, which agree because
$z_U(z)$ is central in $U$ (\cref{prop:gen-V}(l)).

(6) The identities follow from (4) and (2). Every element of $\Gam$ is $\gamma(x)$ with
$x\in\EL_3(\gr KU)$, and $\gamma(x)\cz(z)=\gamma(xC(z))=\gamma(C(z)x)=\cz(z)\gamma(x)$ by (5).

(7) By \cref{prop:gen-V}(d), $j_0+j_0=0$; apply (6).

(8) By (2), (4) and (1), the $(0,0)$-entry of $\cz(z)$ is $\jm(\bu{z_U(z)})=\bu{z_U(z)}$. If $1\ne0$
in $K$, distinct elements of $V$ have distinct basis elements, so $\cz(z)=\cz(z')$ implies
$z_U(z)=z_U(z')$ and $z=z'$, since $z_U$ is injective (\cref{prop:gen-V}(l)). As $j_0\ne0$ (\cref{prop:gen-V}(d)) and
$\cz(0)=1$, $j\ne1$; and $n\mapsto\cz(na_0)$ is injective on $\Z$ because $a_0$ has infinite order
(\cref{prop:gen-V}(d)), so $\Gam$ is infinite.

(9) The map $x\mapsto\gamma(x)$ from $\EL_3(\gr KU)$ onto $\Gam$ is a surjective homomorphism, and
$\gr KU\in\Univ0$. By \cref{thm:ejz} with $n=3$, $\PT\Gam$, so $\Gam$ has a Kazhdan pair
(\cref{def:propT}). By \cref{lem:EL-fg}(4) with $n=3$, $\EL_3(\gr KU)$ is finitely generated, and so
is its image $\Gam$.
\end{proof}

\subsection{Eight normalizers}\label{sec:nonsofic-eight}

For $i=1,2,3,4$ let
\[
N_i=\diag\bigl(Y_i,Y_i,Y_i,Y_i^{-3}\bigr)\in\GL_4(\gr KV).
\]
The fourth coordinate makes every unit of $\gr KV$ available: by \cref{lem:normalizers}(1),
$N_i$ is a product of the matrices $\diag_{a3}(Y_i)$, which lie in $\PK K$ for every unit by
\cref{lem:EL-fg}(7), whereas the scalar matrices $C(z)$ of size three lie in the elementary group
because their entries are commutators (\cref{prop:center}(3)).

\begin{lemma}\label{lem:normalizers}
Let $i\in\{1,2,3,4\}$.
\begin{enumerate}
\item $N_i=\diag_{03}(Y_i)\,\diag_{13}(Y_i)\,\diag_{23}(Y_i)$; in particular $N_i\in\PK K$.
\item If $M\in\EL_3(\gr KU)$, then $\ahat i(M)\in\EL_3(\gr KU)$ and
$\ahat i^{-1}(M)\in\EL_3(\gr KU)$. For every $M\in\GL_3(\gr KU)$,
$\ahat i\bigl(\ahat i^{-1}(M)\bigr)=M$.
\item For every $M\in\EL_3(\gr KU)$,
$N_i\,\gamma(M)\,N_i^{-1}=\gamma\bigl(\ahat i(M)\bigr)$.
\item For every $g\in\Gam$, both $N_igN_i^{-1}$ and $N_i^{-1}gN_i$ lie in $\Gam$. Consequently
$\beta_i(g)=N_igN_i^{-1}$ defines an automorphism $\beta_i$ of $\Gam$, with inverse
$g\mapsto N_i^{-1}gN_i$.
\item For $z\in\Zq$, $\ahat i(C(z))=C(\zA iz)$, $\beta_i(\cz(z))=\cz(\zA iz)$ and
$\beta_i(\cz(z)^{-1})=\cz(\zA iz)^{-1}$.
\end{enumerate}
\end{lemma}
% Lean: Nmat, Nmat_eq, Nmat_mem, alphaHat, alphaHatInv, alphaHat_mem, alphaHatInv_mem, alphaHat_alphaHatInv, Nmat_conj_glPad, Nact, conj_mem_gam, conj_inv_mem_gam, betaN, betaN_apply, alphaHat_czMat, betaN_cz, betaN_inv_cz (B0062/Criterion/Normalizers.lean), vec_castSuccEmb (private, B0062/Criterion/Normalizers.lean), GroupApproximation.elementaryGroup_map_le (batches/B0062/GroupApproximation/Leavitt/ElementaryGroup.lean)

\begin{proof}
(1) By \cref{lem:EL-fg}(6) the product is $\diag(d)$ with $d_a=Y_i$ for $a\in\nset3$ and
$d_3=Y_i^{-3}$; each factor lies in $\PK K$ by \cref{lem:EL-fg}(7).

(2) Every unital ring homomorphism $f\colon A\to B$ induces a homomorphism
$\EL_3(A)\to\EL_3(B)$, since it takes $\Eij pqr$ to $\Eij pq{f(r)}$. Apply this to the two
endomorphisms $\ahat i$ and $\ahat i^{-1}$ of $\gr KU$. The last identity holds entrywise.

(3) Both sides are group homomorphisms of $M$, by \cref{prop:center}(2), so it suffices to treat
$M=\Eij pqr$ with $p\ne q$ in $\nset3$. The entries of $N_i$ at $p$ and $q$ both equal $Y_i$, so
\cref{lem:EL-fg}(10) and \cref{prop:center}(1), (2) give
\[
N_i\,\Eij pq{\jm(r)}\,N_i^{-1}=\Eij pq{Y_i\jm(r)Y_i^{-1}}=\Eij pq{\jm(\ahat i(r))}
=\gamma\bigl(\ahat i(\Eij pqr)\bigr).
\]

(4) Write $g=\gamma(x)$ with $x\in\EL_3(\gr KU)$. By (3) and (2),
$N_igN_i^{-1}=\gamma(\ahat i(x))\in\Gam$, and $x'=\ahat i^{-1}(x)\in\EL_3(\gr KU)$ satisfies
$N_i\gamma(x')N_i^{-1}=g$, so $N_i^{-1}gN_i=\gamma(x')\in\Gam$.

(5) The matrix $\ahat i(C(z))$ is scalar with entry $\bu{\alpha_i(z_U(z))}$, and
$\alpha_i(z_U(z))=z_U(\zA iz)$ by \cref{prop:gen-V}(m). Then (3) and \cref{prop:center}(3) give
$\beta_i(\cz(z))=\cz(\zA iz)$, and the last identity holds because $\beta_i$ is a homomorphism.
\end{proof}

Let $a=\cz(a_0)$, $b=\cz(b_0)$ and $j=\cz(j_0)$. Consider the eight labels $1m$ and $2m$ for
$m\in\{1,2,3\}$, $D$ and $X$, and attach to each label $\lambda$ an element $t_\lambda\in\PK K$
and an automorphism $\beta_\lambda$ of $\Gam$ as follows:
\[
\begin{array}{c|cccc}
\lambda & 1m & 2m & D & X\\\hline
t_\lambda & N_1^m & N_2^m & N_3 & N_4\\
\beta_\lambda & \beta_1^m & \beta_2^m & \beta_3 & \beta_4
\end{array}
\]

\begin{proposition}\label{prop:eight}
\begin{enumerate}
\item For $i\in\{1,2,3,4\}$, $k\in\N$ and $g\in\Gam$, $\beta_i^k(g)=N_i^kgN_i^{-k}$.
\item For every label $\lambda$ and every $g\in\Gam$, $\beta_\lambda(g)\,t_\lambda=t_\lambda\,g$ in
$\PK K$.
\item For $m\in\{1,2,3\}$,
\[
\beta_{1m}(a)=a\,(b^{-1})^m,\quad \beta_{1m}(b)=b,\quad \beta_{2m}(b)=b\,(a^{-1})^m,\quad
\beta_{2m}(a)=a,
\]
and
\[
\beta_D(aa)=a,\qquad \beta_D(b)=bb,\qquad \beta_X(a)=ja .
\]
\end{enumerate}
\end{proposition}
% Lean: normalizingElement, beta, betaN_pow_apply, beta_spec, rel_s1, rel_s1b, rel_s2, rel_s2a, rel_d, rel_db, rel_x (B0062/Criterion/Normalizers.lean), npow_apply_mul (private, B0062/Criterion/Normalizers.lean), zpow_apply_eq_self (B0062/Group/Heis.lean), HNS.Actor (batches/B0062/HNS/StageFinal.lean)

\begin{proof}
(1) follows by induction on $k$ from \cref{lem:normalizers}(4), and (2) follows from (1).

(3) For an automorphism $f$ of a group, $f(x)=xc$ and $f(c)=c$ imply $f^k(x)=xc^k$ for $k\in\N$,
and $f(x)=x$ implies $f^k(x)=x$ for $k\in\Z$. By \cref{lem:normalizers}(5), \cref{prop:center}(6) and
\cref{prop:gen-V}(h), (i) and (j),
\[
\beta_1(a)=\cz(a_0-b_0)=ab^{-1},\quad \beta_1(b^{\pm1})=b^{\pm1},\quad
\beta_2(b)=\cz(b_0-a_0)=ba^{-1},\quad \beta_2(a^{\pm1})=a^{\pm1},
\]
which gives the relations for $1m$ and $2m$. Further $\beta_3(aa)=\cz(\zA3(a_0+a_0))=\cz(a_0)=a$,
$\beta_3(b)=\cz(b_0+b_0)=bb$ and $\beta_4(a)=\cz(j_0+a_0)=ja$.
\end{proof}

\subsection{The obstruction}\label{sec:nonsofic-criterion}

The criterion of the library HNS is stated for the following predicate of the library
NonSoficSlice \cite{Slice}, in which the errors are strict and normalised and the tolerance is
below $1$. A group $G$ is \emph{strictly sofic} if for every finite set $F\subseteq G$ and every real
number $\varepsilon$ with $0<\varepsilon<1$ there are $m\in\N$ with $m>0$ and a map
$\sigma\colon G\to\Sym(m)$ with $\sigma(1)=1$ such that
\[
\frac{\hd{\sigma(gh)}{\sigma(g)\sigma(h)}}m<\varepsilon\quad\text{for all }g,h\in F,
\qquad
1-\varepsilon<\frac{\hd{\sigma(g)}1}m\quad\text{for all }g\in F\setminus\{1\}.
\]
Every group $G$ with $\Sof G$ is strictly sofic: a map $\sigma$ as in \cref{def:sofic} for $F$ and
the tolerance $\varepsilon/2$ has defects at most $\tfrac\varepsilon2m<\varepsilon m$, and
$\hd{\sigma(g)}1=m-\fix{\sigma(g)}\ge m-\tfrac\varepsilon2m>(1-\varepsilon)m$ for $g\in F\setminus\{1\}$.
% Lean: sofic_of_isSofic (B0062/Sofic/Comparison.lean), SoficGroups.normalizedHamming, SoficGroups.PermutationModel, SoficGroups.GoodOn, SoficGroups.Sofic (batches/B0062/NonSoficSlice/Part1.lean)

\begin{proposition}\label{prop:not-sofic}
If $K\in\Univ0$ is a nontrivial countable commutative ring and $\gr KU$ is a finitely generated
ring, then $\PK K$ is not strictly sofic, and $\neg\Sof{\PK K}$.
\end{proposition}
% Lean: countable_EL4, not_soficGroups_sofic, not_isSofic (B0062/Criterion/Main.lean), sofic_of_isSofic (B0062/Sofic/Comparison.lean), countable_GL (B0062/Group/Countable.lean), SoficGroups.Sofic (batches/B0062/NonSoficSlice/Part1.lean), HNS.not_sofic_of_actors (batches/B0062/HNS/Criterion.lean)

\begin{proof}
We apply Burton's criterion in the form proved in HNS: let $P\in\Univ0$ be a countable group and
$\Gam\le P$ an infinite subgroup that has a Kazhdan pair and is generated by a finite set; let
$a,b,j\in\Cen(\Gam)$ with $jj=1$ and $j\ne1$; and suppose that for each of the eight labels
$\lambda$ there are $t_\lambda\in P$ and an automorphism $\beta_\lambda$ of $\Gam$ with
$\beta_\lambda(g)t_\lambda=t_\lambda g$ for all $g\in\Gam$ and with the seven relations of
\cref{prop:eight}(3). Then $P$ is not strictly sofic.

Take $P=\PK K$, which is countable because $K$ is (\cref{sec:group}), and $\Gam$ of
\cref{prop:center}(2). By \cref{prop:center}(8) and (9), $\Gam$ is infinite, has a Kazhdan pair and
is generated by a finite set; by \cref{prop:center}(6), (7) and (8), $a$, $b$ and $j$ are central in
$\Gam$ with $jj=1\ne j$; and \cref{prop:eight} supplies $t_\lambda$ and $\beta_\lambda$ with the
intertwining identity and the seven relations. Hence $\PK K$ is not strictly sofic, and by the
preceding paragraph $\neg\Sof{\PK K}$.
\end{proof}

\section{Permutation models of group rings}\label{sec:rank}

% Permutation models of group rings (Parts 7 to 9 of the blueprint)
This section and \cref{sec:linsofic} turn sofic approximations of a group $G$ into approximations
of $\EL_4(\gr KG)$ by invertible matrices over a field, with errors measured by rank. An element of
$\gr KG$ is replaced by the corresponding combination of permutation matrices, and a $4\times4$
matrix over $\gr KG$ by the block matrix of these combinations. The present section bounds the
multiplicative error of this replacement from above (\cref{lem:perm-model,lem:block-model}) and the
rank of the replaced matrix from below (\cref{prop:rank-lower,lem:block-lower}).

Throughout this section and \cref{sec:linsofic}, $K$ is a commutative ring, $k$ is a field,
$\iota\colon K\to k$ is a ring homomorphism, $G$ is a group, $I$ is a finite set with $m$ elements
and $\sigma\colon G\to\Sym(I)$ is a function; no further property of $\sigma$ is assumed unless it
is stated. For $p\in\Sym(I)$ and $x\in I$ we write $px=p(x)$. For $r\in\gr KG$ we write $r_v$ for
its coefficient at $v\in G$, so that $r=\sum_{v\in\supp r}r_v\bu v$. Matrices over $k$ are indexed
by finite sets, and $M_X(k)$ is the ring of $X\times X$ matrices. We use the following standard
facts on rank: it is subadditive, the rank of a product is at most the rank of each factor, rank
is unchanged by negation and not increased by multiplication by a scalar, a matrix has rank at
most the number of its nonzero columns, and a matrix with a $T\times T$ submatrix that is diagonal
with nonzero diagonal entries has rank at least $\card T$.

\subsection{Rank and permutation matrices}\label{sec:rank-perm}

\begin{definition}\label{def:block-model}
For $p\in\Sym(I)$ let $\pmat p\in M_I(k)$ be the \emph{permutation matrix} with
$\pmat p_{xy}=1$ if $py=x$ and $\pmat p_{xy}=0$ otherwise. For $r\in\gr KG$ let
$\pmodel r=\sum_{v\in\supp r}\iota(r_v)\,\pmat{\sigma(v)}\in M_I(k)$ be its \emph{permutation
model}, and for $v,w\in G$ let
\[
\dfc vw=\card{\{x\in I:\sigma(vw)x\ne\sigma(v)(\sigma(w)x)\}}=\hd{\sigma(vw)}{\sigma(v)\sigma(w)}
\]
be the \emph{defect} of $\sigma$ at $(v,w)$. For a family $B=(B_{st})_{s,t\in\nset4}$ in $M_I(k)$
let $\asm B\in M_{\nset4\times I}(k)$ be the block matrix with entries
$\asm B_{(s,x),(t,y)}=(B_{st})_{xy}$, and for $p,q\in\nset4$ and $A\in M_I(k)$ let $\blk Apq$ be
$\asm B$ for the family with $B_{pq}=A$ and $B_{st}=0$ otherwise, so that
$\asm B=\sum_{s,t\in\nset4}\blk{B_{st}}st$. For $X\in M_4(\gr KG)$ let
\[
\bmodel X=\asm{\bigl(\pmodel{X_{st}}\bigr)_{s,t\in\nset4}}\in M_{\nset4\times I}(k)
\]
be the \emph{block model} of $X$, and let
\[
\supp X=\bigcup_{s,t\in\nset4}\supp X_{st},\qquad
\ent X=\sum_{s,t\in\nset4}\card{\supp X_{st}},\qquad
\mulc XY=\sum_{s,u,t\in\nset4}\card{\supp X_{st}}\,\card{\supp Y_{tu}}
\]
for $X,Y\in M_4(\gr KG)$.
\end{definition}
% Lean: pmat, permModel, permModelHom, defect (B0062/Linear/Perm.lean), blockInj, blockProj, blk, blockSum, blockModel, entrySupport, mulCount (B0062/Linear/Blocks.lean), entryCount (B0062/Linear/Main.lean)

\begin{lemma}\label{lem:perm-model}
\begin{enumerate}[label=(\alph*)]
\item For $p,q\in\Sym(I)$, $\pmat{pq}=\pmat p\pmat q$, $\pmat1=1$ and
$\rk(\pmat p-\pmat q)\le\card{\{y\in I:py\ne qy\}}$.
\item For $r,r'\in\gr KG$, a finite set $L$, elements $r_l\in\gr KG$ for $l\in L$, $v\in G$ and
$c\in K$,
\[
\pmodel{r+r'}=\pmodel r+\pmodel{r'},\quad \pmodel0=0,\quad \pmodel{r-r'}=\pmodel r-\pmodel{r'},\quad
\pmodel{-r}=-\pmodel r,
\]
\[
\pmodel{\textstyle\sum_{l\in L}r_l}=\sum_{l\in L}\pmodel{r_l},\qquad
\pmodel{c\bu v}=\iota(c)\,\pmat{\sigma(v)},\qquad
\pmodel r_{xy}=\sum_{v\in\supp r}\iota(r_v)\,\ind{\sigma(v)y=x}\quad(x,y\in I).
\]
If $\sigma(1)=1$, then $\pmodel1=1$.
\item For $v,w\in G$, $\rk\bigl(\pmat{\sigma(v)}\pmat{\sigma(w)}-\pmat{\sigma(vw)}\bigr)\le\dfc vw$.
\item For $r,r'\in\gr KG$,
\[
\pmodel r\pmodel{r'}=\sum_{v\in\supp r}\sum_{w\in\supp r'}\iota(r_v)\iota(r'_w)\,
\pmat{\sigma(v)}\pmat{\sigma(w)},\qquad
\pmodel{rr'}=\sum_{v\in\supp r}\sum_{w\in\supp r'}\iota(r_v)\iota(r'_w)\,\pmat{\sigma(vw)},
\]
and
\[
\rk\bigl(\pmodel r\pmodel{r'}-\pmodel{rr'}\bigr)\le\sum_{v\in\supp r}\sum_{w\in\supp r'}\dfc vw.
\]
\end{enumerate}
\end{lemma}
% Lean: pmat_apply, pmat_mul, pmat_one, rank_pmat_sub_le, permModel_eq, permModel_add, permModel_zero, permModel_sub, permModel_neg, permModel_sum, permModel_single, permModel_one, permModel_apply, rank_pmat_mul_sub_le, permModel_mul_eq, permModel_mul_eq', rank_permModel_mul_sub_le (B0062/Linear/Perm.lean), rank_le_card_of_cols, rank_sum_le, rank_smul_le (B0062/Linear/Rank.lean)

\begin{proof}
(a) The entry of $\pmat p\pmat q$ at $(x,y)$ is $\pmat p_{x,qy}$, which is $1$ exactly if
$p(qy)=x$. If $py=qy$, the column of $\pmat p-\pmat q$ indexed by $y$ vanishes, which gives the
rank bound.

(b) The summand $\iota(r_v)\pmat{\sigma(v)}$ vanishes for $r_v=0$ and is additive in $r_v$, so the
sum defining $\pmodel r$ may be taken over any finite set containing $\supp r$; over
$\supp r\cup\supp r'$ this gives additivity, from which the identities for $0$, differences,
negatives and finite sums follow. The remaining identities are the definitions, and
$\pmodel1=\iota(1)\pmat{\sigma(1)}=\pmat1=1$ if $\sigma(1)=1$.

(c) By (a), $\pmat{\sigma(v)}\pmat{\sigma(w)}=\pmat{\sigma(v)\sigma(w)}$, and (a) bounds the rank by
the number of $y$ with $\sigma(v)(\sigma(w)y)\ne\sigma(vw)y$.

(d) The first identity is the expansion of the product, and the second follows from
$rr'=\sum_v\sum_w(r_vr'_w)\bu{vw}$ by (b). Hence $\pmodel r\pmodel{r'}-\pmodel{rr'}$ is the double
sum of $\iota(r_v)\iota(r'_w)\bigl(\pmat{\sigma(v)}\pmat{\sigma(w)}-\pmat{\sigma(vw)}\bigr)$; by
subadditivity of rank, since a scalar factor does not increase rank, and by (c), its rank is at
most $\sum_v\sum_w\dfc vw$.
\end{proof}

\subsection{A lower bound from disjoint columns}\label{sec:rank-lower}

For a finite set $S\subseteq G$ and $x\in I$ let $R_x=\{\sigma(v)x:v\in S\}$. A point $x\in I$ is
\emph{good} for $S$ if $\sigma(v)x=\sigma(w)x$ with $v,w\in S$ implies $v=w$; let $I_S\subseteq I$
be the set of good points. A set $X\subseteq I$ is \emph{separated} for $S$ if
$R_x\cap R_{x'}=\emptyset$ for all distinct $x,x'\in X$. Let
\[
\bad S=\sum_{v\in S}\ \sum_{w\in S\setminus\{v\}}\Bigl(\fix{\sigma(w^{-1}v)}+\dfc w{w^{-1}v}\Bigr).
\]

\begin{proposition}\label{prop:rank-lower}
Suppose that $\iota$ is injective, and let $r\in\gr KG$ and $S=\supp r$.
\begin{enumerate}[label=(\alph*)]
\item If $X\subseteq I_S$ is separated for $S$ and $S\ne\emptyset$, then $\card X\le\rk\pmodel r$.
\item If $r\ne0$, then
\[
m\le\card S^2\,\rk\pmodel r+\bad S.
\]
\end{enumerate}
\end{proposition}
% Lean: card_le_rank_permModel, rank_permModel_lower, goodSet, mem_goodSet, rowSet, IsSeparated, nbhd, card_le_card_goodSet_add, card_nbhd_le, mem_nbhd_of_not_disjoint, card_goodSet_le (B0062/Linear/Lower.lean), fixCount (B0062/Sofic/Hamming.lean), card_le_rank_of_diag (B0062/Linear/Rank.lean)

\begin{proof}
(a) Fix $v_1\in S$. By \cref{lem:perm-model}(b) the entry of $\pmodel r$ at
$(\sigma(v_1)x',x)$ is $\sum_{v\in S}\iota(r_v)\ind{\sigma(v)x=\sigma(v_1)x'}$. For distinct
$x,x'\in X$ it vanishes, since $\sigma(v)x\in R_x$ and $\sigma(v_1)x'\in R_{x'}$. For $x'=x$ only
$v=v_1$ contributes, because $x$ is good, and the entry is $\iota(r_{v_1})$, which is nonzero because $r_{v_1}\ne0$ and $\iota$ is injective. So the submatrix
with rows $\sigma(v_1)x$ and columns $x$, $x\in X$, is diagonal with nonzero diagonal entries.

(b) First, $m\le\card{I_S}+\bad S$. Indeed, if $x\notin I_S$, take $v\ne w$ in $S$ with
$\sigma(v)x=\sigma(w)x$. Either $x$ is one of the $\dfc w{w^{-1}v}$ defect points, or
$\sigma(w)(\sigma(w^{-1}v)x)=\sigma(v)x=\sigma(w)x$, and then $x$ is one of the
$\fix{\sigma(w^{-1}v)}$ fixed points of $\sigma(w^{-1}v)$. So every point outside $I_S$ is counted
in $\bad S$.

Second, $S\ne\emptyset$ because $r\ne0$. Choose a separated set $X\subseteq I_S$ of largest cardinality, and
let $O_x=\{\sigma(w)^{-1}(\sigma(v)x):v,w\in S\}$, a set with at most $\card S^2$ elements. Every
$y\in I_S$ lies in $O_x$ for some $x\in X$: if $y\in X$, take $x=y$ and $v=w$; otherwise $X\cup\{y\}$
is not separated, so $R_y\cap R_x\ne\emptyset$ for some $x\in X$, that is $\sigma(w)y=\sigma(v)x$
with $v,w\in S$. Hence $\card{I_S}\le\card X\,\card S^2$, and (a) gives
$m\le\card S^2\rk\pmodel r+\bad S$.
\end{proof}

\subsection{Four by four blocks}\label{sec:rank-blocks}

\begin{lemma}\label{lem:block-model}
Let $X,Y\in M_4(\gr KG)$, $p,q\in\nset4$ and $r\in\gr KG$.
\begin{enumerate}[label=(\alph*)]
\item $\bmodel{X+Y}=\bmodel X+\bmodel Y$ and $\bmodel{X-Y}=\bmodel X-\bmodel Y$.
\item If $\sigma(1)=1$, then $\bmodel1=1$ and $\bmodel X-1=\bmodel{X-1}$.
\item $\bmodel{\eij pqr}=\blk{\pmodel r}pq$. If $\sigma(1)=1$, then
$\bmodel{1+\eij pqr}=1+\blk{\pmodel r}pq$, and if moreover $p\ne q$, then
$\bmodel{1+\eij pqr}\,\bmodel{1+\eij pq{-r}}=1$.
\item Let $E\subseteq G$ be finite and $d\in\R$, and suppose that $\supp X\subseteq E$,
$\supp Y\subseteq E$ and $\dfc vw\le d$ for all $v,w\in E$. Then
\[
\rk\bigl(\bmodel X\bmodel Y-\bmodel{XY}\bigr)\le\mulc XY\,d.
\]
\item $\rk\pmodel{X_{pq}}\le\rk\bmodel X$, $\supp X_{pq}\subseteq\supp X$ and
$\card{\supp X_{pq}}\le\ent X$.
\item If $r\ne0$, then $\card{\supp r}\ge1$. If $X\ne0$, then $X_{pq}\ne0$ for some
$p,q\in\nset4$, and $\ent X\ge1$.
\end{enumerate}
\end{lemma}
% Lean: blockModel_add, blockModel_sub, blockModel_one, blockModel_sub_one, blockModel_single, blockModel_elementary, blockModel_elementary_mul_neg, mem_entrySupport, rank_blockModel_mul_sub_le, rank_permModel_le_blockModel, blockProj_mul_blockInj, sum_blockInj_mul_blockProj, mul_assoc_five (private, B0062/Linear/Blocks.lean), mul_assoc_four (private, B0062/Linear/Blocks.lean), blk_mul_blk, blk_add, blk_sub, blk_zero, blk_sum, rank_blk_le, blockProj_mul_blk_mul_blockInj, blockSum_mul, blockSum_add, blockSum_sub, blockProj_mul_blockSum_mul_blockInj, rank_le_rank_blockSum, rank_blockSum_le, blockSum_diag_one (B0062/Linear/Blocks.lean), card_support_le_entryCount, one_le_card_support, exists_entry_ne_zero, one_le_entryCount (B0062/Linear/Main.lean), rank_sum_le (B0062/Linear/Rank.lean)

\begin{proof}
We use three properties of block matrices: $\asm B$ is additive in $B$ and
$\asm A\,\asm B=\asm{(\sum_tA_{st}B_{tu})_{s,u}}$, so that $\blk Asp\,\blk B{p'}q$ is
$\blk{AB}sq$ if $p=p'$ and $0$ otherwise; the family of the identity matrix is the family with
blocks $1$ on the diagonal and $0$ elsewhere; and $\rk B_{pq}\le\rk\asm B\le\sum_{s,t}\rk B_{st}$,
since $B_{pq}$ is the product of $\asm B$ with the matrices selecting the rows $(p,x)$ and the
columns $(q,y)$, and $\asm B=\sum_{s,t}\blk{B_{st}}st$ with $\rk\blk{B_{st}}st\le\rk B_{st}$.

(a) and (b) follow from these and \cref{lem:perm-model}(b), applied to each block; for (b) the
blocks of $1\in M_4(\gr KG)$ have the models $\pmodel1=1$ and $\pmodel0=0$.

(c) Only the $(p,q)$ entry of $\eij pqr$ is nonzero, which gives the first formula, and (a), (b)
give the second. If $p\ne q$, put $P=\blk{\pmodel r}pq$; then $\bmodel{1+\eij pq{-r}}=1-P$ by
\cref{lem:perm-model}(b), and $(1+P)(1-P)=1-P^2=1$ because $P^2=0$ for $q\ne p$.

(d) By the product rule and \cref{lem:perm-model}(b), $\bmodel X\bmodel Y-\bmodel{XY}$ is the block
matrix with blocks $\sum_t\bigl(\pmodel{X_{st}}\pmodel{Y_{tu}}-\pmodel{X_{st}Y_{tu}}\bigr)$. Its
rank is at most the sum over $s,u,t$ of the ranks of the summands, and by \cref{lem:perm-model}(d)
each of these is at most $\card{\supp X_{st}}\card{\supp Y_{tu}}\,d$, since all the supports lie
in $E$.

(e) and (f) follow from the rank bound for blocks and from the definitions of $\supp X$ and $\ent X$.
\end{proof}

\begin{lemma}\label{lem:block-lower}
Suppose that $\iota$ is injective and $\sigma(1)=1$. Let $E\subseteq G$ be finite and $d\in\R$ with
$d\ge0$, $\dfc vw\le d$ for all $v,w\in E$ and $\fix{\sigma(v)}\le d$ for all $v\in E\setminus\{1\}$.
Let $X\in M_4(\gr KG)$ with $X-1\ne0$, $\supp(X-1)\subseteq E$ and $w^{-1}v\in E$ for all
$v,w\in\supp(X-1)$. Then
\[
\frac{m}{\ent{X-1}^2}-2d\le\rk\bigl(\bmodel X-1\bigr).
\]
\end{lemma}
% Lean: rank_blockModel_sub_one_ge (B0062/Linear/Main.lean)

\begin{proof}
By \cref{lem:block-model}(f) and (e) there are $p,q$ with $(X-1)_{pq}\ne0$, and its support $S$
satisfies $1\le\card S\le\ent{X-1}$. For $v\in S$ and $w\in S\setminus\{v\}$ one has
$w^{-1}v\in E\setminus\{1\}$ and $w\in E$, so each term of $\bad S$ is at most $2d$ and
$\bad S\le\card S^2\cdot2d$. By \cref{prop:rank-lower}(b),
$m/\ent{X-1}^2\le m/\card S^2\le\rk\pmodel{(X-1)_{pq}}+2d$, and
$\rk\pmodel{(X-1)_{pq}}\le\rk\bmodel{X-1}=\rk(\bmodel X-1)$ by \cref{lem:block-model}(e) and (b).
\end{proof}

\section{Linear soficity of the elementary group}\label{sec:linsofic}

% Linear soficity of the elementary group (Parts 10 and 11 of the blueprint)
This section proves that $\EL_4(\gr KG)$ is linear sofic over $k$ when $G$ is sofic and $\iota$ is
injective (\cref{prop:linsofic-EL}), and then completes the proofs of the main theorems on linear
soficity. Every element of $\EL_4(\gr KG)$ is written as a product of elementary matrices, and its
model is the product of the block models of the factors; this product is invertible, with an
explicit inverse. The bounds of \cref{sec:rank} control the multiplicative error and the separation
of these models, and the parameters of the sofic approximation of $G$ are chosen so that both
bounds hold at once. The notation of \cref{sec:rank} remains in force.

\subsection{Invertible word models}\label{sec:linsofic-words}

\begin{definition}\label{def:words}
Let $R$ be a ring. A \emph{letter} over $R$ is a triple $e=(p,q,r)$ with $p,q\in\nset4$ and
$r\in R$, and $X_e=1+\eij pqr\in M_4(R)$. A \emph{word} is a finite list
$\omega=(e_0,\dots,e_{l-1})$ of letters, and its matrix is the ordered product
$\wmat\omega=X_{e_0}X_{e_1}\cdots X_{e_{l-1}}$, which is $1$ for the empty word $\emptyset$. The
word $\omega$ is \emph{valid} if $p\ne q$ for every letter $(p,q,r)$ of $\omega$. If
$e_j=(p_j,q_j,r_j)$, let
$\negw\omega=\bigl((p_{l-1},q_{l-1},-r_{l-1}),\dots,(p_0,q_0,-r_0)\bigr)$. Juxtaposition
$\omega\omega'$ denotes concatenation, and $e\omega$ is the word with first letter $e$ followed by
$\omega$. For a word $\omega$ over $\gr KG$ the \emph{word model} is
$\wmodel\omega=\bmodel{X_{e_0}}\cdots\bmodel{X_{e_{l-1}}}\in M_{\nset4\times I}(k)$, which is $1$ for
the empty word, and the \emph{cost} $\cost(\omega)\in\N$ and the \emph{support}
$\wsupp\omega\subseteq G$ are defined recursively by $\cost(\emptyset)=0$, $\wsupp\emptyset=\emptyset$
and
\[
\cost(e\omega)=\mulc{X_e}{\wmat\omega}+\cost(\omega),\qquad
\wsupp{e\omega}=\supp X_e\cup\supp\wmat\omega\cup\wsupp\omega.
\]
\end{definition}
% Lean: elemMat, wordMat, negWord, IsValidWord, wordModel, wordCost, wordSupport, wordMat_nil, wordMat_cons, wordMat_append, wordMat_singleton, negWord_nil, negWord_cons, isValidWord_negWord, elemMat_mul_neg, wordMat_mul_negWord, exists_word, wordModel_nil, wordModel_cons, wordModel_append, wordModel_singleton, wordModel_mul_negWord (B0062/Linear/Words.lean), matrixOf, matrixOf_mul, matrixOf_one, matrixOf_sub_one_ne_zero, exists_word_eq (B0062/Linear/Main.lean), EL_eq_elementaryGroup (B0062/Elementary/Basic.lean), GroupApproximation.elementaryGroup (batches/B0062/GroupApproximation/Leavitt/ElementaryGroup.lean)

Matrices and models of words are multiplicative under concatenation:
$\wmat{\omega\omega'}=\wmat\omega\wmat{\omega'}$ and $\wmodel{\omega\omega'}=\wmodel\omega\wmodel{\omega'}$.
For $p\ne q$ one has $X_{(p,q,r)}X_{(p,q,-r)}=1+\eij pqr\,\eij pq{-r}=1$, and
$\negw{(e\omega)}=\negw\omega\,(p,q,-r)$ for $e=(p,q,r)$, and $\negw\omega$ is valid if $\omega$ is; by induction on $\omega$, every valid
$\omega$ satisfies $\wmat\omega\wmat{\negw\omega}=1$, and also $\wmodel\omega\wmodel{\negw\omega}=1$
if $\sigma(1)=1$, by \cref{lem:block-model}(c). The units of $\GL_4(R)$ whose matrices are
matrices of valid words therefore form a subgroup, which contains the generators with matrices
$1+\eij ijr$, $i\ne j$, of $\EL_4(R)$ (\cref{def:EL}); hence for every $g\in\EL_4(R)$ there is a valid
word whose matrix is the underlying matrix $X_g$ of $g$, and the empty word may be taken for
$g=1$. Finally $X_{gh}=X_gX_h$, $X_1=1$, and $X_g-1\ne0$ for $g\ne1$, since a unit is determined by
its matrix.

\begin{lemma}\label{lem:word-cost}
Suppose that $\sigma(1)=1$. Let $E\subseteq G$ be finite and $d\in\R$ with $\dfc vw\le d$ for all
$v,w\in E$.
\begin{enumerate}[label=(\alph*)]
\item For every word $\omega$ over $\gr KG$ with $\wsupp\omega\subseteq E$,
\[
\rk\bigl(\wmodel\omega-\bmodel{\wmat\omega}\bigr)\le\cost(\omega)\,d.
\]
\item Suppose that $d\ge0$, and let $N\in\N$ and words $\omega_1,\omega_2$ over $\gr KG$ with
$\wmat{\omega_1}=\wmat{\omega_2}$, $\wsupp{\omega_1}\subseteq E$, $\wsupp{\omega_2}\subseteq E$,
$\cost(\omega_1)\le N$ and $\cost(\omega_2)\le N$. Then
\[
\rk\bigl(\wmodel{\omega_1}-\wmodel{\omega_2}\bigr)\le2Nd.
\]
\item Suppose that $\iota$ is injective, $d\ge0$ and $\fix{\sigma(v)}\le d$ for all
$v\in E\setminus\{1\}$. Let $N\in\N$, let $\omega$ be a word over $\gr KG$ and let
$X\in M_4(\gr KG)$ with $\wmat\omega=X$, $X-1\ne0$, $\wsupp\omega\subseteq E$,
$\supp(X-1)\subseteq E$, $w^{-1}v\in E$ for all $v,w\in\supp(X-1)$, and $\cost(\omega)\le N$.
Then
\[
\frac{m}{\ent{X-1}^2}-(N+2)\,d\le\rk\bigl(\wmodel\omega-1\bigr).
\]
\end{enumerate}
\end{lemma}
% Lean: rank_wordModel_sub_le (B0062/Linear/Words.lean), rank_wordModel_sub_wordModel_le, rank_wordModel_sub_one_ge (B0062/Linear/Main.lean), rank_add_le, rank_sub_le_sub_add, rank_sub_comm (B0062/Linear/Rank.lean), Matrix.rank_mul_le_right (Mathlib/LinearAlgebra/Matrix/Rank.lean)

\begin{proof}
(a) By induction on $\omega$. For $\omega=\emptyset$ both matrices are $1$ (\cref{lem:block-model}(b)).
For a word $e\omega$,
\[
\wmodel{e\omega}-\bmodel{\wmat{e\omega}}
=\bmodel{X_e}\bigl(\wmodel\omega-\bmodel{\wmat\omega}\bigr)
+\bigl(\bmodel{X_e}\bmodel{\wmat\omega}-\bmodel{X_e\wmat\omega}\bigr),
\]
and $\supp X_e$, $\supp\wmat\omega$ and $\wsupp\omega$ lie in $\wsupp{e\omega}\subseteq E$. By
subadditivity of rank, since the rank of a product is at most that of each factor, by the
induction hypothesis and by \cref{lem:block-model}(d), the rank is at most
$\cost(\omega)d+\mulc{X_e}{\wmat\omega}d=\cost(e\omega)d$.

(b) With $X=\wmat{\omega_1}=\wmat{\omega_2}$, subadditivity of rank and
$\rk(A-B)=\rk(B-A)$ give
$\rk(\wmodel{\omega_1}-\wmodel{\omega_2})\le\rk(\wmodel{\omega_1}-\bmodel X)+\rk(\wmodel{\omega_2}-\bmodel X)$,
and by (a) each term is at most $Nd$.

(c) By \cref{lem:block-lower}, $m/\ent{X-1}^2-2d\le\rk(\bmodel X-1)$, and
$\rk(\bmodel X-1)\le\rk(\wmodel\omega-\bmodel X)+\rk(\wmodel\omega-1)$, where the first term is at
most $\cost(\omega)d\le Nd$ by (a).
\end{proof}

\subsection{Choosing the errors}\label{sec:linsofic-errors}

Let $c_\star$ be the function of \cref{sec:intro-results}, so that
$c_\star(g)=1/(8\,\ent{X_g-1}^2)$ if $\ent{X_g-1}\ne0$ and $c_\star(g)=0$ otherwise, where $X_g$ is
the underlying matrix of $g\in\EL_4(\gr KG)$, and for $m\in\N$ let $\Phi\colon M_{\nset4\times\nset m}(k)\to M_{4m}(k)$ be the isomorphism of
$k$-algebras that renumbers the index $(a,x)$ as $am+x$; it preserves products, the identity and
rank.

\begin{proposition}\label{prop:linsofic-EL}
Let $G$ be a group, $K$ a commutative ring and $k$ a field, taken from arbitrary universes, let
$\iota\colon K\to k$ be an injective ring homomorphism, and suppose that $\Sof G$. Then
$c_\star(1)=0$ and $c_\star(g)>0$ for every $g\ne1$. Let $\omega_g$, for $g\in\EL_4(\gr KG)$, be
valid words over $\gr KG$ with $\wmat{\omega_g}=X_g$ and $\omega_1=\emptyset$. For every finite set
$F\subseteq\EL_4(\gr KG)$ and every real number $\varepsilon>0$ there are $m\in\N$ with $m>0$, a map
$\sigma\colon G\to\Sym(m)$ with $\sigma(1)=1$ and a map $\theta\colon\EL_4(\gr KG)\to\GL_{4m}(k)$
with $\theta(1)=1$, such that $\theta(g)$ has the matrix $\Phi(\wmodel{\omega_g})$ for every $g$,
the word models being taken with respect to $\iota$ and $\sigma$, and
\[
\rk\bigl(\theta(gh)-\theta(g)\theta(h)\bigr)\le\varepsilon\cdot4m\quad\text{for all }g,h\in F,
\qquad
c_\star(g)\cdot4m\le\rk\bigl(\theta(g)-1\bigr)\quad\text{for all }g\in F\setminus\{1\}.
\]
In particular $\LSof k{\EL_4(\gr KG)}$.
\end{proposition}
% Lean: sepFun, sepFun_one, cor_separation (P0027/Separation.lean), sepWeight, exists_wordModel (P0027Minors/Models.lean), isLinearSofic_elementaryGroup, entryCount (B0062/Linear/Main.lean), EL_eq_elementaryGroup (B0062/Elementary/Basic.lean), GroupApproximation.elementaryGroup (batches/B0062/GroupApproximation/Leavitt/ElementaryGroup.lean)

\begin{proof}
If $g\ne1$, then $X_g-1\ne0$, so $\ent{X_g-1}\ge1$ by \cref{lem:block-model}(f) and $c_\star(g)>0$;
and $c_\star(1)=0$ because $\ent0=0$. Let $F$ and $\varepsilon$ be given, and put
\[
\begin{aligned}
N&=\sum_{g\in F}\cost(\omega_g)+\sum_{g\in F}\sum_{h\in F}\bigl(\cost(\omega_{gh})+\cost(\omega_g\omega_h)\bigr),\qquad
T=\sum_{g\in F}\ent{X_g-1}+1,\\
E&=\bigcup_{g\in F}\Bigl(\wsupp{\omega_g}\cup\supp(X_g-1)\cup\{w^{-1}v:v,w\in\supp(X_g-1)\}\Bigr)
\cup\bigcup_{g\in F}\bigcup_{h\in F}\bigl(\wsupp{\omega_{gh}}\cup\wsupp{\omega_g\omega_h}\bigr),\\
\varepsilon'&=\min\Bigl\{\frac{\varepsilon}{N+1},\ \frac1{4T^2(N+2)}\Bigr\}.
\end{aligned}
\]
Then $N\in\N$ bounds the costs of all the words named in its definition, $T\ge1$ bounds
$\ent{X_g-1}$ for $g\in F$, $E\subseteq G$ is finite, and $\varepsilon'>0$ with
$N\varepsilon'\le\varepsilon$.

Apply \cref{def:sofic} to $E$ and $\varepsilon'$: there are $m>0$ and $\sigma\colon G\to\Sym(m)$
with $\sigma(1)=1$, $\dfc vw\le\varepsilon'm$ for all $v,w\in E$ and $\fix{\sigma(v)}\le\varepsilon'm$
for all $v\in E\setminus\{1\}$. Use the notation of \cref{sec:rank} with $I=\nset m$ and this
$\sigma$, and put $d=\varepsilon'm\ge0$. For every $g$, $\wmodel{\omega_g}\wmodel{\negw{\omega_g}}=1$
by the paragraph after \cref{def:words}, and for square matrices over a field a right inverse is
two-sided; let $\theta(g)$ be the unit with matrix $\Phi(\wmodel{\omega_g})$ and inverse
$\Phi(\wmodel{\negw{\omega_g}})$. Then $\theta(1)=1$ because $\omega_1=\emptyset$.

Let $g,h\in F$. Then
$\theta(gh)-\theta(g)\theta(h)=\Phi\bigl(\wmodel{\omega_{gh}}-\wmodel{\omega_g\omega_h}\bigr)$ and
$\wmat{\omega_{gh}}=X_gX_h=\wmat{\omega_g\omega_h}$, so \cref{lem:word-cost}(b) gives
\[
\rk\bigl(\theta(gh)-\theta(g)\theta(h)\bigr)\le2N\varepsilon'm\le2\varepsilon m\le\varepsilon\cdot4m.
\]
Let $g\in F$ with $g\ne1$, and put $a=\ent{X_g-1}$, so that $1\le a\le T$ and $c_\star(g)=1/(8a^2)$.
\Cref{lem:word-cost}(c) applies to $\omega_g$, $X=X_g$ and the bound $N$, and since
$(N+2)\varepsilon'\le1/(4T^2)\le1/(4a^2)$,
\[
\rk\bigl(\theta(g)-1\bigr)=\rk\bigl(\wmodel{\omega_g}-1\bigr)\ge\frac m{a^2}-(N+2)\varepsilon'm
\ge\frac m{2a^2}=c_\star(g)\cdot4m.
\]
The function $c_\star$ does not depend on $F$ and $\varepsilon$, so $\theta$ is as required in
\cref{def:linsofic} with $n=4m$.
\end{proof}

Words $\omega_g$ as in \cref{prop:linsofic-EL} exist by the paragraph after \cref{def:words}. They
are fixed before the test $F$ and the tolerance $\varepsilon$, and the model of $g$ is always the
product of the block models of the letters of $\omega_g$; so the models of the elements of a
generating set can be prescribed in advance, and \cref{thm:minors}(d) uses this with words of one
letter on the elementary generators. Arzhantseva and P\u{a}unescu pass from rank approximations of
a group $G$ over a field $L$ to rank approximations of the algebra $L[G]$ \cite[Theorem~7.4]{AP} and
show that $G$ is linear sofic if and only if its complex group algebra is
\cite[Corollary~7.7]{AP}. SauersML \cite[Sections~2 and~6]{SauersRing} states, for $A=\Z$ or a
finite field and $d\ge3$, that scalar matrices $x\cdot1$ with $x$ in a perfect group $N$ lie in
$\EL_d(A[N])$, and that for sofic $N$ permutation models of $L[N]$ over a field $L$ of the
characteristic of $A$ give an injective homomorphism of $\EL_d(A[N])$ into the rank-metric
ultraproduct of general linear groups over $L$.

\subsection{Proofs of the main theorems on linear soficity}\label{sec:nonsofic-proofs}

The main theorems on linear soficity follow from the cases $K=\Z$ and $K=\F\ell$ of the following
theorem together with \cref{prop:gen-V,prop:sofic-V}; the theorem also gives other coefficient rings,
other sizes and composite moduli.

\begin{theorem}\label{cor:coefficients}
\begin{enumerate}
\item Let $K\in\Univ0$ be a commutative ring and $n\in\N$ with $n\ge4$. If $\gr KV$ is a finitely
generated ring, then $\FG{\PK K}$ and $\PT{\PK K}$. For every universe $\Univ u$, every field
$k\in\Univ u$ and every injective ring homomorphism $f\colon K\to k$, $\LSof k{\PK K}$. If $K$ is
nontrivial and countable and $\gr KU$ is a finitely generated ring, then $\neg\Sof{\PK K}$; if
moreover $\gr KV$ is a finitely generated ring, then $\FG{\EL_n(\gr KV)}$, $\PT{\EL_n(\gr KV)}$
and $\neg\Sof{\EL_n(\gr KV)}$. For every finite commutative ring $\Lambda$ and every finitely
generated group $G$, taken from arbitrary universes, $\gr\Lambda G$ is a finitely generated ring. For every $\ell\in\N$ with $\ell\ge2$, the groups $\EL_n(\gr\Z V)$ and
$\EL_n(\gr{(\Zm\ell)}V)$ are finitely generated, have property (T) and are not sofic.
\item Let $G$ be a group with $\Sof G$, $K$ a commutative ring and $k$ a field, taken from
arbitrary universes, $f\colon K\to k$ an injective ring homomorphism and $n\in\N$ with $n\le4$.
Then $\LSof k{\EL_n(\gr KG)}$.
\item Let $\Univ v$ be a universe and $\ell\in\N$ with $\ell\ge2$. Then $\SR{\Zm\ell}$ is finite,
$\gen{\SR{\Zm\ell}}=\PK{\Zm\ell}$ and $\Nob v{\PK{\Zm\ell}}{\SR{\Zm\ell}}$.
\end{enumerate}
\end{theorem}
% Lean: fg_EL, hasPropertyT_EL, not_isSofic (B0062/Criterion/Main.lean), isLinearSofic_EL (B0062/Main.lean), PGroup, isSofic_of_injective, isLinearSofic_of_injective, elementaryPad_injective, isFinitelyGeneratedRing_finite, cor_coefficients, cor_finite_coefficients, cor_size, cor_size_int, cor_size_zmod, cor_small (P0027/Basic.lean), elementaryGroup_fg, isFinitelyGeneratedRing_int, isFinitelyGeneratedRing_zmod (B0062/Elementary/FG.lean), hasPropertyT_elementaryGroup (B0062/Elementary/PropT.lean), fg_U, fg_V (B0062/Group/FG.lean), isLinearSofic_elementaryGroup (B0062/Linear/Main.lean), EL_eq_elementaryGroup (B0062/Elementary/Basic.lean), GroupApproximation.ElementaryPadding.elementaryPad (batches/B0062/GroupApproximation/Steinberg/ElementaryIndexPadding.lean), cor_composite (P0027Minors/Moduli.lean), elementaryGenerators_finite, closure_elementaryGenerators (B0139/Minors/Elementary.lean)

\begin{proof}
(1) Recall that $\PK K=\EL_4(\gr KV)$. If $\gr KV$ is finitely generated, \cref{lem:EL-fg}(4) gives
finite generation of $\EL_n(\gr KV)$ for every $n\ge3$, and \cref{thm:ejz} with the identity
homomorphism gives property (T). Linear soficity is \cref{prop:linsofic-EL} with $G=V$, which is
sofic by \cref{prop:sofic-V}, and nonsoficity of $\PK K$ is \cref{prop:not-sofic}. For $n\ge4$ let
$\pi\colon\PK K\to\EL_n(\gr KV)$ send $M$ to the block diagonal matrix
$\left(\begin{smallmatrix}M&0\\0&I\end{smallmatrix}\right)$; it is an injective group homomorphism
that takes $\Eij ijr$ to $\Eij ijr$. Soficity passes along injective homomorphisms $\pi\colon H\to G'$:
a map $\sigma$ for the finite set $\pi(F)$ gives $\sigma\circ\pi$ for $F$, since
$\pi(gh)=\pi(g)\pi(h)$, $\pi(1)=1$ and $\pi(g)\ne1$ for $g\ne1$. Hence $\Sof{\EL_n(\gr KV)}$ would
give $\Sof{\PK K}$.

For a finite commutative ring $\Lambda$ and a finitely generated group $G$, adjoin the finite set
$\{c\bu1:c\in\Lambda\}$ to the basis elements of a finite monoid generating set of $G$. Products give
every $\bu g$, and multiplication by these coefficient generators and finite addition give every
element of $\gr\Lambda G$. For $K=\Z$ and $K=\Zm\ell$ the rings $\gr KU$ and $\gr KV$ are finitely
generated by \cref{prop:gen-V}(n) and \cref{lem:EL-fg}(5), $\Z$ and $\Zm\ell$ are countable, and
$\Zm\ell$ is nontrivial for $\ell\ge2$, so the preceding assertions apply.

(2) The block diagonal map $\pi\colon\EL_n(\gr KG)\to\EL_4(\gr KG)$ with an identity block of size
$4-n$ is an injective group homomorphism, as in (1). Linear soficity passes along it in the same
way: for a separation function $c$ of $\EL_4(\gr KG)$, $c\circ\pi$ is positive off the identity, and
a model $\theta$ for $\pi(F)$ gives the model $\theta\circ\pi$ for $F$. Apply this to
\cref{prop:linsofic-EL}.

(3) Every element of $\Zm\ell$ is $z\cdot1$ for an integer $z$, so the paragraph of
\cref{sec:count-generators} gives finiteness and generation. By (1), $\neg\Sof{\PK{\Zm\ell}}$, and
\cref{thm:minors}(a) with $u=0$ gives the obstruction.
\end{proof}

\begin{proof}[Proof of \cref{thm:linsofic-char0,thm:linsofic-prime}]
By \cref{prop:gen-V}(n), $\FG V$ and $\FG U$, and by \cref{prop:sofic-V}, $\Sof V$. Let $K=\Z$ in the
first case and $K=\F\ell=\Zm\ell$ in the second. Then $K\in\Univ0$ is countable and nontrivial, and
$\gr KU$ and $\gr KV$ are finitely generated rings by \cref{lem:EL-fg}(5). By
\cref{cor:coefficients}(1), $\FG{\PK K}$, $\PT{\PK K}$ and $\neg\Sof{\PK K}$. Let $k\in\Univ u$ be a
field of the matching characteristic. The ring homomorphism $\Z\to k$ is injective if the
characteristic is zero; if it is $\ell$, it vanishes on $\ell\Z$ and induces a ring homomorphism
$\F\ell\to k$, which is injective because $\F\ell$ is a field. \Cref{cor:coefficients}(1) gives
$\LSof k{\PK K}$.
\end{proof}

\subsection{Consequences}\label{sec:nonsofic-corollaries}

The case $k=\C$ of \cref{thm:linsofic-char0}, with $u=0$, gives finite data for $\PK\Z$: the group
$\PK\Z$ is countable (\cref{sec:group}), $\FG{\PK\Z}$, $\PT{\PK\Z}$ and $\neg\Sof{\PK\Z}$, and there is
a function $\delta\colon\PK\Z\to\R$ with $0\le\delta(g)\le1$ for every $g$ and $\delta(g)=0$ if and
only if $g=1$, such that for every finite set $E\subseteq\PK\Z$ and every real number $\varepsilon>0$
there are $n\in\N$ with $n>0$ and a map $\phi\colon E\to\GL_n(\C)$ with
$\rk(\phi(x)-\phi(g)\phi(h))/n<\varepsilon$ for all $g,h,x\in E$ with $x=gh$ and
$\delta(g)-\varepsilon<\rk(\phi(g)-1)/n$ for all $g\in E$. Indeed, for a separation function $c$ of
$\LSof\C{\PK\Z}$ put $\delta(1)=0$ and $\delta(g)=\min\{1,c(g)\}$ for $g\ne1$, and let $\phi$ be the
restriction to $E$ of a model for $E$ with tolerance $\varepsilon/2$; at $g=1$ the last inequality
reads $-\varepsilon<\rk(\phi(1)-1)/n$.
% Lean: PGroup, countable_PGroup, cor_local_complex (P0027/Basic.lean), countable_GL (B0062/Group/Countable.lean)
Since rank is unchanged by negation, these data have the form of the characterisation of linear
soficity of a countable group in \cite[Proposition~4.4]{AP}, which asks for such a function
$\delta$ with zero set $\{1\}$ and, for each finite $E$ and $\varepsilon>0$, a map
$\phi\colon E\to\GL_n(\C)$ with normalised rank of $\phi(g)\phi(h)-\phi(gh)$ below $\varepsilon$
whenever $g,h,gh\in E$ and normalised rank of $1-\phi(g)$ above $\delta(g)-\varepsilon$ for every
$g\in E$.

For each field separately one of the two main theorems applies: for every universe $\Univ u$ and
every field $k\in\Univ u$ there is a group $G\in\Univ0$ that is countable and infinite, with
$\FG G$, $\PT G$, $\LSof kG$ and $\neg\Sof G$. Take $G=\PK{\F\ell}$ if $k$ has prime characteristic
$\ell$ and $G=\PK\Z$ if $k$ has characteristic zero; $G$ is countable because its coefficient ring is
(\cref{sec:group}), and infinite because it contains the infinite subgroup $\Gam$ of
\cref{prop:center}(8).
% Lean: PGroup, countable_PGroup, infinite_PGroup, cor_field (P0027/Basic.lean), countable_GL (B0062/Group/Countable.lean)

\section{Monomial matrices and permutation actions}\label{sec:monomial}

This section and the next prove \cref{thm:minors}(a), in the form of
\cref{thm:generator-obstruction}. A model matrix with few nonzero minors is close in rank to a
monomial matrix; products of such monomial matrices along words approximate the model, and the
monomial matrices obtained in this way are turned into permutations of a finite set. This section
provides the tools for the last step: the group of monomial data, the comparison of changed
columns with rank, a finite permutation action for the weights, and coordinatewise powers of
permutations.

Throughout this section $k$ is a field and $n\in\N$; $k^\times$ is the multiplicative group of
$k$.

\subsection{Rank detects changes of weighted columns}\label{sec:monomial-rank}

\begin{definition}\label{def:monomial-data}
Let $\mathcal D_n(k)$ be the set of pairs $d=(p,w)$ of a permutation $p\in\Sym(n)$ and a map
$w\colon\nset n\to k^\times$, $j\mapsto w_j$. For $d=(p,w)$ and $d'=(p',w')$ in $\mathcal D_n(k)$
put
\[
dd'=\bigl(pp',\,(w_{p'(j)}\,w'_j)_{j\in\nset n}\bigr),\qquad
1=\bigl(1,(1)_{j\in\nset n}\bigr),\qquad
d^{-1}=\bigl(p^{-1},\,(w_{p^{-1}(j)}^{-1})_{j\in\nset n}\bigr).
\]
The \emph{monomial matrix} of $d=(p,w)$ is the matrix $\mon d\in M_n(k)$ with entries
\[
\mon d_{ij}=\begin{cases}w_j&\text{if }i=p(j),\\0&\text{otherwise,}\end{cases}
\]
so that $\mon d$ maps the $j$-th coordinate vector to $w_j$ times the $p(j)$-th one. For $d=(p,w)$
and $d'=(p',w')$ in $\mathcal D_n(k)$ let
\[
\nchg d{d'}=\card{\{j\in\nset n:p(j)\ne p'(j)\text{ or }w_j\ne w'_j\}}
\]
be the number of columns in which $\mon d$ and $\mon{d'}$ differ.
\end{definition}
% Lean: MonomialMatrix, MonomialMatrix.mul_perm, MonomialMatrix.mul_weight, MonomialMatrix.one_perm, MonomialMatrix.one_weight, MonomialMatrix.inv_perm, MonomialMatrix.inv_weight, MonomialMatrix.toMatrix, MonomialMatrix.toMatrix_apply, MonomialMatrix.card_ne_le (B0139/Minors/Monomial.lean)

\begin{lemma}\label{lem:monomial-group}
\begin{enumerate}[label=(\alph*)]
\item With the operations of \cref{def:monomial-data}, $\mathcal D_n(k)$ is a group.
\item For all $d,d'\in\mathcal D_n(k)$, $\mon{dd'}=\mon d\,\mon{d'}$, and $\mon1=1$; thus
$d\mapsto\mon d$ is a homomorphism of monoids from $\mathcal D_n(k)$ to $M_n(k)$.
\item For every monomial matrix $P\in M_n(k)$ (\cref{def:monomial}) there is $d\in\mathcal D_n(k)$
with $P=\mon d$.
\item For every subgroup $\Lambda$ of $k^\times$, the set of $d=(p,w)\in\mathcal D_n(k)$ with
$w_j\in\Lambda$ for all $j\in\nset n$ is a subgroup of $\mathcal D_n(k)$.
\end{enumerate}
\end{lemma}
% Lean: MonomialMatrix.instGroup, MonomialMatrix.perm_inv_apply_self, MonomialMatrix.perm_apply_inv_self, MonomialMatrix.toMatrix_mul, MonomialMatrix.toMatrix_one, MonomialMatrix.toMatrixHom, MonomialMatrix.toMatrixHom_apply, MonomialMatrix.exists_eq_toMatrix, MonomialMatrix.weightSubgroup, MonomialMatrix.mem_weightSubgroup (B0139/Minors/Monomial.lean), exists_perm_of_isMonomial (batches/B0139/B0034/Basic/Monomial.lean)

Parts (a), (b) and (d) are checked entry by entry from the formulas of \cref{def:monomial-data}.
For (c), let $p(j)$ be the row of the nonzero entry of column $j$ of $P$ and $w_j$ that entry.

\begin{lemma}\label{lem:monomial-rank}
\begin{enumerate}[label=(\alph*)]
\item Let $N\in M_n(k)$ and $T\subseteq\nset n$ be such that $N_{aa}\ne0$ for every $a\in T$ and
$N_{ab}=0$ for all $a,b\in T$ with $a<b$. Then $\card T\le\rk N$.
\item For every $d=(p,w)\in\mathcal D_n(k)$,
\[
\card{\{j\in\nset n:p(j)\ne j\text{ or }w_j\ne1\}}\le2\rk\bigl(\mon d-1\bigr).
\]
\item For all $d,d'\in\mathcal D_n(k)$, $\nchg d{d'}\le2\rk\bigl(\mon d-\mon{d'}\bigr)$.
\item For every $d=(p,w)\in\mathcal D_n(k)$,
\[
\card{\{j\in\nset n:p(j)=j\text{ and }w_j=1\}}+\rk\bigl(\mon d-1\bigr)\le n.
\]
\end{enumerate}
\end{lemma}
% Lean: MonomialMatrix.card_le_rank_of_isLowerTriangular, MonomialMatrix.card_moved_le, MonomialMatrix.card_ne_le, MonomialMatrix.card_fixed_add_rank_le (B0139/Minors/Monomial.lean), Matrix.rank_submatrix_le, Matrix.rank_transpose, Matrix.rank_mul_le_right (Mathlib/LinearAlgebra/Matrix/Rank.lean), rank_le_of_zero_cols (batches/B0139/B0034/Basic/Rank.lean)

\begin{proof}
(a) The submatrix $(N_{ab})_{a,b\in T}$, with $T$ ordered increasingly, is lower triangular with
nonzero diagonal, so it has rank $\card T$, and a submatrix has at most the rank of the matrix.

(b) Put $N=\mon d-1$, so that $N_{ab}=w_b\ind{a=p(b)}-\ind{a=b}$. Call $a$ \emph{moved} if
$p(a)\ne a$ or $w_a\ne1$; then $N_{aa}\ne0$, since $N_{aa}=w_a-1$ if $p(a)=a$ and $N_{aa}=-1$
otherwise. Let
\[
T_1=\{j:j<p(j)\}\cup\{j:p(j)=j,\ w_j\ne1\},\qquad
T_2=\{j:p(j)<j\}\cup\{j:p(j)=j,\ w_j\ne1\},
\]
so that the moved indices are those of $T_1\cup T_2$. For $a<b$ in $T_1$, $N_{ab}=w_b\ind{a=p(b)}=0$,
because $a=p(b)$ would give $p(b)<b$; so (a) gives $\card{T_1}\le\rk N$. For $a<b$ in $T_2$ the
entry of $N^{\mathsf T}$ at $(a,b)$ is $N_{ba}=w_a\ind{b=p(a)}=0$, because $p(a)\le a<b$; so (a)
gives $\card{T_2}\le\rk N^{\mathsf T}=\rk N$. Adding the two bounds gives (b).

(c) Let $e=d'^{-1}d$. If $p(j)\ne p'(j)$, then the permutation part $p'^{-1}p$ of $e$ moves $j$; if
$p(j)=p'(j)$ and $w_j\ne w'_j$, then the weight $w_j'^{-1}w_j$ of $e$ at $j$ is not $1$. So every
$j$ counted by $\nchg d{d'}$ is moved for $e$, and (b) gives $\nchg d{d'}\le2\rk(\mon e-1)$. By
\cref{lem:monomial-group}(b), $\mon e-1=\mon{d'^{-1}}(\mon d-\mon{d'})$, and the rank of a product
is at most the rank of each factor.

(d) The columns $j$ with $p(j)=j$ and $w_j=1$ of $\mon d-1$ vanish, and the rank of a matrix is at
most the number of its nonzero columns.
\end{proof}

The factor $2$ in (c) is attained: for distinct $a,b\in\nset n$ and $d=(p,(1)_{j\in\nset n})$
with $p$ the transposition of $a$ and $b$, one has $\nchg d1=2$ and $\rk(\mon d-\mon1)=1$.
% Lean: swapMonomial, card_ne_swapMonomial (P0027Minors/Criterion.lean)

\subsection{Keeping the weights in a finite permutation action}\label{sec:monomial-weights}

The weights of the monomial matrices in \cref{sec:generators} lie in a finitely generated subgroup
of $k^\times$, which is mapped to a finite group as follows. Let $M$ be a commutative group and
$W,E\subseteq M$ finite sets such that every $x\in E$ lies in $\gen W$ and satisfies $x\ne1$. Then
there are a finite additive commutative group $Q\in\Univ0$ and a map $\varphi\colon M\to Q$ with
$\varphi(xy)=\varphi(x)+\varphi(y)$ for all $x,y\in\gen W$ and $\varphi(x)\ne0$ for every $x\in E$.
Indeed, by the structure theorem for finitely generated abelian groups, $\gen W$, written
additively, is isomorphic to $\Z^r\times B$ with $B$ finite. Let $L$ be one more than the sum of the
absolute values of the $\Z^r$-coordinates of the elements of $E$, and let $\varphi$ be the reduction
of these coordinates modulo $L$ on $\gen W$, with values in $(\Zm L)^r\times B$, and $0$ outside
$\gen W$. An element of $E$ with a nonzero $\Z^r$-coordinate keeps it nonzero, since its absolute
value is less than $L$, and an element of $E$ whose $\Z^r$-coordinates vanish has a nonzero
component in $B$, which the reduction does not change.
% Lean: exists_addMonoidHom_finite_ne_zero, exists_map_finite_ne_zero (B0139/Minors/Quotient.lean)

Let $Q$ be an additive commutative group and $\varphi\colon k^\times\to Q$ a map. A datum
$d=(p,w)\in\mathcal D_n(k)$ acts on $Q\times\nset n$ by the permutation
\[
\Psi_d(x,j)=\bigl(\varphi(w_j)+x,\,p(j)\bigr),\qquad\text{with inverse}\qquad
(y,i)\mapsto\bigl(y-\varphi(w_{p^{-1}(i)}),\,p^{-1}(i)\bigr).
\]
For $d=(p,w)$ and $d'=(p',w')$ the formulas of \cref{def:monomial-data} give
$\Psi_{dd'}=\Psi_d\Psi_{d'}$ whenever $\varphi(w_{p'(j)}w'_j)=\varphi(w_{p'(j)})+\varphi(w'_j)$ for
every $j$, and $\Psi_1=1$ if $\varphi(1)=0$. Let $Q$ be finite. Since $\Psi_d(x,j)=\Psi_{d'}(x,j)$
whenever $p(j)=p'(j)$ and $w_j=w'_j$, we have $\hd{\Psi_d}{\Psi_{d'}}\le\card Q\,\nchg d{d'}$. If
$\varphi(w_j)\ne0$ for every $j$ with $p(j)=j$ and $w_j\ne1$, then a fixed point $(x,j)$ of
$\Psi_d$ has $p(j)=j$ and $\varphi(w_j)=0$, hence $w_j=1$, and so
$\fix{\Psi_d}\le\card Q\cdot\card{\{j\in\nset n:p(j)=j\text{ and }w_j=1\}}$.
% Lean: MonomialMatrix.toPerm, MonomialMatrix.toPerm_apply, MonomialMatrix.toPerm_mul, MonomialMatrix.toPerm_one, MonomialMatrix.card_toPerm_ne_le, MonomialMatrix.card_toPerm_fixed_le (B0139/Minors/Permutation.lean)

The passage from weighted permutations to permutation actions through a finite abelian quotient of
the weights is proved in Lean in batch \texttt{B0092} of \cite{clarelab2026math} (file
\path{batches/B0092/B0092/Sofic/Weights.lean}, commit \texttt{\StrLeft{\revB}{8}}).

The bound on fixed points leaves a constant proportion of them; a coordinatewise power makes this
proportion small. For a finite set $\Omega$ and $r\in\N$ let $\Omega^r$ be the set of maps
$x\colon\nset r\to\Omega$, and for a permutation $p$ of $\Omega$ let $p^{\times r}$ be the
permutation of $\Omega^r$ with $p^{\times r}(x)_i=p(x_i)$ for $i\in\nset r$.

\begin{lemma}\label{lem:powers}
Let $\Omega$ be a finite set and $r\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For every $i\in\nset r$ and $B\subseteq\Omega$,
$\card{\{x\in\Omega^r:x_i\in B\}}=\card B\,\card\Omega^{r-1}$.
\item Let $p,q$ be permutations of $\Omega$ and $\delta\in\R$ with $\hd pq\le\delta\card\Omega$.
Then $\hd{p^{\times r}}{q^{\times r}}\le r\,\delta\,\card\Omega^r$.
\item Let $p$ be a permutation of $\Omega$ and $\gamma\in\R$ with $\fix p\le\gamma\card\Omega$.
Then $\fix{p^{\times r}}\le\gamma^r\card\Omega^r$.
\item Let $e\colon X\to Y$ be a bijection of finite sets and $P$ a property of elements of $Y$.
Then $\card{\{x\in X:P(e(x))\}}=\card{\{y\in Y:P(y)\}}$.
\end{enumerate}
\end{lemma}
% Lean: card_pi_coord_mem, card_pi_ne_le, card_pi_fixed_le, card_filter_equiv (B0139/Minors/Permutation.lean)

Part (b) follows from (a), since $p^{\times r}(x)\ne q^{\times r}(x)$ forces $p(x_i)\ne q(x_i)$ for
some $i$, and (c) holds because the fixed points of $p^{\times r}$ are the maps with values in the
fixed points of $p$.

\section{Many minors at a finite generating set}\label{sec:generators}

This section proves \cref{thm:generator-obstruction}, which is \cref{thm:minors}(a). Throughout
this section $k$ is a field, $n\in\N$, and for $A,B\in M_n(k)$ we write
\[
\rd AB=\rk(A-B).
\]

\subsection{Rank errors along words}\label{sec:generators-words}

For a finite list $l=(a_0,\dots,a_{t-1})$ of elements of a monoid, $\card l=t$ is its length and
$a_0a_1\cdots a_{t-1}$ its product, the empty product being $1$; the \emph{suffixes} of $l$ are the
lists $(a_i,\dots,a_{t-1})$ for $0\le i\le t$, the last of them empty. For a map $f$ defined on the
entries of $l$ we write $f(l)=f(a_0)f(a_1)\cdots f(a_{t-1})$. For $A,A',B,B'\in M_n(k)$,
\[
\rd{AB}{A'B'}\le\rd A{A'}+\rd B{B'},
\]
since $AB-A'B'=(A-A')B+A'(B-B')$, rank is subadditive and the rank of a product is at most the rank
of each factor.
% Lean: rank_mul_sub_mul_le (B0139/Minors/RankModel.lean), rank_add_le (batches/B0139/B0034/Basic/Rank.lean), Matrix.rank_mul_le_left, Matrix.rank_mul_le_right (Mathlib/LinearAlgebra/Matrix/Rank.lean)

\begin{lemma}\label{lem:rank-words}
\begin{enumerate}[label=(\alph*)]
\item Let $X$ be a set, $f,g\colon X\to M_n(k)$ maps, $\beta\in\R$ and $l$ a finite list of
elements of $X$ with $\rd{f(x)}{g(x)}\le\beta$ for every entry $x$ of $l$. Then
$\rd{f(l)}{g(l)}\le\card l\,\beta$.
\item Let $G$ be a monoid, $\theta\colon G\to M_n(k)$ a map with $\theta(1)=1$, $F\subseteq G$ and
$\beta\in\R$ with $\rd{\theta(gh)}{\theta(g)\theta(h)}\le\beta$ for all $g,h\in F$, and let
$l=(a_0,\dots,a_{t-1})$ be a finite list of elements of $F$ such that the product of every suffix of
$l$ lies in $F$. Then $\rd{\theta(a_0a_1\cdots a_{t-1})}{\theta(l)}\le\card l\,\beta$.
\end{enumerate}
\end{lemma}
% Lean: rank_list_prod_sub_le, rank_apply_list_prod_sub_le, rank_mul_sub_mul_le, rank_sub_le_add (B0139/Minors/RankModel.lean)

\begin{proof}
Both parts are proved by induction on $\card l$; for the empty list both sides vanish. In (a), the
inequality above applied to $f(a)f(l')$ and $g(a)g(l')$, where $l'$ is the tail of $l=(a,\dots)$,
gives the step. In (b), let $l'$ be the tail of $l=(a,\dots)$ and $b$ its product; then $b\in F$,
the suffixes of $l'$ are suffixes of $l$, the second term below is at most $\rd{\theta(b)}{\theta(l')}$ by the inequality above with $A=A'=\theta(a)$, and the induction hypothesis for $l'$ gives
\[
\rd{\theta(ab)}{\theta(l)}\le\rd{\theta(ab)}{\theta(a)\theta(b)}
+\rd{\theta(a)\theta(b)}{\theta(a)\theta(l')}\le\beta+(t-1)\beta.\qedhere
\]
\end{proof}

\subsection{A fixed generating set suffices}\label{sec:generators-main}

The proof uses the theorem R0077 of batch \texttt{B0034} of \cite{clarelab2026math}: for every
field $K$, every $n\in\N$ and every $X\in M_n(K)$ of rank $a$ there is a monomial matrix
$P\in M_n(K)$ with
\[
\rk(X-P)\le1560\bigl(\log_2\mc X-a\bigr)+2(n-a).
\]
% Lean: exists_monomial_rank_sub_le (batches/B0139/B0034/Matrix/Main.lean), few_minors_near_monomial (batches/B0139/B0034/Main.lean), FewMinorsNearMonomial (batches/B0139/B0034/Statements/Main.lean)

SauersML \cite[Lemma~1]{SauersMono} states that two monomial matrices $A$ and $B$ over a field that
differ in exactly $q$ columns satisfy $q/2\le\rk(A-B)\le q$, and \cite[Theorem~R]{SauersMono} that
a countable group is sofic if it has approximations by invertible matrices over a field with a
uniform separation $\delta>0$ that are within rank $\varepsilon N$ of monomial matrices on every
finite set.

\begin{theorem}\label{thm:generator-obstruction}
Let $\Univ u$ and $\Univ v$ be universes, $G\in\Univ u$ a group and $S\subseteq G$ a finite set with
$\gen S=G$. If $G$ is not sofic, then $\Nob vGS$ holds.
\end{theorem}
% Lean: NonSoficRankModelsManyMinors, nonSoficRankModelsManyMinors, rank_sub_comm (B0139/Minors/RankModel.lean), RankModelsNeedManyMinors (B0139/Statements/Main.lean), few_minors_near_monomial (batches/B0139/B0034/Main.lean), rank_add_le (batches/B0139/B0034/Basic/Rank.lean), Matrix.rank_mul_le_left, Matrix.rank_mul_le_right (Mathlib/LinearAlgebra/Matrix/Rank.lean)

\begin{proof}
Let $c\colon G\to\R$ with $c(g)>0$ for $g\ne1$, and suppose that the conclusion of
\cref{def:obstruction} fails for $c$. Then for every finite $F\subseteq G$ and every $\eta>0$
there are a field $k\in\Univ v$, $n>0$ and $\theta\colon G\to\GL_n(k)$ with $\theta(1)=1$,
$\rd{\theta(gh)}{\theta(g)\theta(h)}\le\eta n$ for $g,h\in F$, $c(g)n\le\rk(\theta(g)-1)$ for
$g\in F\setminus\{1\}$, and $\log_2\mc{\theta(s)}<(1+\eta)n$ for every $s\in S$. We show that $G$
is sofic, contrary to the hypothesis. Let $E\subseteq G$ be finite and $\varepsilon>0$.

Step 1 (the test and the tolerance). Since $\gen S=G$, every $g\in G$ is the product of a finite
list $w_g$ of elements of $A=S\cup S^{-1}$; let $w_1$ be the empty list. Put
\[
T=\{1\}\cup E\cup\{gh:g,h\in E\},\qquad
F=T\cup A\cup\{\text{products of suffixes of }w_g:g\in T\},
\]
$L=\max_{g\in T}\card{w_g}$ and $\kappa=1562\,L$. Let $c_0$ be the least element of
$\{1\}\cup\{c(g):g\in E\setminus\{1\}\}$, so that $0<c_0\le1$, choose $r\in\N$ with
$(1-c_0/2)^r<\varepsilon$, and choose $\eta>0$ with $\kappa\eta\le c_0/2$ and
$2r(1+3\kappa)\eta\le\varepsilon$. Apply the assumption to $F$ and $\eta$, and write $M(g)$ for the
matrix of $\theta(g)$.

Step 2 (monomial matrices along the words). Let $s\in S$. Then $\rk M(s)=n$, and R0077 with $a=n$
and \cref{lem:monomial-group}(c) give $d_s\in\mathcal D_n(k)$ with
$\rd{M(s)}{\mon{d_s}}\le1560\,\eta n$. For $a\in A\setminus S$ put $d_a=d_{a^{-1}}^{-1}$; then
$\mon{d_a}\mon{d_{a^{-1}}}=1$ by \cref{lem:monomial-group}(b), and since $M(1)=1$,
\[
M(a)-\mon{d_a}=\mon{d_a}\Bigl(\bigl(\mon{d_{a^{-1}}}-M(a^{-1})\bigr)M(a)
+\bigl(M(a^{-1})M(a)-M(a^{-1}a)\bigr)\Bigr).
\]
By the estimate at $a^{-1}\in S$, the test at $(a^{-1},a)\in F\times F$, subadditivity of rank
and the bound of the rank of a product by that of each factor, $\rd{M(a)}{\mon{d_a}}\le1561\,\eta n$
for every $a\in A$. For $g\in G$ with $w_g=(a_0,\dots,a_{t-1})$ let $d(g)=d_{a_0}\cdots d_{a_{t-1}}$ and
$D_g=\mon{d(g)}$, which is $\mon{d_{a_0}}\cdots\mon{d_{a_{t-1}}}$ by \cref{lem:monomial-group}(b); thus $d(1)=1$. For $g\in T$ the entries of
$w_g$ lie in $A\subseteq F$ and the products of its suffixes lie in $F$, so \cref{lem:rank-words}(b)
with $\beta=\eta n$ and \cref{lem:rank-words}(a) with $\beta=1561\,\eta n$
give $\rd{M(g)}{D_g}\le\kappa\eta n$, as $t\le L$.

Step 3 (the tests for the monomial data). Let $g,h\in E$; then $\mon{d(g)d(h)}=D_gD_h$ by \cref{lem:monomial-group}(b). Comparing through $M(gh)$ and
$M(g)M(h)$, and using the inequality before \cref{lem:rank-words} for the last term,
\[
\rd{D_{gh}}{\mon{d(g)d(h)}}\le\rd{D_{gh}}{M(gh)}+\rd{M(gh)}{M(g)M(h)}+\rd{M(g)M(h)}{D_gD_h}
\le(1+3\kappa)\,\eta n.
\]
Let $g\in E\setminus\{1\}$. By the separation test and Step 2,
$c_0n\le c(g)n\le\rk(M(g)-1)\le\rd{M(g)}{D_g}+\rk(D_g-1)$ with $\rd{M(g)}{D_g}\le\kappa\eta n\le
c_0n/2$, so $\rk(D_g-1)\ge c_0n/2$.

Step 4 (permutations). Let $\Lambda\le k^\times$ be generated by the finite set $W$ of the weights
of the $d_s$, $s\in S$; by \cref{lem:monomial-group}(d) every $d(g)$ has its weights in $\Lambda$.
Let $E'$ be the finite set of the weights $w_j\ne1$ of the data $d(g)=(p,w)$, $g\in E$, at indices
$j$ with $p(j)=j$. \Cref{sec:monomial-weights}, applied to $k^\times$, $W$ and $E'$, gives a finite
additive group $Q$ and $\varphi\colon k^\times\to Q$, additive on $\Lambda$ and nonzero on $E'$; then
$\varphi(1)=\varphi(1\cdot1)=2\varphi(1)$, so $\varphi(1)=0$. Let $\Omega=Q\times\nset n$, so that $\card\Omega=\card Q\,n$, and
$\Psi_g=\Psi_{d(g)}$. For $g,h\in E$, $\Psi_{d(g)d(h)}=\Psi_g\Psi_h$ because $\varphi$ is additive on $\Lambda$, and the bound on disagreements
of \cref{sec:monomial-weights}, \cref{lem:monomial-rank}(c) and Step 3 give
$\hd{\Psi_{gh}}{\Psi_g\Psi_h}\le2(1+3\kappa)\eta\card\Omega$. For $g\in E\setminus\{1\}$ the bound on
fixed points of \cref{sec:monomial-weights}, \cref{lem:monomial-rank}(d) and Step 3 give
$\fix{\Psi_g}\le\card Q\,(n-\rk(D_g-1))\le(1-c_0/2)\card\Omega$.

Step 5 (the power). Let $N=\card\Omega^r$, which is positive as $n>0$, choose a bijection $e\colon\Omega^r\to\nset N$ and put
$\sigma(g)=e\,\Psi_g^{\times r}e^{-1}$. Then $\sigma(1)=1$, since $\Psi_1=1$. For $g,h\in E$,
\cref{lem:powers}(d) and (b) with $\delta=2(1+3\kappa)\eta$, together with
$(\Psi_g\Psi_h)^{\times r}=\Psi_g^{\times r}\Psi_h^{\times r}$, give
$\hd{\sigma(gh)}{\sigma(g)\sigma(h)}\le2r(1+3\kappa)\eta N\le\varepsilon N$; for
$g\in E\setminus\{1\}$, \cref{lem:powers}(d) and (c) with $\gamma=1-c_0/2$ give
$\fix{\sigma(g)}\le(1-c_0/2)^rN\le\varepsilon N$. So $\sigma$ satisfies the conditions of
\cref{def:sofic} for $E$ and $\varepsilon$, and $G$ is sofic.
\end{proof}

\section{The generators of the dyadic examples and their minors}\label{sec:count}

This section completes the proof of \cref{thm:minors}. It introduces the generating sets
$\SR\Z$ and $\SR{\F\ell}$ and shows that \cref{thm:generator-obstruction} applies to them, counts the
nonzero minors of matrices that are block diagonal up to a relabelling of rows and columns, and
deduces the count $20^m$ for the substitutions of the generators.

\subsection{The generating sets of the dyadic examples}\label{sec:count-generators}

\begin{definition}\label{def:generators}
Let $\Sigma\subseteq V$ be the set of the nine elements
\[
(e_0,0,0),\ (e_1,0,0),\ (e_2,0,0),\ (0,1,0),\ s,\ y_1,\ y_2,\ y_3,\ y_4,
\]
where the first four lie in $\Heis$. For a ring $R$ let $\SR R\subseteq\PK R$ be the set of the
elements whose underlying matrix is $\Eij ijr$ for some distinct $i,j\in\nset4$ and some
\[
r\in\{1,-1\}\cup\{\bu w,\,-\bu w,\,\bu{w^{-1}},\,-\bu{w^{-1}}:w\in\Sigma\}\subseteq\gr RV.
\]
\end{definition}
% Lean: generatorsV, elementaryGenerators (B0139/Statements/Main.lean)

The set $\Sigma$ is finite and $\gen\Sigma=V$, by \cref{prop:gen-V}(n), since $\Xv{e_i}=(e_i,0,0)$
and $\Yt1=(0,1,0)$. For every ring $R$ the set $\SR R$ is finite, since there are finitely many
allowed coefficients $r$ and pairs $i\ne j$, and an element of $\PK R$ is determined by its matrix.
If every element of $R$ equals $z\cdot1$ for some $z\in\Z$, then $\gen{\SR R}=\PK R$. Indeed, let
$H\le\GL_4(\gr RV)$ be the image of $\gen{\SR R}$ and $\mathcal A$ the set of $a\in\gr RV$ with
$\Eij ija\in H$ for all distinct $i,j\in\nset4$. As $\Eij ij1\in H$, $\mathcal A$ is a subring by
\cref{lem:EL-fg}(3). The set of $w\in V$ with $\bu w,\bu{w^{-1}}\in\mathcal A$ is a subgroup, since
$\bu{ww'}=\bu w\bu{w'}$ and $\bu1=1$, and it contains $\Sigma$, whose coefficients $\bu w$ and $\bu{w^{-1}}$ are allowed in
\cref{def:generators}, so it is $V$. For $c\in R$ write
$c=z\cdot1$ with $z\in\Z$; then $c\bu w=z\bu w\in\mathcal A$, and as a subring $\mathcal A$ is all
of $\gr RV$. So $H$ contains the units $\Eij ija$, which generate the image of $\PK R$
(\cref{def:EL}), and $\gen{\SR R}=\PK R$ because an element of $\PK R$ is determined by its matrix. This
applies to $R=\Z$ and to $R=\F\ell$, every element of which is the residue of an integer.
% Lean: generatorsV_finite, closure_generatorsV, elementaryGenerators_finite, closure_elementaryGenerators (B0139/Minors/Elementary.lean), genU, genV, closure_genV (batches/B0139/B0062/Group/FG.lean), elementaryCoefficients (batches/B0139/B0062/Elementary/FG.lean), EL_eq_elementaryGroup (batches/B0139/B0062/Elementary/Basic.lean)

\subsection{Counting minors through direct sums}\label{sec:count-sums}

In this subsection $K$ is a field. A sign is an element of $\{1,-1\}\subseteq\Z$, mapped to $K$.
A square matrix over $K$ has the \emph{sign property} if each of its nonzero minors equals $1$ or
$-1$. For $A\in M_N(K)$ and bijections $e,e'\colon\nset{N'}\to\nset N$ let $A^{e,e'}\in M_{N'}(K)$
have the entries $A^{e,e'}_{ab}=A_{e(a),e'(b)}$. For $A\in M_p(K)$ and $B\in M_q(K)$ let
$A\oplus B\in M_{p+q}(K)$ have the entries $A_{ab}$ at $(a,b)$ and $B_{ab}$ at $(p+a,p+b)$ for
$a,b$ in the respective ranges, and $0$ elsewhere, and for $I_1\subseteq\nset p$ and
$I_2\subseteq\nset q$ let $I_1\sqcup I_2=I_1\cup\{p+i:i\in I_2\}$; every subset of $\nset{p+q}$ has
exactly one such form. For $\varepsilon\in K$ let
$T_\varepsilon=\left(\begin{smallmatrix}1&\varepsilon\\0&1\end{smallmatrix}\right)\in M_2(K)$ and
$C_\varepsilon=T_\varepsilon\oplus1\in M_4(K)$, with $1\in M_2(K)$, so that
$(C_\varepsilon)_{cc'}=\ind{c=c'}+\varepsilon\,\ind{c=0,\ c'=1}$ for $c,c'\in\nset4$.

\begin{lemma}\label{lem:block-diagonal-minors}
\begin{enumerate}[label=(\alph*)]
\item Let $A\in M_N(K)$ and $e,e'\colon\nset{N'}\to\nset N$ be bijections. For all
$I,J\subseteq\nset{N'}$ there is a sign $s$ with $\minor IJ{A^{e,e'}}=s\,\minor{e(I)}{e'(J)}A$.
Hence $\mc{A^{e,e'}}=\mc A$, and $A^{e,e'}$ has the sign property if $A$ has it.
\item Let $A\in M_p(K)$ and $B\in M_q(K)$. For all $I_1,J_1\subseteq\nset p$ and
$I_2,J_2\subseteq\nset q$ there is a sign $s$ with
$\minor{I_1\sqcup I_2}{J_1\sqcup J_2}{A\oplus B}=s\,\minor{I_1}{J_1}A\,\minor{I_2}{J_2}B$. Hence
$\mc{A\oplus B}=\mc A\,\mc B$, and $A\oplus B$ has the sign property if $A$ and $B$ have it.
\item Let $d,m,N\in\N$, $C\in M_d(K)$, $Y\in M_N(K)$ and $e\colon\nset N\to\nset m\times\nset d$ a
bijection, $e(a)=(e_1(a),e_2(a))$, such that $Y_{ab}=C_{e_2(a),e_2(b)}$ if $e_1(a)=e_1(b)$ and
$Y_{ab}=0$ otherwise. Then $\mc Y=\mc C^m$, and $Y$ has the sign property if $C$ has it.
\item Let $\varepsilon\in K$ with $\varepsilon=1$ or $\varepsilon=-1$. The identity matrices of
$M_1(K)$ and $M_2(K)$ have $2$ and $4$ nonzero minors, $\mc{T_\varepsilon}=5$ and
$\mc{C_\varepsilon}=20$, and these four matrices have the sign property.
\end{enumerate}
\end{lemma}
% Lean: exists_perm_eq_orderEmbOfFin_comp, det_submatrix_eq_sign_mul_minor, intCast_unit_ne_zero, intCast_unit_mul_self, minor_submatrix_equiv, minorCount_submatrix_equiv, eq_one_or_of_mul_unit, minor_submatrix_equiv_eq_one_or, matrixDirectSum, matrixDirectSum_apply, finsetSumEquiv, finsetSumEquiv_apply, card_finsetSumEquiv, disjSumEmbedding, disjSumEmbedding_injective, image_disjSumEmbedding, det_submatrix_disjSumEmbedding, rank_le_card_add_card_compl, minor_matrixDirectSum_eq_zero, minor_matrixDirectSum, minorCount_matrixDirectSum, minor_matrixDirectSum_eq_one_or (B0139/Minors/DirectSum.lean), minorCount_blockDiagonal, minorCount_eq_card_of_iff, minor_singleton, minor_univ, minorCount_one_fin_one, minor_one_fin_one_eq_one_or, one_fin_two_eq_matrixDirectSum, minorCount_one_fin_two, minor_one_fin_two_eq_one_or, minorCount_transvection, minor_transvection_eq_one_or, transvectionSum, transvectionSum_apply, minorCount_transvectionSum, minor_transvectionSum_eq_one_or (B0139/Minors/Count.lean), minor_eq_det, minor_eq_zero_of_card_ne, minor_empty, one_le_minorCount (batches/B0139/B0034/Basic/Minor.lean), minorCount_le_four_pow (batches/B0139/B0061/MinorCount.lean)

\begin{proof}
In (a) and (b) the second sentence follows from the first, because a sign is nonzero in $K$ and
the maps $(I,J)\mapsto(e(I),e'(J))$ and $((I_1,J_1),(I_2,J_2))\mapsto(I_1\sqcup I_2,J_1\sqcup J_2)$
are bijections onto the pairs of subsets of $\nset N$ and of $\nset{p+q}$.

(a) If $\card I\ne\card J$, both minors vanish. Otherwise the submatrix of $A^{e,e'}$ at $(I,J)$,
with $I$ and $J$ enumerated increasingly, is the submatrix of $A$ at $(e(I),e'(J))$ with its rows
and columns permuted, so the two determinants differ by the product of the signs of two
permutations.

(b) If $\card{I_1}=\card{J_1}$ and $\card{I_2}=\card{J_2}$, the submatrix of $A\oplus B$ at
$(I_1\sqcup I_2,J_1\sqcup J_2)$ is block diagonal with the submatrices of $A$ at $(I_1,J_1)$ and of
$B$ at $(I_2,J_2)$ as diagonal blocks. If $\card{I_1}=\card{J_1}$ and $\card{I_2}\ne\card{J_2}$, both
sides vanish, as $\card{I_1\sqcup I_2}\ne\card{J_1\sqcup J_2}$. Let $\card{I_1}\ne\card{J_1}$, so
that the right side vanishes, and let $\card{I_1\sqcup I_2}=\card{J_1\sqcup J_2}$, since otherwise
the left side vanishes too. If $\card{I_1}>\card{J_1}$, the $\card{I_1}$ rows of the submatrix
coming from $I_1$ vanish outside the $\card{J_1}$ columns coming from $J_1$; if
$\card{I_1}<\card{J_1}$, then $\card{I_2}>\card{J_2}$, and the same holds for the rows coming from
$I_2$. In both cases these rows are linearly dependent, and the left side vanishes.

(c) By induction on $m$, for all $N$, $Y$ and $e$. If $m=0$, then $N=0$, the only pair of subsets
of $\nset0$ is $(\emptyset,\emptyset)$, and its minor is $1$. Let the claim hold for $m$, and let
$Y'\in M_{md}(K)$ be the matrix of the statement for $m$ and the bijection $bd+y\mapsto(b,y)$.
Numbering $\nset m\times\nset d$ as above and $(m,y)$ as $md+y$ turns $e$ into a bijection
$\tau\colon\nset N\to\nset{md+d}$ with $Y=(Y'\oplus C)^{\tau,\tau}$, since two indices in the same
copy give an entry of $Y'$ or of $C$ and indices in different copies give $0$. Now (a), (b) and the
induction hypothesis give $\mc Y=\mc{Y'}\,\mc C=\mc C^{m+1}$ and the sign property.

(d) The nonzero minors of $1\in M_1(K)$ are those at $(\emptyset,\emptyset)$ and
$(\{0\},\{0\})$, both $1$, and $1\in M_2(K)$ is $1\oplus1$, so (b) applies. The pairs with nonzero
minor of $T_\varepsilon$ are $(\emptyset,\emptyset)$, $(\{0\},\{0\})$, $(\{0\},\{1\})$,
$(\{1\},\{1\})$ and $(\nset2,\nset2)$, with minors $1$, $1$, $\varepsilon$, $1$ and
$\det T_\varepsilon=1$. Finally (b) gives $\mc{C_\varepsilon}=5\cdot4$ and the sign property.
\end{proof}

\subsection{The exact count}\label{sec:count-exact}

\begin{definition}\label{def:substitution}
Let $k$ be a field, $m\in\N$ and $\sigma\colon V\to\Sym(m)$ a map. For $X\in M_4(\gr\Z V)$ let
$\bsub k\sigma X\in M_{4m}(k)$ be the matrix whose entry in row $am+x$ and column $bm+y$, for
$a,b\in\nset4$ and $x,y\in\nset m$, is
\[
\sum_{w\in\supp X_{ab}}(X_{ab})_w\,\ind{\sigma(w)(y)=x},
\]
where the integers $(X_{ab})_w$ are mapped to $k$ and $\ind{\sigma(w)(y)=x}$ is $1$ if
$\sigma(w)(y)=x$ and $0$ otherwise. Thus $\bsub k\sigma X$ arises from $X$ by replacing every
$\bu w$ by the permutation matrix of $\sigma(w)$. For $g\in\PK\Z$ we write $\bsub k\sigma g$ for
$\bsub k\sigma X$ with $X$ the underlying matrix of $g$.
\end{definition}
% Lean: blockSubstitution (B0139/Statements/Main.lean)

\begin{proposition}\label{prop:substitution-minors}
Let $k$ be a field, $m\in\N$ and $\sigma\colon V\to\Sym(m)$ a map with $\sigma(1)=1$.
\begin{enumerate}[label=(\alph*)]
\item Let $i\ne j$ in $\nset4$, $u\in V$, $\varepsilon\in\Z$ and $X=\Eij ij{\varepsilon\bu u}\in M_4(\gr\Z V)$.
For $a,b\in\nset4$ and $x,y\in\nset m$, the entry of $\bsub k\sigma X$ in row $am+x$ and column
$bm+y$ is
\[
\ind{a=b}\ind{y=x}+\varepsilon\,\ind{a=i,\ b=j}\ind{\sigma(u)(y)=x}.
\]
\item If moreover $\varepsilon=1$ or $\varepsilon=-1$, then $\mc{\bsub k\sigma X}=20^m$, and every
nonzero minor of $\bsub k\sigma X$ equals $1$ or $-1$.
\item For every $g\in\SR\Z$, $\mc{\bsub k\sigma g}=20^m$, and every nonzero minor of
$\bsub k\sigma g$ equals $1$ or $-1$.
\end{enumerate}
\end{proposition}
% Lean: blockSubstitution_apply, exists_perm_apply_eq, minorCount_blockSubstitution_single, neg_monoidAlgebra_single, elementaryGenerators_minors (B0139/Minors/Count.lean), blockSubstitution, elementaryGenerators (B0139/Statements/Main.lean)

\begin{proof}
(a) The entry is $\sum_w(X_{ab})_w\ind{\sigma(w)(y)=x}$, which is additive in $X_{ab}$, and
$X_{ab}=\ind{a=b}\bu1+\ind{a=i,\ b=j}\,\varepsilon\bu u$ since $i\ne j$. The element $\bu1$
contributes $\ind{y=x}$ because $\sigma(1)=1$, and $\varepsilon\bu u$ contributes
$\varepsilon\ind{\sigma(u)(y)=x}$.

(b) Let $B=\bsub k\sigma X$. Choose $\pi\in\Sym(4)$ with $\pi(i)=0$ and $\pi(j)=1$, let
$f_i=\sigma(u)^{-1}$ and $f_a=1$ for $a\ne i$, and let $e\colon\nset{4m}\to\nset m\times\nset4$ be
the bijection $e(am+x)=(f_a(x),\pi(a))$. Then for all $a,b\in\nset4$ and $x,y\in\nset m$
\[
B_{am+x,\,bm+y}=\begin{cases}(C_\varepsilon)_{\pi(a),\pi(b)}&\text{if }f_a(x)=f_b(y),\\
0&\text{otherwise,}\end{cases}
\]
where $(C_\varepsilon)_{\pi(a),\pi(b)}=\ind{a=b}+\varepsilon\ind{a=i,\ b=j}$. Indeed, if $a=b$, then
by (a) the left side is $\ind{y=x}$, and $f_a(x)=f_a(y)$ if and only if $x=y$; if $a=i$ and $b=j$,
the left side is $\varepsilon\ind{\sigma(u)(y)=x}$, and $f_i(x)=f_j(y)$ means $\sigma(u)(y)=x$; in
all other cases both sides vanish. So $B$ and $e$ satisfy the hypothesis of
\cref{lem:block-diagonal-minors}(c) with $d=4$ and $C=C_\varepsilon$, which gives $\mc B=\mc{C_\varepsilon}^m$ and the sign property of $B$ from that of $C_\varepsilon$, and \cref{lem:block-diagonal-minors}(d) gives $\mc{C_\varepsilon}=20$ and the sign property of $C_\varepsilon$.

(c) The matrix of $g$ is $\Eij ijr$ with $i\ne j$ and $r\in\{\pm1\}\cup\{\pm\bu w,\pm\bu{w^{-1}}:w\in\Sigma\}$,
and each such $r$ is $\varepsilon\bu u$ with $\varepsilon\in\{1,-1\}$ and $u\in V$, using
$1=\bu1$ and $-(c\bu u)=(-c)\bu u$. Now (b) applies.
\end{proof}

\begin{proof}[Proof of \cref{thm:minors}]
Part (a) is \cref{thm:generator-obstruction}. For (b), $\SR\Z$ and $\SR{\F\ell}$ are finite and
generate $\PK\Z$ and $\PK{\F\ell}$ by \cref{sec:count-generators}; these groups lie in $\Univ0$ and
are not sofic by \cref{thm:linsofic-char0,thm:linsofic-prime}, so \cref{thm:generator-obstruction}
with $u=0$ applies. Part (c) is \cref{prop:substitution-minors}(c).

For (d), let $R$ be a nontrivial commutative ring, $k$ a field and $f\colon R\to k$ an injective
ring homomorphism. For $g\in\SR R$ the matrix of $g$ is $\Eij ij{\tau\bu u}$ with $i\ne j$,
$\tau\in\{1,-1\}$ and $u\in V$, as in the proof of \cref{prop:substitution-minors}(c); its
coefficient $\tau\cdot1$ at $u$ is nonzero because $R$ is nontrivial, so $g\ne1$. Let $\omega_g$ be
the word $((i,j,\tau\bu u))$ of one letter for $g\in\SR R$, let $\omega_1=\emptyset$, and for the
other $g$ let $\omega_g$ be a valid word with $\wmat{\omega_g}=X_g$ (\cref{def:words} and the
paragraph after it). \Cref{prop:linsofic-EL} with $G=V$, which is sofic by \cref{prop:sofic-V},
and $K=R$ gives $m>0$, $\sigma\colon V\to\Sym(m)$ with $\sigma(1)=1$ and $\theta$ with the rank
properties of (d), where $\theta(g)$ has the matrix $\Phi(\wmodel{\omega_g})$. For $g\in\SR R$,
\cref{lem:block-model}(c) gives $\wmodel{\omega_g}=1+\blk{\pmodel{\tau\bu u}}ij$, and
$\pmodel{\tau\bu u}=f(\tau\cdot1)\pmat{\sigma(u)}=\tau\,\pmat{\sigma(u)}$ by \cref{lem:perm-model}(b).
So the entry of $\theta(g)$ in row $am+x$ and column $bm+y$ is
$\ind{a=b}\ind{y=x}+\tau\,\ind{a=i,\ b=j}\ind{\sigma(u)(y)=x}$, which by
\cref{prop:substitution-minors}(a) is the entry of $\bsub k\sigma X$ for $X=\Eij ij{\tau\bu u}\in
M_4(\gr\Z V)$, and \cref{prop:substitution-minors}(b) gives $\mc{\theta(g)}=20^m$ and the signs. The
cases $R=\Z$ and $R=\F\ell$ use the injective homomorphisms $\Z\to k$ for $k$ of characteristic zero
and $\F\ell\to k$ for $k$ of characteristic $\ell$. The last assertion of (d)
follows from (c): $\log_2\mc{\bsub k\sigma g}=m\log_220$, division by $4m>0$ gives the identity,
and $\log_220>\log_216=4$.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Is there a finitely generated group with property (T) that is linear sofic over every field
and not sofic? Can such a group be chosen finitely presented?
\item Is $\PK\Z$ linear sofic over some field of positive characteristic? For a prime $\ell$, is
$\PK{\F\ell}$ linear sofic over some field whose characteristic is not $\ell$?
\item Let $k$ be a field of characteristic zero and $c_\star$ the separation function of
\cref{sec:intro-results} on $\PK\Z$. What is the infimum of the real numbers $\alpha$ such that for
every finite $F\subseteq\PK\Z$ and every $\eta>0$ there are $n\ge1$ and a map
$\theta\colon\PK\Z\to\GL_n(k)$ with $\theta(1)=1$,
$\rk(\theta(gh)-\theta(g)\theta(h))\le\eta n$ for all $g,h\in F$,
$\rk(\theta(g)-1)\ge c_\star(g)n$ for all $g\in F\setminus\{1\}$, and $\log_2\mc{\theta(s)}\le\alpha n$
for every $s\in\SR\Z$? The same question may be asked for $\PK{\F\ell}$, $\SR{\F\ell}$ and fields of
characteristic $\ell$. By \cref{thm:minors}(d), for every finite $F\subseteq\PK\Z$ and every
$\eta>0$ there are $m>0$ and a map $\theta\colon\PK\Z\to\GL_{4m}(k)$ with $\theta(1)=1$ and the
rank conditions of the question for $F$, $\eta$, $c_\star$ and $n=4m$, and with
$\mc{\theta(s)}=20^m$ for every $s\in\SR\Z$. By \cref{thm:minors}(b), applied to $c_\star$, which is
positive off the identity, there are a finite $F\subseteq\PK\Z$ and $\eta>0$ such that for every
$n\ge1$ every map $\theta\colon\PK\Z\to\GL_n(k)$ with $\theta(1)=1$ and the rank conditions of the
question for $F$, $\eta$ and $c_\star$ has $\log_2\mc{\theta(s)}\ge(1+\eta)n$ for some $s\in\SR\Z$.
% Lean: thm_generators (P0027Minors/Theorems.lean), cor_rankModels_int, cor_rankModels_zmod (P0027Minors/Generators.lean), sepWeight, sepWeight_pos (P0027Minors/Models.lean)
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Soficity of the dyadic group}\label{sec:sofic}

% Opening of Appendix A: Folner tilings (Parts 3 and 4 of the blueprint)
This appendix proves that $V$ is sofic (\cref{prop:sofic-V}), which is the input of
\cref{prop:linsofic-EL} for $G=V$. The approximations are built from finite subsets of the normal
factor $U$ that are almost invariant under left multiplication and tile $U$ by right translates.

Let $G$ be a group. For finite sets $E,T\subseteq G$ the \emph{boundary} of $T$ with respect to $E$
is $\bdry ET=\{x\in T:\ ex\notin T\text{ for some }e\in E\}$. For a finite set $T\subseteq G$ and a
set $C\subseteq G$, the pair $(T,C)$ is a \emph{tiling} of $G$ if for every $g\in G$ there is
exactly one pair $(t,c)$ with $t\in T$, $c\in C$ and $tc=g$. For a finite set $E\subseteq G$ and a
real number $\delta$, a finite set $T\subseteq G$ is \emph{$(E,\delta)$-invariant} if $T\ne\emptyset$
and $\card{\bdry ET}\le\delta\card T$. The group $G$ \emph{has F\o lner tilings} if for every finite
set $E\subseteq G$ and every real number $\delta>0$ there is a tiling $(T,C)$ of $G$ with $T$
$(E,\delta)$-invariant. For an abelian group written additively products are replaced by sums.
If $(T,C)$ is a tiling of $G$ and $\varphi\colon G\to G'$ is an isomorphism, then
$(\varphi(T),\varphi(C))$ is a tiling of $G'$, and $\card{\bdry E T}\le\card{\bdry{E'}T}$ for
$E\subseteq E'$.
% Lean: bdry, Invariant, IsTiling, HasFolnerTilings, mem_bdry, bdry_mono, card_bdry_mono, IsTiling.image (B0062/Tiling/Basic.lean)

% Soficity of the dyadic group (Parts 5 and 6 of the blueprint)
For permutations $p,q,r$ of a finite set $X$ the count $\hd pq$ of \cref{def:sofic} is symmetric,
vanishes for $p=q$, satisfies $\hd pr\le\hd pq+\hd qr$, and
$\hd{rp}{rq}=\hd{pr}{qr}=\hd{rpr^{-1}}{rqr^{-1}}=\hd pq$. For a finite set $Y$, $h,h'\in\Sym(Y)$ and
$p\times h\colon(x,y)\mapsto(p(x),h(y))$ we have $\hd{p\times h}{q\times h}=\hd pq\,\card Y$ and
$\fix{p\times h'}=\fix p\,\fix{h'}$; both counts are unchanged under transport by a bijection
$X\to Y$; and left multiplication by $h\ne1$ on a finite group has no fixed point.

Let $G$ be a group, $\Omega\subseteq G$ a finite set and $g\in G$. The map $x\mapsto gx$ is a
bijection from $\Omega_g=\{x\in\Omega:gx\in\Omega\}$ onto $\{y\in\Omega:g^{-1}y\in\Omega\}$, so the
complements of these two sets in $\Omega$ have equally many elements. Let $\tp g\in\Sym(\Omega)$ be
the identity if $g=1$ and, if $g\ne1$, the permutation that sends $x\in\Omega_g$ to $gx$ and maps
$\Omega\setminus\Omega_g$ onto $\{y\in\Omega:g^{-1}y\notin\Omega\}$ by a bijection fixed once and for
all. Then $\tp1=1$, $\tp g(x)=gx$ for $x\in\Omega_g$, and for all $g,h\in G$
\[
\hd{\tp{gh}}{\tp g\tp h}\le\card{\bdry{\{h,gh\}}\Omega},\qquad
\fix{\tp g}\le\card{\bdry{\{g\}}\Omega}\quad\text{if }g\ne1,
\]
since $\tp{gh}(x)=ghx=\tp g\tp h(x)$ when $hx,ghx\in\Omega$, and a fixed point $x$ of $\tp g$ with
$g\ne1$ has $gx\notin\Omega$.
% Lean: hammingDist, fixCount, hammingDist_comm, hammingDist_self, hammingDist_triangle, hammingDist_mul_left, hammingDist_mul_right, hammingDist_conj, hammingDist_prodCongr, fixCount_prodCongr, hammingDist_permCongr, fixCount_permCongr, fixCount_mulLeft_eq_zero (B0062/Sofic/Hamming.lean), shiftEquiv, translationPerm, translationPerm_apply, translationPerm_one, hammingDist_translationPerm_mul_le, fixCount_translationPerm_le (B0062/Sofic/Translation.lean)

\begin{lemma}\label{lem:conjugator}
Let $G$ be a group, $(T,C)$ a tiling of $G$ with $T\ne\emptyset$, and $\Omega\subseteq G$ a finite
set.
\begin{enumerate}[label=(\alph*)]
\item The set $C_\Omega=\{c\in C:tc\in\Omega\text{ for all }t\in T\}$ is finite and satisfies
$\card\Omega\le\card{C_\Omega}\card T+\card{\bdry{TT^{-1}}\Omega}$.
\item For every automorphism $\alpha$ of $G$ there is $\tau\in\Sym(\Omega)$ such that for every
$g\in G$
\[
\hd{\tau\tp g\tau^{-1}}{\tp{\alpha(g)}}\le\card{\bdry{TT^{-1}}\Omega}
+\card{\bdry{\alpha(T)\alpha(T)^{-1}}\Omega}+\frac{\card\Omega}{\card T}\,\card{\bdry{\{g\}}T}.
\]
\end{enumerate}
Here $AB=\{ab:a\in A,\ b\in B\}$ and $A^{-1}=\{a^{-1}:a\in A\}$ for finite subsets $A$, $B$ of $G$.
\end{lemma}
% Lean: tiles, mem_tiles, card_le_tiles_mul_add, exists_conjugator (B0062/Sofic/Conjugator.lean), hammingDist, hammingDist_triangle (B0062/Sofic/Hamming.lean), translationPerm, translationPerm_apply (B0062/Sofic/Translation.lean)

\begin{proof}
(a) Fix $t_0\in T$; then $C_\Omega\subseteq t_0^{-1}\Omega$ is finite. Let $x\in\Omega$ and $x=tc$
with $(t,c)\in T\times C$. If $c\notin C_\Omega$, choose $t'\in T$ with $t'c\notin\Omega$; then
$t't^{-1}x=t'c\notin\Omega$ and $x\in\bdry{TT^{-1}}\Omega$. Hence $\Omega$ lies in the union of
$\bdry{TT^{-1}}\Omega$ and the sets $Tc$, $c\in C_\Omega$.

(b) The pair $(\alpha(T),\alpha(C))$ is a tiling of $G$. Let $C_1=C_\Omega$ and let $C_2$ be the set
of (a) for $(\alpha(T),\alpha(C))$. Put $M=\min(\card{C_1},\card{C_2})$, choose distinct
$c_0,\dots,c_{M-1}\in C_1$ and distinct $d_0,\dots,d_{M-1}\in C_2$, and let
$f_1(t,k)=tc_k$ and $f_2(t,k)=\alpha(t)d_k$ for $(t,k)\in T\times\nset M$. Both maps take values
in $\Omega$ and are injective by the uniqueness in the two tilings, so $M\card T\le\card\Omega$ and
there is $\tau\in\Sym(\Omega)$ with $\tau(f_1(t,k))=f_2(t,k)$ for all $(t,k)$.

Fix $g\in G$ and let $gt\in T$. Then $g\,tc_k\in\Omega$ and $\alpha(g)\alpha(t)d_k=\alpha(gt)d_k\in
\Omega$, and since $\tp h(x)=hx$ whenever $hx\in\Omega$,
\[
\tau\tp g\tau^{-1}(f_2(t,k))=\tau(f_1(gt,k))=f_2(gt,k)=\tp{\alpha(g)}(f_2(t,k)).
\]
So the two permutations can differ only outside the image of $f_2$, a set of
$\card\Omega-M\card T$ points, or at $f_2(t,k)$ with $t\in\bdry{\{g\}}T$, at most
$M\card{\bdry{\{g\}}T}\le(\card\Omega/\card T)\card{\bdry{\{g\}}T}$ points. Since $M$ is $\card{C_1}$
or $\card{C_2}$ and $\card{\alpha(T)}=\card T$, (a) for both tilings gives
$\card\Omega-M\card T\le\card{\bdry{TT^{-1}}\Omega}+\card{\bdry{\alpha(T)\alpha(T)^{-1}}\Omega}$.
\end{proof}

Ciobanu, Holt and Rees prove that the fundamental group of a graph of groups with sofic vertex
groups and amenable edge groups is sofic \cite[Theorem~1.2]{CHR}, in particular that an HNN
extension of a sofic group over an amenable subgroup is sofic \cite[Proposition~3.2]{CHR}; Collins
and Dykema prove this for HNN extensions over monotileably amenable subgroups
\cite[Corollary~3.6]{CD}. The proof below constructs the approximations of $V$ directly.

For a set $I$ let $F(I)$ be the free group on $I$, so that $\Fr4=F(\{y_1,\dots,y_4\})$. For a
group $N$ and a map $\alpha\colon I\to\Aut(N)$, $i\mapsto\alpha_i$, let $\hat\alpha\colon
F(I)\to\Aut(N)$ be the homomorphism with $\hat\alpha(i)=\alpha_i$, and let $\sdp N{\hat\alpha}{F(I)}$
be the set $N\times F(I)$ with the product $(u,w)(u',w')=(u\,\hat\alpha(w)(u'),\,ww')$, as in
\cref{def:V}. For a list
$l=((i_0,\epsilon_0),\dots,(i_{r-1},\epsilon_{r-1}))$ in $I\times\{1,-1\}$ put
$\alpha_l=\alpha_{i_0}^{\epsilon_0}\circ\dots\circ\alpha_{i_{r-1}}^{\epsilon_{r-1}}$, and for a map
$\tau\colon I\to\Sym(X)$ put $\tau_l=\tau_{i_0}^{\epsilon_0}\cdots\tau_{i_{r-1}}^{\epsilon_{r-1}}$;
both are the identity for the empty list. The length of $l$ is $\card l=r$, and its suffixes are
the lists $((i_j,\epsilon_j),\dots,(i_{r-1},\epsilon_{r-1}))$, $0\le j\le r$. Every $w\in F(I)$
has a unique reduced word, a list $l$ as above with no consecutive entries $(i,\epsilon),(i,-\epsilon)$
and $w=i_0^{\epsilon_0}\cdots i_{r-1}^{\epsilon_{r-1}}$, and $w=1$ if and only if $r=0$.

\begin{proposition}\label{prop:sofic-V}
\begin{enumerate}[label=(\alph*)]
\item Let $I$ be a finite set, $N$ a group with F\o lner tilings and $\alpha\colon I\to\Aut(N)$ a
map. Then $\Sof{\sdp N{\hat\alpha}{F(I)}}$.
\item $\Sof V$.
\end{enumerate}
\end{proposition}
% Lean: prodCongr_mul_prodCongr (private), wordAut, wordPerm, lift_eq_wordAut, lift_eq_wordPerm, hammingDist_inv_letter (private), hammingDist_wordPerm_le, isSofic_semidirect_freeGroup, isSofic_V (B0062/Sofic/Semidirect.lean), FreeWord.PlusAt, FreeWord.MinusAt, FreeWord.not_plus_minus, FreeWord.not_minus_plus, FreeWord.IsSource, FreeWord.IsTarget, FreeWord.fwd, FreeWord.bwd, FreeWord.fwd_mem_target, FreeWord.bwd_mem_source, FreeWord.bwd_fwd, FreeWord.fwd_bwd, FreeWord.sourceTargetEquiv, FreeWord.card_compl_eq, FreeWord.letterPerm, FreeWord.letterPerm_apply_of_isSource, FreeWord.letterPerm_symm_apply_of_isTarget, FreeWord.toLetterPerm, FreeWord.toLetterPerm_getElem_apply, FreeWord.prod_map_drop_apply, FreeWord.wordHom, FreeWord.wordHom_apply_zero, FreeWord.wordHom_ne_one, freeGroup_exists_hom_perm_ne_one, exists_hom_sum (private), freeGroup_exists_hom_perm_forall_ne_one (B0062/Sofic/FreeQuotient.lean), HasFolnerTilings.of_mulEquiv, isTiling_of_isComplement (B0062/Tiling/Basic.lean), hasFolnerTilings_of_extension (B0062/Tiling/Extension.lean), mem_interval (private), hasFolnerTilings_int, hasFolnerTilings_of_locallyFinite, hasFolnerTilings_prod (B0062/Tiling/Base.lean), QD, half_pow_eq, exists_mem_zpowers, locallyFinite_dyadicModInt, intToD, dToQD, hasFolnerTilings_D, splitD3, hasFolnerTilings_D3, lineHom, lineHom_le, zIncl, coordHom, zProj, zIncl_mk, zProj_mk, hasFolnerTilings_Z, heisProj, hasFolnerTilings_Heis, hasFolnerTilings_U (B0062/Tiling/Groups.lean)

\begin{proof}
Step 1: $U$ has F\o lner tilings. F\o lner tilings pass to isomorphic groups and to
extensions: if $\iota\colon N'\to G$ is an injective and $\pi\colon G\to Q$ a surjective
homomorphism with $\pi(g)=1$ exactly for $g\in\iota(N')$, and $N'$ and $Q$ have F\o lner tilings,
so has $G$. For finite $E\subseteq G$ and $\delta>0$ choose a section $r$ of $\pi$, a tiling
$(T_Q,C_Q)$ of $Q$ with $T_Q$ $(\pi(E),\delta/2)$-invariant, elements $k(e,q)\in N'$ with
$\iota(k(e,q))=r(\pi(e)q)^{-1}e\,r(q)$, and a tiling $(T_N,C_N)$ of $N'$ with $T_N$
$(M,\delta/2)$-invariant for $M=\{k(e,q):e\in E,\ q\in T_Q\}$. Then
$T=\{r(q)\iota(n):q\in T_Q,\ n\in T_N\}$ and $C=\{\iota(c)r(d):c\in C_N,\ d\in C_Q\}$ form a tiling,
and a boundary point $r(q)\iota(n)$ of $T$ has $q\in\bdry{\pi(E)}{T_Q}$ or $n\in\bdry M{T_N}$, since
$e\,r(q)\iota(n)=r(\pi(e)q)\iota(k(e,q)n)$; so $T$ is $(E,\delta)$-invariant. Products are a special
case. The infinite cyclic group is tiled by the intervals $\{s^a:0\le a<L\}$ with centres
$\{s^{Lb}:b\in\Z\}$, and the boundary has at most $\sum_{s^e\in E}\abs e<\delta L$ points for
$L>\sum_{s^e\in E}\abs e/\delta$. A group in which every finite set lies in a finite subgroup $H'$
is tiled by $H'$ and a set of representatives of the right cosets of $H'$, with empty boundary.
Every finite subset of $\Dy/\Z$ lies in the finite cyclic subgroup generated by the class of
$(\tfrac12)^K$ for large $K$, by \cref{prop:gen-V}(b). The extensions
$\Z\to\Dy\to\Dy/\Z$, $\Dy/\Z\to\Zq\to\Dy\times\Dy$ (by $d\mapsto\cls{de_0}$ and
$\cls w\mapsto(w_1,w_2)$, using \cref{prop:gen-V}(c)), $\Zq\to\Heis\to\Dy^3\times\Dy$ (by $\zeta$ and
$(v,t,z)\mapsto(v,t)$) and $\Heis\to U\to\gen s$, with $\Dy^3\cong\Dy\times\Dy\times\Dy$, show that
$\Dy$, $\Dy^3$, $\Zq$, $\Heis$ and $U$ have F\o lner tilings.

Step 2: finite quotients of $F(I)$. For every finite set $W\subseteq F(I)\setminus\{1\}$
there are $n\in\N$ and a homomorphism $\varphi\colon F(I)\to\Sym(n)$ with $\varphi(w)\ne1$ for
$w\in W$. For one $w$ with reduced word $((i_0,\epsilon_0),\dots,(i_{l-1},\epsilon_{l-1}))$, $l\ge1$,
and $a\in I$, the partial map on $\{0,\dots,l\}$ sending $x$ to $x+1$ if
$(i_{l-1-x},\epsilon_{l-1-x})=(a,1)$ and to $x-1$ if $(i_{l-x},\epsilon_{l-x})=(a,-1)$ is well defined and
injective, since the word is reduced, and extends to a permutation $\sigma_a$; under the
homomorphism with $a\mapsto\sigma_a$, $w$ sends $0$ to $l$. Several elements are handled by
disjoint unions, and $W=\emptyset$ by $n=0$.

Step 3: conjugation along words. For $w\in F(I)$ with reduced word $l$, $\hat\alpha(w)=\alpha_l$,
and $\hat\tau(w)=\tau_l$ for the homomorphism $\hat\tau$ with $\hat\tau(i)=\tau_i$. Let $\Omega$,
$Y\subseteq N$ be finite, $\tau\colon I\to\Sym(\Omega)$ and $c\in\R$ with
$\hd{\tau_i\tp y\tau_i^{-1}}{\tp{\alpha_i(y)}}\le c$ for all $i\in I$ and $y\in Y$. Let $u\in N$
and let $l$ be a list such that, for each suffix $l'$ of $l$, $\alpha_{l'}(u)\in Y$ and
$\alpha_i^{-1}(\alpha_{l'}(u))\in Y$ for every $i\in I$. Then
$\hd{\tau_l\tp u\tau_l^{-1}}{\tp{\alpha_l(u)}}\le\card l\,c$. This follows by induction on $l$ from
the triangle inequality and the invariance of $\hd pq$ under conjugation: for $l=((i,\epsilon),l')$
and $y=\alpha_{l'}(u)$ the new error is $\hd{\tau_i^\epsilon\tp y\tau_i^{-\epsilon}}
{\tp{\alpha_i^\epsilon(y)}}$, which is at most $c$ by the hypothesis at $y$ if $\epsilon=1$ and at
$\alpha_i^{-1}(y)$ if $\epsilon=-1$.

Step 4: the model. Write $G=\sdp N{\hat\alpha}{F(I)}$, and let $F\subseteq G$ be finite and $\varepsilon>0$. Let $B=\{u:(u,w)\in F\}$ and
$W=\{w:(u,w)\in F\}$, take $\varphi\colon F(I)\to\Sym(n)$ from Step 2 for $W\setminus\{1\}$, let $L$
be the largest reduced length in $W$ ($L=0$ if $W=\emptyset$) and $\delta=\varepsilon/(3L+2)$. Let
$P$ be the finite set of the $\alpha_l(u)$ with $u\in B$ and $l$ a suffix of the reduced word of an
element of $W$, and $Y=P\cup\bigcup_{i\in I}\alpha_i^{-1}(P)$. Choose a tiling $(T,C)$ of $N$ with $T$
$(Y,\delta)$-invariant, and a finite set $\Omega\subseteq N$ belonging to a tiling of $N$ and
$(E_\Omega,\delta)$-invariant for
\[
E_\Omega=TT^{-1}\cup\textstyle\bigcup_{i\in I}\alpha_i(T)\alpha_i(T)^{-1}\cup B\cup
\bigcup_{(u,w),(v,r)\in F}\{\hat\alpha(w)(v),\ u\,\hat\alpha(w)(v)\}.
\]
\Cref{lem:conjugator}(b) gives $\tau_i\in\Sym(\Omega)$ with
$\hd{\tau_i\tp y\tau_i^{-1}}{\tp{\alpha_i(y)}}\le3\delta\card\Omega$ for $y\in Y$. Let $J=\Sym(n)$,
$\mu_j\in\Sym(J)$ the left multiplication by $j$, and
\[
S(u,w)=\bigl(\tp u\,\hat\tau(w)\bigr)\times\mu_{\varphi(w)}\in\Sym(\Omega\times J),
\]
transported to $\Sym(m)$, $m=\card\Omega\card J>0$, by a bijection; then $S(1)=1$. For
$g=(u,w)$, $h=(v,r)$ in $F$ and $y=\hat\alpha(w)(v)$, the second factors of $S(gh)$ and $S(g)S(h)$
agree, and
\[
\hd{S(gh)}{S(g)S(h)}\le\card J\bigl(\hd{\tp{uy}}{\tp u\tp y}
+\hd{\hat\tau(w)\tp v\hat\tau(w)^{-1}}{\tp y}\bigr)\le\card J\,(\delta+3L\delta)\card\Omega
\le\varepsilon m,
\]
by the bound for partial translations, as $\{y,uy\}\subseteq E_\Omega$, and by Step 3 with
$l$ the reduced word of $w$ and $c=3\delta\card\Omega$, whose hypothesis holds since $v\in B$
and $w\in W$. For $g=(u,w)\in F\setminus\{1\}$,
$\fix{S(g)}=\fix{\tp u\hat\tau(w)}\fix{\mu_{\varphi(w)}}$ vanishes if $w\ne1$, since then
$\varphi(w)\ne1$, and is at most $\fix{\tp u}\card J\le\delta m$ if $w=1$ and $u\ne1$. This is (a).

(b) By \cref{def:V}, $V=\sdp U\alpha{\Fr4}$ with $\alpha(y_i)=\alpha_i$; apply (a) with $N=U$, which
has F\o lner tilings by Step 1, and $I=\{y_1,\dots,y_4\}$.
\end{proof}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:linsofic-char0,thm:linsofic-prime} they are declarations of batch
\texttt{B0062} of \cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}} and of the Lake
project \texttt{papers/P0027/lean} of \cite{li2026math}. For \cref{thm:minors} they are
declarations of batch \texttt{B0139} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\revB}{8}} and of the Lake project \texttt{papers/P0027/lean-minors} of
\cite{li2026math}. For the definitions of \cref{sec:defs-group,sec:defs-predicates} and the other
numbered statements of \cref{sec:group,sec:nonsofic,sec:rank,sec:linsofic,sec:sofic} they are
declarations of batch \texttt{B0062}; for the definitions of \cref{sec:defs-minors} and the other
numbered statements of \cref{sec:monomial,sec:generators,sec:count} they are declarations of batch
\texttt{B0139}; a numbered statement whose row names a file of one of the two Lake projects is
proved in that project, from the declarations of the batch on which the project is built; the row
of \cref{cor:coefficients} names declarations of both batches, those of batch \texttt{B0139} for
its part (3).

The printed statements correspond to the declarations under the following conventions. The four
free generators and all objects indexed by them are numbered $1,\dots,4$, corresponding to
\texttt{Fin 4} after subtraction of one. The parameters $1,2,3$ of the shear relations correspond in
the same way to \texttt{Fin 3}, the parameter $m$ being \texttt{m.val + 1} for \texttt{m : Fin 3}.
All other coordinates, rows, columns and positions are numbered from $0$, and $\nset n$ is
\texttt{Fin n}. A matrix of size $n$ is a \texttt{Matrix (Fin n) (Fin n)}, $\GL_n$ is the group of
its units, $\rk$ is \texttt{Matrix.rank} and is not normalised, the group ring $\gr KG$ is
\texttt{MonoidAlgebra K G}, and $\EL_n(R)$ is the subgroup generated by the elementary
transvections, which equals the library subgroup \texttt{elementaryGroup} by
\texttt{EL\_eq\_elementaryGroup} in \texttt{B0062/Elementary/Basic.lean}. The product of
$\Sym(X)$, with the rightmost factor acting first, is the product of \texttt{Equiv.Perm X}; Hamming
distances and fixed points are counted in points. An element of $\GL_n(R)$ is determined by its
underlying matrix, matrices act on column vectors, cardinalities in inequalities between real
numbers are read as real numbers, and the infinite cyclic group $\gen s$ of \cref{def:U} is
\texttt{Multiplicative} $\Z$. The universe $\Univ0$ is \texttt{Type}. The rings
$\Z$, $\Zm\ell$ and $\Dy$ and the groups $\Heis$, $U$ and $V$ lie in $\Univ0$; the Hilbert spaces of
\cref{def:propT}, the ring and the group of \cref{thm:ejz}, the coefficient rings $K$ of
\cref{sec:nonsofic-gamma,sec:nonsofic-eight,sec:nonsofic-criterion} and of
\cref{cor:coefficients}(1), the finite group $Q$ of \cref{sec:monomial-weights}, and the group
constructed for a given field in \cref{sec:nonsofic-corollaries} are taken from $\Univ0$, as in the corresponding declarations. All
other groups, rings and fields of the statements are taken from arbitrary universes, and the
universes $\Univ u$ and $\Univ v$ of \cref{thm:linsofic-char0,thm:linsofic-prime,thm:minors} are
arbitrary and independent.

A path such as \texttt{B0062/Linear/Main.lean} denotes the file
\path{batches/B0062/B0062/Linear/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0062}; the names in \texttt{B0062/Statements/Main.lean} are relative to the namespace
\texttt{B0062.Statements}, and the names in the other files of this form are relative to the
namespace \texttt{B0062}. A path such as \path{batches/B0062/HNS/Criterion.lean} denotes that file of
\cite{clarelab2026math} at the same commit; the directories \path{batches/B0062/HNS},
\path{batches/B0062/NonSoficSlice} and \path{batches/B0062/GroupApproximation} contain the libraries
of other authors that batch \texttt{B0062} ships under the Apache License~2.0, with the credits of
its file \path{batches/B0062/NOTICE}, and the names in them are written in full.

A path such as \texttt{B0139/Minors/Count.lean} denotes the file
\path{batches/B0139/B0139/Minors/Count.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, the commit of the tag
\texttt{B0139}; the names in \texttt{B0139/Statements/Main.lean} are relative to the namespace
\texttt{B0139.Statements}, and the names in the other files of this form are relative to the
namespace \texttt{B0139}. Batch \texttt{B0139} contains, in its directories
\path{batches/B0139/B0034}, \path{batches/B0139/B0061} and \path{batches/B0139/B0062}, unchanged
copies of those files of batches \texttt{B0034}, \texttt{B0061} and \texttt{B0062} on which its
proofs depend; a path such as \path{batches/B0139/B0034/Statements/Main.lean} denotes that file of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\revB}{8}}, and the names in a file
\path{Statements/Main.lean} of such a copy are relative to the namespace \texttt{B0034.Statements},
\texttt{B0061.Statements} or \texttt{B0062.Statements}, those in its other files to the namespace
\texttt{B0034}, \texttt{B0061} or \texttt{B0062}. The copy of batch \texttt{B0062} agrees with the
files of batch \texttt{B0062} at commit \texttt{\StrLeft{\rev}{8}} except that it has no file
\path{Verify.lean}.

A path such as \texttt{P0027/Theorems.lean} denotes the file
\path{papers/P0027/lean/P0027/Theorems.lean} of \cite{li2026math}, and the names in it are relative
to the namespace \texttt{P0027}. A path such as \texttt{P0027Minors/Theorems.lean} denotes the file
\path{papers/P0027/lean-minors/P0027Minors/Theorems.lean} of \cite{li2026math}, and the names in it
are relative to the namespace \texttt{P0027Minors}. The project \texttt{papers/P0027/lean} requires
Mathlib and batch \texttt{B0062}, and the project \texttt{papers/P0027/lean-minors} requires Mathlib
and batch \texttt{B0139}. An anonymous instance is listed under the name that Lean generates for it.

\input{leanmap}

\end{document}